%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[numbers,sort&compress]{natbib}

\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\input{shared}
\newcommand{\PaperBibliographyStyle}{plainnat}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Perfect matching reconfiguration}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Minimizing the Largest Flip in Perfect Matching Reconfiguration},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Minimizing the Largest Flip in Perfect Matching Reconfiguration}{Saman Farhat}

\input{abstract}
\input{body}
\end{document}

%% file: shared.tex
\usepackage{microtype}
\usepackage{flafter,needspace}
\usepackage{booktabs,tabularx,enumitem,tikz}
\usetikzlibrary{arrows.meta}
\providecommand{\doi}[1]{doi: \href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\Dur}{\mathrm{Dur}}
\newcommand{\tar}{\mathrm{tar}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\PaperTitle}{Minimizing the Largest Flip in Perfect Matching Reconfiguration}
\newcommand{\PaperAuthor}{Saman Farhat}

\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfsubject={Alternating-cycle flips and reconfiguration thresholds},
  pdfkeywords={perfect matchings, reconfiguration, alternating cycles, approximation hardness}}

%% file: abstract.tex
\begin{abstract}
A flip on an alternating cycle replaces several edges of a perfect
matching at once; its cost is the number replaced. We minimize the
largest cost of a flip along a route, a sequence of flips, between
two given perfect matchings. Unless $\mathsf P=\PSPACE$, no
polynomial-time algorithm can estimate this minimum from above
within a factor of $n^{1-\varepsilon}$ for any fixed
$0<\varepsilon<1$, even on $n$-vertex bipartite graphs of maximum
degree five. On the same graphs, telling a value at most $a$ from
one at least $b$ is $\PSPACE$-complete for every fixed
$2\le a<b$. For every fixed rational $\eta>0$ we give a
deterministic polynomial-time upper estimate with additive error at
most $\eta n$ on all bipartite graphs with a perfect matching. The
same guarantee holds for the least cap on the cost of a flip that
connects all perfect matchings. We partition the
vertices so that few matched edges cross between parts and all
matchings with the same crossing edges communicate by small flips.
We then use assignment duality to approximate the cost of joining
two such classes. For either optimum, fix $b=\lceil\beta n\rceil$
with rational $0<\beta<1/2$. Distinguishing values at most $b-g$
from values at least $b$ takes polynomial time for every fixed
positive linear gap and quasipolynomial time for
$g=\lceil n/\log_2 n\rceil$. It is $\mathsf{NP}$-complete for
$g=\lceil n^{1-\varepsilon}\rceil$ with fixed rational
$0<\varepsilon<1$, even on connected bipartite graphs of maximum
degree five. Finally, allowing six-cycles alongside squares can
reduce the shortest route from $\Theta(n^{3/2})$ to $\Theta(n)$ in
this graph class.
\end{abstract}

%% file: body.tex
\input{introduction}
\input{reduction}
\input{consequences}
\input{growing}
\input{encoding}
\input{connectivity}
\input{additive}
\input{boundary}
\input{quotient}
\input{shortcuts}
\input{conclusion}

\appendix
\raggedbottom
\input{local}
\input{forest}
\input{prior-gaps}
\input{additional-overlap}
\input{parameters}
\input{duration}
\input{linear-width}
\input{weighted}
\input{transfer}
\input{sweep}
\makeatletter
\newcommand{\EndMatterAnchor}[1]{\phantomsection
  \@ifclassloaded{article}{\addcontentsline{toc}{section}{#1}}{}}
\makeatother

\bibliographystyle{\PaperBibliographyStyle}
\Needspace{7\baselineskip}
\EndMatterAnchor{References}
\bibliography{references}

%% file: introduction.tex
\section{Introduction}\label{sec:intro}

The two perfect matchings $X$ and $Y$ in \cref{fig:forest-example}
use opposite halves of the boundary of a six-vertex ladder.
Exchanging those halves takes one flip and replaces three matched
edges. The middle edge offers another route. Flip the left square,
then the right. The intermediate matching $P$ uses that edge, and
each flip replaces just two matched edges. Delete the middle edge
and the same endpoint matchings again require the three-edge
exchange. How small can the largest flip be when intermediate
matchings may use the whole graph?
\input{ladder}

A perfect matching covers every vertex of a finite simple graph
$G$ exactly once. A cycle is \emph{alternating} for a matching if
its edges alternate between edges in the matching and edges outside
it. A \emph{flip} replaces the matched edges of one simple alternating
cycle with its other edges. Its \emph{cost} is the number of matched
edges it replaces, which on a cycle of length $2k$ is $k$. A flip on
a cycle of length four is a \emph{square flip}. A nonnegative integer
\emph{cap} $h$ allows every flip of cost at most $h$. Thus cap two
permits square flips, and cap three also permits flips on six-cycles.
The \emph{flip graph} $\mathcal F_h(G)$ has the perfect matchings of
$G$ as vertices. Two are adjacent if one allowed flip takes one to
the other. A \emph{route} is a sequence of perfect matchings in which
each consecutive pair differs by a flip. Its cost is the largest cost
of a flip on the route, or zero for the empty route. The \emph{bottleneck}
$\kappa_G(X,Y)$ is the least $h$ for which $X,Y$ lie in the same
component of $\mathcal F_h(G)$. Equivalently, it is the least cost of
a route from $X$ to $Y$. Write $D_h^G(X,Y)$ for their distance in
that graph, with $D_h^G(X,Y)=\infty$ if they are disconnected. Write
$\kappa$ and $D_h$ when the graph and endpoints are clear. For the
empty route from $X$ to itself both quantities are zero. The
symmetric difference $X\triangle Y$ consists of disjoint alternating
cycles, so some route always exists. Other routes may use edges
outside this difference or temporarily remove a common edge. The
middle edge of the ladder is such an edge. Without it the ladder is
a six-cycle, and at cap two its two matchings are isolated. A small
cap can thus disconnect the flip graph, and deciding whether two
matchings communicate is a reachability question.

Write $n=|V(G)|$. The direct route that flips the cycles of
$X\triangle Y$ one at a time has cost at most $n/2$. For distinct
endpoints the optimum is at least two, so this gives an upper
estimate within a factor of $n/4$. How much can we improve the
exponent of $n$ if we only ask for a numerical estimate?

Our hardness results use promise problems, which separate two ranges
of values. For integers $2\le a<b$, an input to the promise problem
$[a,b]$ consists of a finite simple graph $G$ and two perfect
matchings $X,Y$ of $G$. In a yes-instance $\kappa_G(X,Y)\le a$, and in a
no-instance $\kappa_G(X,Y)\ge b$. The algorithm may answer either
way when $a<\kappa_G(X,Y)<b$. We call $a$ the yes threshold and $b$
the no threshold. Thresholds that depend on $n$ are understood at
even orders for which $2\le a<b\le n/2$.

\begin{theorem}\label{thm:gap}
For every fixed integer pair $2\le a<b$, the promise $[a,b]$ is
$\PSPACE$-complete on simple bipartite graphs of maximum degree at
most five. In the reduction, every pair produced from a yes-instance
of the source problem is joined by a route of square flips.
\end{theorem}

The same promises are $\PSPACE$-complete on general simple graphs,
since the membership proof in \cref{sec:reduction} applies to them.

Hardness comes from one reduction. Its source problem is
nondeterministic constraint logic, in which the edges of a weighted
graph are directed and one asks whether one legal orientation can be
turned into another by reversing single edges (\cref{sec:reduction}).
The reduction replaces each edge of that graph with a chain. A legal
reversal travels down the chain by square flips. No flip cheaper than
the chain length changes the source component that a matching
encodes. \Cref{thm:gap} takes the chain length to be the constant
$b$. Let it grow polynomially with the source instance instead. A
yes-instance then has optimum at most two, and a no-instance has
optimum at least the chain length. For every fixed
$0<\varepsilon<1$ the chain length grows faster than
$n^{1-\varepsilon}$, so an estimate within that factor would decide
the source problem. Computing any number $z$ with
\[
   \kappa_G(X,Y)\le z\le n^{1-\varepsilon}\kappa_G(X,Y)
\]
in polynomial time would imply $\mathsf P=\PSPACE$, even on
bipartite graphs of maximum degree at most five (\cref{thm:apx}).
The same holds for an upper estimate within any fixed multiplicative
factor or with any fixed additive error. Thus the exponent of $n$ in
the factor $n/4$ cannot be lowered by any fixed constant unless
$\mathsf P=\PSPACE$.

We also ask how large a cap connects the entire flip graph. For a
graph $G$ with a perfect matching, define its \emph{connectivity
threshold} by
\[
    K(G)=\max_{X,Y}\kappa_G(X,Y)
        =\min\{h\ge0:\mathcal F_h(G)\text{ is connected}\},
\]
where $X,Y$ range over all perfect matchings of $G$. In the
\emph{global promise} the input is just $G$ and the two cases are
$K(G)\le a$ and $K(G)\ge b$. If $G$ is bipartite and $K(G)>5n/12$,
we can find a pair attaining $K(G)$ without knowing its value.
Choose any $X$ and minimize $|X\cap Y|$ over $Y$
(\cref{thm:global-pair}). A minimum-weight perfect matching does
this in polynomial time: give the edges of $X$ weight one and all
other edges weight zero. The bound on $K(G)$ is needed. On the
twelve vertices of \cref{fig:three-squares}, $K(G)=3$ but the pair
with $|X\cap Y|=0$ has bottleneck two.

How well can we estimate the two optima if we measure the error as a
fraction of $n$? For every fixed rational $\eta>0$,
\cref{thm:additive} returns in deterministic polynomial time numbers
$z_{X,Y}$ and $z_G$ with
\[
   \kappa_G(X,Y)\le z_{X,Y}\le\kappa_G(X,Y)+\eta n,\qquad
   K(G)\le z_G\le K(G)+\eta n ,
\]
on all bipartite graphs with a perfect matching. This is compatible
with \cref{thm:apx}. On an instance with optimum two, an error of
$\eta n$ can still mean a linear approximation factor. The degree of
the polynomial in the running time depends on $\eta$.

Once the thresholds may grow with $n$, the complexity of a promise
depends on its width. For example, fix $b=\lceil9n/20\rceil$ and
consider the width $g=b-a$. At $n=4000$, width $n/20$ asks us to
distinguish an optimum of at most $1600$ from one of at least $1800$.
The algorithm works for this width, and for any fixed positive
fraction of $n$ in its place. But width $\lceil\sqrt n\rceil$ gives
an $\mathsf{NP}$-complete promise even on connected bipartite graphs
of maximum degree five. More generally, \cref{cor:scales} gives this
separation for every fixed rational no threshold fraction strictly
between zero and $1/2$, and every fixed rational power strictly
between zero and one in place of the square root. It holds for the
pair and for the global promise, at large even orders. Between these
two regimes, \cref{thm:nearlinear} gives a deterministic
quasipolynomial-time algorithm whenever $b$ is at least a fixed
fraction of $n$ and $n/g$ is bounded by a fixed power of $\log n$,
for instance at width $\lceil n/\log_2 n\rceil$. The key step is to
allow previously chosen crossing edges to change while preserving
agreements on vertices already processed.

Two further questions concern exact values (\cref{thm:hierarchy}).
If $h(n)-1\ge\lceil3n/8\rceil$ and $n/2-h(n)$ grows at least as a
fixed power of $n$, then deciding whether $\kappa_G(X,Y)=h(n)$ is
$\mathsf{DP}$-complete, where $\mathsf{DP}$ consists of differences
of two $\mathsf{NP}$ languages. Given two instances whose optima are
at least $\lceil3n_i/8\rceil$, with $n_i$ the order of the $i$th
graph, deciding $\kappa_1\ge\kappa_2$ is $\Theta_2^{\mathsf P}$-complete.
Both are hard on connected simple bipartite graphs of maximum degree
at most five.

The proofs rest on two ideas. For hardness beyond \cref{thm:gap} we
encode an assignment by a path and charge a penalty for each
unsatisfied clause. In the
resulting graph the bottleneck and the connectivity threshold both
equal a base $B$ plus $g$ times the least number of unsatisfied
clauses (\cref{lem:affine}). For the algorithm we exploit a
restriction on any flip that joins previously separate components.
If such a flip is large, its cycle forces a cut that few edges of a
perfect matching can cross (\cref{lem:forcedcut}). Repeated cuts
group the matchings into polynomially many classes. To estimate the
cost of moving between classes, we compare two perfect matchings on
graphs obtained by deleting a few vertices from a common graph. This
restriction on the two inputs is essential to our running-time
bound. General multistage matching allows arbitrary changes of the
edge set between stages \cite{ChimaniEtAl2022}. A recursive algorithm
based on assignment duality finds a pair whose overlap is nearly
maximum (\cref{lem:boundary}). The comparison errors add over the
parts but stay below $\eta n$, and a route pays only the largest cost
of one of its steps. The same algorithm gives an additive
approximation for shortest \emph{nice paths}, simple paths between
two terminals whose removal leaves a perfect matching
(\cref{cor:nice}).

The ladder also shows that a larger cap can shorten a route. On it,
$D_2^G(X,Y)=2$ and $D_3^G(X,Y)=1$. \Cref{thm:shortcut} gives a
general augmentation that adds only linearly many vertices, preserves
$D_2$ exactly, and supplies a linear-length route at cap three.
Squares cannot cross the added attachments. Flips on six-cycles can
use them to install the target partners in order. Applied to domino
tilings, this gives bipartite graphs of maximum degree five where the
shortest route goes from $\Theta(n^{3/2})$ to $\Theta(n)$ when cap two
is raised to three (\cref{cor:shortcuts}). For the $8$ by $8$ board
the augmented graph has $130$ vertices, with $D_2=84$ and $D_3\le61$.

\subsection{Prior work on permitted moves}

The hardness results closest to \cref{thm:gap} concern flips of one
prescribed length.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}
  >{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Source & Graph class & Flip rule and hardness result\\
\midrule
Bonamy et al.~\cite{BonamyEtAl2019}
& Bipartite, maximum degree five
& Square-flip reachability is $\PSPACE$-complete, even at bounded
bandwidth. Their gadgets also yield $[a,b]$ for $a<b\le3a-1$
(\cref{app:bonamy-gaps}).\\
\addlinespace[.4ex]
Barish and Shibuya~\cite{BarishShibuya2025}
& Planar, bounded degree and bandwidth
& $\PSPACE$-complete for each prescribed even cycle length at least
four.\\
\addlinespace[.4ex]
\Cref{thm:gap}
& Bipartite, maximum degree five
& $\PSPACE$-complete for all fixed $2\le a<b$. Square flips suffice
in every yes-instance of the reduction.\\
\bottomrule
\end{tabularx}
\end{center}

Deciding $\kappa\le2$ is the square-flip problem of Bonamy et
al.~\cite[Theorem~1]{BonamyEtAl2019}, and it is $\PSPACE$-complete.
The promise $[2,3]$ also permits six-cycles, and \cref{thm:gap}
shows that allowing them does not make the promise easy. In the full
version of their paper, Corollary~5 and Appendix~A.3 prescribe a
single even cycle length $k\ge4$. In \cref{app:bonamy-gaps} we
check that their gadgets also exclude mixtures of shorter flips in
the stated range, including $[2,4]$ and $[2,5]$ without subdivision.
Barish and Shibuya~\cite[abstract]{BarishShibuya2025} prove the
prescribed-length result on planar graphs of bounded degree and
bandwidth. Prescribing a length is not the same as fixing a cap,
even on a square. Its matchings communicate at cap three but are
isolated if every flip must use a six-cycle.

Hartarsky, Lichev and Toninelli~\cite[\S1.1]{HartarskyEtAl2026}
define the same flip graph for $h\ge2$ in their work on dimer
dynamics. In their terminology, connectivity of $\mathcal F_h(G)$ is
\emph{$2h$-ergodicity}. They study this property on boxes and
lattices. Bo\v{s}kovi\'c~\cite[Theorems~1, 2 and~18]{Boskovic2026}
bounds the cycle lengths sufficient for connectivity in families
of decorated graphs. When $G$ has at least two perfect matchings,
$2K(G)$ is the least such length bound, since a flip of cost $h$
uses a cycle of length $2h$. We study the complexity of deciding
whether a given bound suffices, both for a specified pair and for
the entire graph. Our connectivity results do not estimate the
mixing time of a random flip process.

Kang and Legrand-Duchesne~\cite[\S1]{KangLegrandDuchesne2026}
allow one step to exchange up to $k$ matched edges. The symmetric
difference in such a step splits into disjoint alternating cycles,
so their graph has the same components as cap-$k$ flip reachability.
They study connectivity and expansion under minimum-degree
hypotheses. Distances can differ for $k\ge4$, since one switch can
flip two disjoint squares.

In the reconfiguration of independent sets, the vertices of a set
are viewed as \emph{tokens}. De Berg, Jansen and Mukherjee~\cite[\S3
of the conference version]{DeBergJansenMukherjee2018} study
thresholds over equal-size pairs of independent sets. Their
multiple-token jumping rule permits replacing up to $k$ vertices per
step. When a graph $G$ has a perfect matching, its perfect matchings
are the maximum independent sets of its line graph, so for them this
rule is equivalent to cap-$k$ reachability by the same cycle
decomposition. Hirahara et al.~\cite[\S4.2 of the full
version]{HiraharaEtAl2025} use this correspondence to prove hardness
for $k=2$. In a simultaneous slide, each removed token must be
matched to a distinct adjacent new position. Each removed edge of an
alternating cycle can also be paired with the next inserted edge
around it. Thus the same reachability equivalence holds for their
simultaneous token sliding rule, and \cref{thm:gap} gives hardness
for both rules at every fixed cap $k\ge2$ on these line graphs.
Their full version also contains a \emph{linear jump-size gap}
(\S5.1, Theorem~12 and Lemma~13, based on
\cite{HiraharaOhsaka2024,KarthikManurangsi2023,Ohsaka2023}). It
separates sets that can be reconfigured by replacing one token at a
time from sets that cannot, even when a fixed fraction of the tokens
may be replaced at once. That result concerns independent sets on
subcubic graphs.

Ito et al.~\cite{ItoEtAl2022Shortest} and Cardinal and
Steiner~\cite{CardinalSteiner2025} study the minimum number of flips
with unrestricted lengths. Wulf~\cite{Wulf2025} studies the
maximum of that distance over endpoints. Livanos and Ma~\cite{LivanosMa2026}
give inapproximability results for both distance and diameter in
the unrestricted flip graph. On an even cycle the two
matchings are one flip apart, with bottleneck half the cycle length.
Here we measure how much is exchanged at each step and how a cap
affects the number of steps.

\Cref{sec:reduction} proves \cref{thm:gap} and \cref{thm:apx}.
\Cref{sec:growing} describes certificates for caps close to $n/2$
and the first algorithm that uses them. \Cref{sec:encoding}
contains the path construction, the completeness results of
\cref{thm:hierarchy} and the results on $K(G)$. \Cref{sec:additive}
proves \cref{thm:additive,cor:scales,thm:nearlinear} and
\cref{cor:nice}, and \cref{sec:length} counts flips. The appendices
give the lists behind the gadgets (\cref{app:local}), a criterion
that orders a proposed family of squares into a square route
(\cref{sec:forest}), the comparison with the earlier gadget
(\cref{app:bonamy-gaps}) and further consequences of cycle splitting
(\cref{app:additional-overlap}). They also contain algorithms for
small cycle rank and for caps close to $n/2$ (\cref{sec:parameters}),
the model with single-edge moves (\cref{sec:depth}), direct tests for
two smaller linear widths (\cref{sec:linear-width,app:weighted}), the
limits of the path construction (\cref{app:transfer}) and the
recursive comparison behind \cref{thm:nearlinear} (\cref{app:sweep}).
We begin with the chain reduction.

%% file: ladder.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=1pt,
 v/.style={circle,draw,fill=white,inner sep=1.5pt},
 m/.style={line width=1.7pt},other/.style={dashed,black!60}]
\foreach \sh/\tag/\lab in {0/M/X,4.5/P/P,9/N/Y}{
 \begin{scope}[xshift=\sh cm]
 \foreach \a/\x/\y in {a/0/1.3,b/1/1.3,c/2/1.3,d/0/0,e/1/0,f/2/0}
  {\ifdim\y pt=0pt
    \node[v,label=below:$\a$] (\tag\a) at (\x,\y) {};
   \else\node[v,label=above:$\a$] (\tag\a) at (\x,\y) {};\fi}
 \foreach \a/\b in {a/b,b/c,d/e,e/f,a/d,b/e,c/f}
  {\draw[other] (\tag\a)--(\tag\b);}
 \node at (1,-0.8) {$\lab$};
 \end{scope}}
\foreach \a/\b in {a/b,d/e,c/f}{\draw[m] (M\a)--(M\b);}
\foreach \a/\b in {a/d,b/e,c/f}{\draw[m] (P\a)--(P\b);}
\foreach \a/\b in {a/d,b/c,e/f}{\draw[m] (N\a)--(N\b);}
\draw[-{Stealth}] (2.4,0.65)--node[above,font=\small]{left}(4.1,0.65);
\draw[-{Stealth}] (6.9,0.65)--node[above,font=\small]{right}(8.6,0.65);
\end{tikzpicture}
\caption{From $X$ to $Y$ by flipping the left square and then the
right. Thick edges are matched and dashed edges are unmatched.
Only the intermediate matching $P$ uses the middle edge $be$.
Deleting $be$ leaves the same endpoints on a six-cycle.}
\label{fig:forest-example}
\end{figure}

%% file: reduction.tex
\section{A chain of square flips}\label{sec:reduction}

We reduce from reachability in \emph{nondeterministic constraint
logic} (NCL).

\noindent\textbf{NCL configuration-to-configuration reachability.}
The input is a finite simple undirected graph $H$ with edge weights
in $\{1,2\}$, together with two legal orientations $O_s$ and $O_t$.
Each vertex is incident to three edges, which we call its
\emph{ports} and number $1,2,3$. The incident weights are
$2,2,2$ at an OR vertex and $2,1,1$ at an AND vertex, where port~1
is the weight-two edge. The weight-one ports of an AND vertex are
\emph{light}. An orientation is legal if the total weight
of edges directed into each vertex is at least two. Accordingly,
call a set of ports at one vertex a \emph{legal incoming set} if
their weights sum to at least two. The question is
whether $O_s$ can be transformed into $O_t$ by reversing one edge
at a time, keeping every intermediate orientation legal.

This problem is $\PSPACE$-complete on the stated graph class
\cite[Corollary~6 and Theorem~12]{HearnDemaine2005}. We call $H$
and its edges, vertices and orientations the \emph{source} graph,
edges, vertices and orientations. Our reduction replaces each
source edge by a chain of links. Square flips hand off the terminal
pairs of that chain in turn, which simulates a legal reversal.
The chain length lower-bounds the cost of any flip through which
a route leaves the matchings encoding one source component.

\subsection{The graph and its local matchings}

Fix an integer $L\ge3$. Replace each edge of $H$ by a chain of $L$
new edges, the \emph{links}, with $L-1$ new degree-two vertices in
between, the \emph{relays}. Call each original vertex and each
relay a \emph{site}. A link inherits the weight of its source edge.
An orientation of the links is \emph{legal} if the original inflow
rule still holds at each original site and at least one link
points into each relay.

The upper panel of \cref{fig:chain-handoff} shows a three-link chain.
Construct a bipartite graph $T$ as follows. For each link $i$ make
a black terminal $x_i$, a white terminal $y_i$, and an edge $x_i y_i$
called the \emph{rung}. Both sites at the ends of $i$ share this
pair of terminals. Give each site one private \emph{interior}
vertex of each color. At an original site number the three incident
links $1,2,3$, and at a relay number them $1,2$. A terminal has its
link's local number, and each interior has label 4. The following
table gives the labels of the white neighbours of each black vertex
within a site. For example, at an AND site black terminal~1 is
adjacent to white terminals~1 and~2 and the white interior.
\begin{center}
\begin{tabular}{lcccc}
\toprule
Site & Black 1 & Black 2 & Black 3 & Black 4\\
\midrule
AND & 124 & 24 & 123 & 13\\
OR & 124 & 234 & 134 & 123\\
Relay & 124 & 24 & --- & 12\\
\bottomrule
\end{tabular}
\end{center}
The AND and OR rows are the vertex gadgets of Bonamy et al.\
\cite[Figure~5(b,c) of the full version]{BonamyEtAl2019}, and
deleting port~3 of the OR
site gives the relay in \cref{fig:relay}. Each non-rung edge
belongs to exactly one site, since two different links share at
most one site and an interior vertex is private to its site. We
take each rung only once. The resulting graph is simple. Within one
site, a terminal has at most two non-rung neighbours and an
interior has at most three neighbours. A terminal lies in one or
two sites, so $T$ has maximum degree at most five. If $H$ has $v$
vertices and $m$ edges, there are $Lm$ terminal pairs and
$v+(L-1)m$ interior pairs. Hence
\begin{equation}\label{eq:size}
                 n=|V(T)|=2v+(4L-2)m .
\end{equation}
\input{relay}

\begin{lemma}\label[lemma]{lem:local}
At one site retain its two interiors and the terminal pairs indexed
by a subset $S$ of its ports. The retained vertices have a local
perfect matching precisely when $S$ is a legal incoming set. For
each such $S$, square flips connect all its local perfect matchings.
\end{lemma}
\begin{proof}
Call a perfect matching of the retained vertices a \emph{local
matching}, and encode one by a string of four digits. For
$i=1,2,3$ the $i$th digit is the label of the white partner of
black terminal~$i$. An absent port contributes a formal fixed point
$i$. The fourth digit is the label of the white partner of the
black interior. The string is a permutation of $1,2,3,4$, with
port~3 always absent at a relay. It comes from a local matching
exactly when every digit at a present black vertex, including the
interior, is a white neighbour in the table. Exchanging the
partners of two black vertices transposes two digits, and this is
a square flip precisely when the resulting string is allowed.
The list in \cref{app:local} gives, for each $S$, all strings that
pass the test. In every nonempty entry, each string after the first
differs from an earlier string by a transposition, so square flips
lead from every local matching to the first string.
\end{proof}

\subsection{Reversing one source edge}

For a legal orientation $D$ of the links, assign each terminal pair
to the site at the head of its link. The assigned pairs and the two
interiors at each site partition $V(T)$. Let $\mathcal M(D)$ be
the family of perfect matchings of $T$ obtained by choosing a local
matching at each site. The links entering a site form a legal
incoming set, so \cref{lem:local} makes this family nonempty and
connects it by square flips, site by site. For a source orientation
$O$, direct every chain consistently with $O$ to obtain $D(O)$.
Choose the first local matching in each applicable entry of the
list in \cref{app:local}. The result is the \emph{encoding}
$X(O)\in\mathcal M(D(O))$ of $O$, and this choice takes time linear
in the size of $T$.

The families of two link orientations that differ on one link
overlap. Let $D$ and $D'$ differ only on link $i$. After the
reversal the site losing $i$ meets its inflow requirement, and
before the reversal the site gaining $i$ already met it. At both
sites choose local matchings using only the other incoming links.
Match the terminals of $i$ by their rung, and keep the choices at
all other sites. The resulting matching belongs to both families
because the rung covers the pair whichever site it is assigned to.
The lower panel of \cref{fig:chain-handoff} shows this shared
matching on link~3.
\input{chain-handoff}

A source edge whose reversal keeps the orientation legal can now be
reversed one link at a time, starting at its old head. Each relay
gains its new incoming link before losing its old one, so every
intermediate orientation of the links is legal. For three links the
successive patterns, read from the old tail to the old head, are
\[
(\to,\to,\to),\quad(\to,\to,\gets),\quad
(\to,\gets,\gets),\quad(\gets,\gets,\gets).
\]
Consecutive families share a matching and each family is connected
by square flips. Thus one legal source reversal lifts to a
square-flip route between the two encodings, and every legal source
route lifts to a square-flip route from $X(O_s)$ to $X(O_t)$.

\subsection{Recovering an orientation after an arbitrary short flip}

A route in $T$ may visit matchings outside the families
$\mathcal M(D)$. Consider any perfect matching $M$. A terminal on
a selected non-rung edge belongs to the unique site of that edge,
its \emph{owner}. A selected rung leaves both terminals unowned.
Call a link \emph{split} if its terminals have different owners,
and a matching \emph{balanced} if no link is split. In a balanced
matching each terminal pair either uses its rung or has both
terminals at one site. In the latter case we say that the site
\emph{claims} the pair. Every encoding is balanced.

\begin{lemma}\label[lemma]{lem:balance}
A flip of cost less than $L$ from a balanced matching ends at a
balanced matching.
\end{lemma}
\begin{proof}
At site $g$ and incident link $i$ define the charge
\[
q(g,i)=\mathbf1\{x_i\text{ belongs to }g\}
       -\mathbf1\{y_i\text{ belongs to }g\}.
\]
The selected non-rung edges at $g$ cover equal numbers of black and
white vertices. Removing the two interiors from this count leaves
$\sum_i q(g,i)=0$: the terminals owned by one site are balanced in
color. The charges at the ends of a link are opposite, and a link
is split exactly when their absolute value is one.

At a relay a nonzero charge on one link forces a nonzero charge on
the other. A single split therefore propagates along its whole
chain. At an original site at the end of that chain, cancellation
requires a second nonzero incidence. Since $H$ has no loops, this
incidence lies on a different chain, and all its links are split
as well. Altogether at least $2L$ disjoint terminal pairs are
split. A balanced matching has none, so in each such pair at least
one terminal must change its partner. A flip of cost $h$ changes
the partners of exactly $2h$ vertices, so $h\ge L$.
\end{proof}

\begin{lemma}\label[lemma]{lem:claim}
In a balanced matching at most one original endpoint of a chain
claims its end pair. Two balanced matchings with claims at opposite
endpoints of that chain cannot differ by a flip of cost less than $L$.
\end{lemma}
\begin{proof}
Number the terminal pairs of the chain from one original endpoint
to the other. The interiors of a relay can be matched only at that
relay, so a relay must claim at least one pair. If the left
endpoint claims the first pair, the first relay must claim the
second, the next relay the third, and so on. Every pair then
belongs to the site on its left. A claim at the right endpoint
forces every pair to belong to the site on its right. The two
claims exclude each other, which proves the first statement.
Passing directly between the two patterns changes the partners of
all $2L$ terminals. A flip of cost less than $L$ changes fewer,
which proves the second.
\end{proof}

For a balanced $M$, direct each source edge toward the original
endpoint that claims its end pair. If neither claims, leave the edge
unoriented. \Cref{lem:claim} makes this partial orientation $P(M)$
well defined. At an original site the selected non-rung edges match
the interiors and exactly the pairs it claims. Together they form a
local matching, so by \cref{lem:local} the claimed pairs alone meet
its inflow requirement. Every orientation extending $P(M)$ is
consequently legal. Two extensions differ only on edges that
$P(M)$ leaves unoriented, and reversing these one at a time gives a
legal source route between them. Thus all extensions of $P(M)$
communicate.

Now let a flip of cost less than $L$ take a balanced $M$ to $N$.
\Cref{lem:balance} gives balance at $N$, and \cref{lem:claim} rules
out opposite directions on any edge specified by both partial
orientations. Hence the union of $P(M)$ and $P(N)$ extends to a
legal orientation $O$. All extensions of $P(M)$ and of $P(N)$
communicate with $O$, so they lie in one source component. This
holds even if several edges gained or lost claims during the flip.
The use of a direction that supplies neither endpoint is related to
Viglietta's serialization of overlapping NCL reversals
\cite[Theorem~1]{Viglietta2013}.

Finally, every source orientation $O$ extends $P(X(O))$. An
original site can claim only a pair assigned to it by $D(O)$, and
an assigned pair using its rung supplies no conflicting direction.
Consider a route of cost strictly below $L$ from $X(O_s)$ to
$X(O_t)$. Applying the argument above at each flip gives legal
source orientations in which consecutive ones extend the same
partial orientation and therefore communicate. The same holds at
both ends, because $O_s$ and $O_t$ extend the partial orientations
of their own encodings. Such a route thus implies a legal source
route between $O_s$ and $O_t$.

\begin{proof}[Proof of \cref{thm:gap}]
Set $L=b$ and output $T$ with $X=X(O_s)$ and $Y=X(O_t)$. The
construction is polynomial in the source size for fixed $b$. A
reachable source pair has a square route in $T$, so
$\kappa_T(X,Y)\le a$. For an unreachable source pair every route
between $X$ and $Y$ contains a flip of cost at least $b$, so
$\kappa_T(X,Y)\ge b$. This proves hardness for every $2\le a<b$,
and also the assertion about square flips in yes-instances.

For membership, search at cap $a$. A reachable pair has a route
with no repeated matching and thus fewer than $2^{|E(T)|}$ flips.
For a general input graph, use its edge count in the same bound.
Store the current matching and a step counter. Guess a simple
alternating cycle, check its cost, and update the matching. Accept
upon reaching the target, including at step zero, and reject a
branch that reaches the step bound. This uses nondeterministic
polynomial space, which by Savitch's theorem~\cite{Savitch1970}
equals $\PSPACE$.
\end{proof}

%% file: relay.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.45cm,y=1cm,line width=1pt,
  terminal/.style={circle,draw,inner sep=2.1pt},
  interior/.style={rectangle,draw,inner sep=2.2pt}]
\node[terminal,fill=white,label=above:{$y_1$}] (y1) at (0,1) {};
\node[terminal,fill=black,label=above:{$x_1$}] (x1) at (1,1) {};
\node[interior,fill=white,label=above:{$4$}] (y4) at (2,1) {};
\node[interior,fill=black,label=below:{$4$}] (x4) at (0,0) {};
\node[terminal,fill=white,label=below:{$y_2$}] (y2) at (1,0) {};
\node[terminal,fill=black,label=below:{$x_2$}] (x2) at (2,0) {};
\draw (y1)--(x4)--(y2)--(x1)--(y4)--(x2);
\draw[line width=1.7pt] (x1)--(y1) (x2)--(y2);
\end{tikzpicture}
\caption{A relay between two links, numbered $1$ and $2$ locally.
Circles are the shared terminals, and squares are the two private
interior vertices, labelled $4$. The thick edges are the rungs.
A relay needs at least one terminal pair to match its interiors.}
\label{fig:relay}
\end{figure}

%% file: chain-handoff.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line width=1pt,
  point/.style={circle,draw,fill=white,inner sep=1.6pt},
  link/.style={-{Stealth[length=2.4mm]}},
  site/.style={rounded corners=3pt,black!55}]

\node at (1.45,2.4) {Source edge};
\node[point,label=below:$u$] (source-u) at (.4,1.7) {};
\node[point,label=below:$v$] (source-v) at (2.5,1.7) {};
\draw[link] (source-u)--(source-v);

\node at (7.35,2.4) {Three-link chain};
\node[point,label=below:$u$] (chain-u) at (4.4,1.7) {};
\node[point,label=below:$\rho_1$] (relay-one) at (6.35,1.7) {};
\node[point,label=below:$\rho_2$] (relay-two) at (8.3,1.7) {};
\node[point,label=below:$v$] (chain-v) at (10.25,1.7) {};
\draw[link] (chain-u)--node[above]{\strut$1$}(relay-one);
\draw[link] (relay-one)--node[above]{\strut$2$}(relay-two);
\draw[link,line width=1.7pt] (relay-two)--node[above]{\strut$3$}(chain-v);

\draw[site] (.2,-.81) rectangle (6.35,.67);
\draw[site,dashed] (4.3,-.69) rectangle (10.45,.79);
\node[align=center] at (2.24,.05) {Relay $\rho_2$\\receives link 3\\after reversal};
\node[align=center] at (8.43,.05) {Site $v$\\receives link 3\\before reversal};
\node[point,fill=black,label=above:$x_3$] (black-terminal) at (4.85,0) {};
\node[point,label=above:$y_3$] (white-terminal) at (5.8,0) {};
\draw[line width=1.7pt] (black-terminal)--(white-terminal);
\node[below] at (5.32,-.06) {rung};
\end{tikzpicture}
\caption{A source edge directed from $u$ to $v$ becomes a chain with
relays $\rho_1,\rho_2$. Reverse link~3 first, then links~2 and~1.
The overlapping boxes zoom in on link~3. They show the terminal
pair shared by $\rho_2$ and $v$, with its rung selected in the
matching. Both sites cover their other vertices with their other
incoming links, so the same matching works before and after the
link is reversed.}
\label{fig:chain-handoff}
\end{figure}

%% file: consequences.tex
\subsection{Exact caps and approximation}\label{sec:bounds}

For every fixed integer $h\ge2$, deciding whether $\kappa_T(X,Y)\le h$
is $\PSPACE$-complete for the graphs of \cref{thm:gap}. Take $a=h$ and
$b=h+1$. Since flip costs are integers, every instance meets this
promise. The reduction can also make the optimum in yes-instances
equal to $a$ exactly. Append to $T$ a disjoint cycle of length $2a$,
and extend $X$ and $Y$ by its two different perfect matchings. Each
flip changes edges in only one of the two graphs, and routes in the
two can be interleaved. The new optimum is
$\max\{a,\kappa_T(X,Y)\}$, and the endpoints are distinct.

\begin{theorem}\label{thm:apx}
Fix $0<\varepsilon<1$. Unless $\mathsf P=\PSPACE$, no polynomial-time
algorithm on simple bipartite graphs of maximum degree at most five
returns a number $z$ satisfying
\[
        \kappa_T(X,Y)\le z\le n^{1-\varepsilon}\kappa_T(X,Y)
\]
on every instance with $n=|V(T)|$. The same holds for an upper estimate
within any fixed multiplicative factor $\rho\ge1$ or fixed additive
error $C\ge0$.
\end{theorem}
\begin{proof}
Let $s=v+m$ be the size of the source graph, and choose a fixed
integer $R>(1-\varepsilon)/\varepsilon$. With $L=\max\{3,s^R\}$ the
chain length grows polynomially in $s$, so the construction still
takes polynomial time. By \eqref{eq:size},
$n\le4Ls$, so
\[
 \frac{L}{n^{1-\varepsilon}}
 \ \ge\ 4^{-(1-\varepsilon)}\,\frac{L^\varepsilon}{s^{1-\varepsilon}}
 \ \ge\ 4^{-(1-\varepsilon)}s^{R\varepsilon-(1-\varepsilon)}.
\]
For sufficiently large $s$ this exceeds two. Run the alleged
algorithm on the reduction. A source yes-instance has
$\kappa_T(X,Y)\le2$, so it would give $z\le2n^{1-\varepsilon}<L$.
A source no-instance would give $z\ge L$. Comparing $z$ with $L$
would decide NCL reachability. The finitely many smaller instances
can be solved directly.

The same reduction rules out the two other kinds of estimate. For
fixed factor $\rho$, take a constant integer $L>2\rho$ with
$L\ge3$. For additive error $C$, take $L>2+C$. In both cases a
yes-instance gives $z<L$ and a no-instance gives $z\ge L$. The
strict comparison also works for real-valued estimates.
\end{proof}

An algorithm returning an explicit route gives an upper estimate by
reporting its largest flip. The route along $X\triangle Y$ is
computable in polynomial time and has cost at most $n/2$. For distinct
endpoints the optimum is at least two, giving a factor of $n/4$.
For equal endpoints return the empty route.

The thresholds may also depend on the order. Suppose that $a(n)$ and
$b(n)$ take integer values, are computable in polynomial time, and satisfy
$2\le a(n)<b(n)\le n/2$ for all sufficiently large even $n$.
If $b(n)=O(n^{1-\varepsilon})$ for some fixed $0<\varepsilon<1$,
the ratio above eventually gives $L\ge b(n)$. The square route still
suffices for yes-instances, and a no-instance has $\kappa_T(X,Y)\ge L\ge b(n)$.
Thus the promise remains $\PSPACE$-complete.

%% file: growing.tex
\section{Certificates at large caps}\label{sec:growing}

Let $G$ be a finite simple bipartite graph with perfect matchings
$X,Y$, and write $n=|V(G)|=2p$ and $\kappa=\kappa_G(X,Y)$.
A flip can remove at most $p$ edges. At a cap $h$ close to $p$, it
is convenient to count the edges that two matchings keep. For an
integer $2\le h\le p$, put $t=p-h$. The \emph{overlap graph} $H_h$
has the perfect matchings of $G$ as its vertices and joins two
distinct matchings that share at least $t$ edges. We call its edges
\emph{overlap steps}. Adjacent matchings differ on disjoint cycles
of total cost at most $h$, so one flip of cost at most $h$ takes one
to the other. Conversely, a flip of cost at most $h$ keeps at least
$t$ edges. Thus $X,Y$ lie in the same component of $H_h$ exactly when
$\kappa\le h$.

A cycle is \emph{conformal} if deleting its vertices leaves a graph
with a perfect matching. It is \emph{induced} if the only edges among
its vertices are the cycle edges. Let $\lambda(G)$ be half the length
of a longest induced conformal cycle, and set $\lambda(G)=0$ if none
exists.

\begin{lemma}\label[lemma]{lem:highcert}
If $\lambda(G)\le h$, any two perfect matchings can be joined by at
most $p$ flips of cost at most $h$. If $\lambda(G)>h$ and
$\lambda(G)+h\ge\lfloor3p/2\rfloor$, every connected pair in $H_h$
is at distance at most five. In particular, deciding $\kappa\le h$
belongs to $\mathsf{NP}$ for $h\ge\lceil3p/4\rceil$.
\end{lemma}
\begin{proof}
Start with the flips on the cycles of $X\triangle Y$, and consider
one of these cycles in the current matching. Suppose it has a chord.
The chord is unmatched, and its ends have opposite colors, so both
arcs of the cycle between them are odd. One arc starts and ends
with matched edges. Flip this arc together with the chord. The
chord is now matched, and flipping it with the other arc completes
the original flip. Dyer and M\"uller use this splitting step
in~\cite[proof of Theorem~2.1]{DyerMuller2019}. Their chordal
bipartite result gives square-flip routes in that class
\cite[Lemma~2.3]{DyerMuller2015}.

If the two smaller cycles have costs $i,j$ and the parent has cost
$d$, then $(i-1)+(j-1)=d-1$, so splitting preserves the sum of the
costs minus one. The sum of the initial costs is at most $p$. Every
final flip costs at least two and thus contributes at least one, so
there are at most $p$ final flips. Carry out the splits in route
order, until each cycle reached is induced, so that it is
alternating in the current matching. Each final cycle is conformal,
because the restriction of this matching to its outside is a perfect
matching there. If $\lambda(G)\le h$, its cost is therefore at most
$h$. This proves the first assertion.

It also gives a polynomial-time \emph{splitting procedure} at any
cap: execute each flip of cost at most $h$, split a larger cycle
that has a chord, and stop at the first larger induced cycle. Return
that cycle and the restriction of the current matching to its
outside.

For the second assertion let $C$ be an induced conformal cycle of
length $2\ell$ with $\ell=\lambda(G)$, and denote its two
alternating edge sets by $E_0,E_1$. Conformality gives a perfect
matching outside $C$. Extend $E_0$ and $E_1$ by that same matching
to obtain two \emph{reference matchings} $A_0,A_1$. Now take any
perfect matching $M$. At most $2(p-\ell)$ vertices on $C$ can have
a partner outside it. All remaining cycle vertices use edges of
$C$, since $C$ is induced, and these edges lie in $E_0$ or $E_1$.
Pairing them gives
\begin{equation}\label{eq:overlap}
       |M\cap E_0|+|M\cap E_1|\ \ge\ 2\ell-p .
\end{equation}
The assumed inequality implies $2\ell-p\ge 2t-1$, including when
$p$ is odd. Hence at least one summand in \eqref{eq:overlap} is at
least $t$. Every matching is equal or adjacent in $H_h$ to one of
the two references.

Let $N_0,N_1$ be the closed neighbourhoods of the references in
$H_h$. Every matching lies in $N_0\cup N_1$. If the neighbourhoods
intersect, the references are at distance at most two. If they are
disjoint but the references communicate, a path between them has an
edge from one neighbourhood to the other, so they are at distance at
most three. If the references do not communicate, each neighbourhood
covers its own component. In each case, allowing one step at each
endpoint gives the bound of five.

When $h\ge\lceil3p/4\rceil$, either $\lambda(G)\le h$ or the second
case applies. A certificate lists at most $\max\{p,5\}$ overlap
steps. Checking the matchings and counting their consecutive common
edges takes polynomial time. The verifier does not need $\lambda(G)$.
\end{proof}

The same splitting procedure also gives the exact worst bottleneck
when a route must retain the edges common to its endpoints.
\Cref{app:additional-overlap} proves this fact and gives another
algorithm for smaller yes thresholds.

\subsection{Finding a route by improving the overlap}

Suppose the splitting procedure stops at a long induced cycle. Its
two halves determine two reference matchings, and every perfect
matching is equal or adjacent to at least one of them. Starting from
either
reference, search for flips that gain edges of the other half. If a
search stops before it reaches the neighbourhood of the opposite
reference, its final state bounds the overlap of every matching in
its own neighbourhood. Two such bounds can make every flip between
the two sides too costly for a yes-instance.

\begin{theorem}\label{thm:improvement}
Let $2\le a<b\le p$, and put $s=p-b$. If $p>8s$ and $a\le p-4s$,
there is a deterministic polynomial-time algorithm for $[a,b]$ on
simple bipartite graphs. In particular, at $b=\lceil9n/20\rceil$
it works through $a=\lfloor3n/10\rfloor$ at every admissible order.
\end{theorem}
\begin{proof}
\emph{Choose the two references.}
Put $h=b-1$. An overlap step at this cap requires at least $s+1$
common edges. Run the splitting procedure of \cref{lem:highcert}.
If it gives a route, accept. Otherwise it returns an induced cycle
$C$ of length $2\ell>2h$ and a matching outside $C$. Let $E_0,E_1$
be the alternating halves of $C$, and extend them by that outside
matching to obtain reference matchings $A_0,A_1$. Put $r=p-\ell\le
s$, so $C$ has $2r$ exterior vertices, and $z_i(M)=|M\cap E_i|$ for
$i\in\{0,1\}$. Every matching $M$ satisfies
$z_0(M)+z_1(M)\ge p-2r>2s$ by \eqref{eq:overlap}. Hence $M$ is
adjacent in $H_h$ to at least one reference.

Accept if both endpoints satisfy $z_i\ge s+1$ for the same $i$, since
they can then reach $A_i$ by one overlap step each. Otherwise each
endpoint is adjacent to exactly one reference, and the two
references differ. If $r=0$, the whole graph is the induced cycle
$C$, whose only flip has cost $p\ge b$. Its two matchings are the
endpoints, so reject. In the remaining case $r\ge1$.

\emph{Find an improving flip.}
For a current matching $M$ and a target half $E_i$, index each
matched pair by its left vertex. For every edge from a left
vertex $u$ to the partner of $v$ in $M$, with $u\ne v$, use an
arc $u\to v$. Give it weight $1$ if the new edge lies in $E_i$
and $0$ otherwise, then subtract $1$ if the edge of $M$ at $u$
lies in $E_i$. A simple directed cycle of $k$ arcs corresponds to
a flip of cost $k$ and its weight is the gain in $z_i$.
D\"urr et al.~\cite[Proposition~5]{DurrEtAl2023} use positive
directed cycles with a bound on the number of positive edges.
Here the cap bounds the number of arcs.

To search for such a cycle, fix each start vertex in turn. Compute
the maximum weight of a walk to each vertex at each exact length
from zero to $h$, by extending walks one arc at a time. A positive
closed walk yields a positive simple cycle of no greater length by
splitting at repeated vertices. Predecessors recover the walk and
then the cycle. If none is found, no improving flip of cost at most
$h$ exists. The search takes $O(ph|E(G)|)$ operations on integers
of $O(\log p)$ bits.

\emph{Use the stopped searches.}
From each $A_i$, repeatedly apply the search with target half
$E_{1-i}$ and flip the cycle it returns. If the count $z_{1-i}$
reaches $s+1$, the current matching is adjacent to $A_{1-i}$.
The search has then joined the references at cap $h$, so accept.
Since $z_{1-i}\le p$, each search has at most $p$ strict
improvements. Suppose both searches stop before accepting, and let
$T_i$ be the final matching of the search from $A_i$. We claim that
for each $i$ and every matching $M$, the stopping rule gives
\begin{equation}\label{eq:stalled}
 |M\cap T_i|\ge s+1
 \quad\Longrightarrow\quad
 z_{1-i}(M)\le z_{1-i}(T_i)\le s.
\end{equation}
The final inequality holds because the search stopped before
accepting. For the implication, the hypothesis makes the total cost
of the cycles of $M\triangle T_i$ at most $h$. Moving from $T_i$ to
$M$ by flipping these cycles separately would change $z_{1-i}$ by
$z_{1-i}(M)-z_{1-i}(T_i)$. If this were positive, one cycle would
have positive gain, an improving flip of cost at most $h$.

We next show that each matching has exactly one count at most $s$.
The two counts sum to more than $2s$, so at least one count
exceeds $s$. Suppose a matching $M$ had $z_0(M),z_1(M)>s$. By
\eqref{eq:stalled} it shares at most $s$ edges with each $T_i$.
Also $z_i(T_i)\ge p-2r-s$ by \eqref{eq:overlap}, since $T_i$ has at
most $s$ edges in $E_{1-i}$. At most $\ell-z_i(T_i)$ of the $\ell$
edges of $E_i$ lie outside $T_i$. Counting gives, for both $i$,
\[
 z_i(M)\le \ell-z_i(T_i)+s\le r+2s.
\]
This contradicts $z_0(M)+z_1(M)\ge p-2r>2r+4s$, since
$p>8s$ and $r\le s$.

\emph{Bound a crossing flip.}
Call a matching with $z_0\le s$ a zero-matching and one with
$z_1\le s$ a one-matching. Each matching is exactly one of the two,
and the endpoints are of different kinds. Hence any route between
them has a step from a zero-matching $U$ to a one-matching $V$, or
vice versa. They share at most $2s$ edges on $C$: a common cycle
edge lies in $E_0$ or $E_1$ and is counted in $z_0(U)$ or $z_1(V)$.
Every shared edge off $C$ uses at least one of the $2r$ exterior
vertices, so there are at most $2r$ of them. Suppose there were
exactly $2r$. Then every exterior vertex is matched to its same
partner on $C$ in both matchings. Removing these common pairs leaves
a nonempty proper induced subgraph of $C$, since $r\ge1$ and $C$ has
more than $2r$ vertices. It consists of paths, possibly none, and a
path has at most one perfect matching. The restrictions of $U$ and
$V$ to it would coincide, forcing $U=V$. But $U$ and $V$ are of
different kinds. So $U$ and $V$ share at most $2r-1$ edges off $C$.

A crossing flip consequently costs at least
$p-(2s+2r-1)\ge p-4s+1>a$. No route of cost at most $a$ exists, so
rejecting excludes every yes-instance. Each acceptance gave
reachability at cap $b-1$, which excludes the no-instances. For
$b=\lceil9n/20\rceil$ we have $s=\lfloor p/10\rfloor$,
so $p>8s$ and $p-4s\ge3p/5\ge\lfloor3n/10\rfloor$.
\end{proof}

%% file: encoding.tex
\section{Encoding the optimum with a path}\label{sec:encoding}

Fix a simple bipartite graph $J$ with two distinguished vertices
$s,t$ of opposite colors, its \emph{terminals}. A \emph{nice path}
is a simple $s$--$t$ path $Q$ such that $J-V(Q)$ has a perfect
matching. When such paths exist, let $d_J(s,t)$ be the minimum of
their lengths in edges. Bindewald proved that finding a shortest
nice path is $\mathsf{NP}$-hard by a reduction from a path problem
with forbidden pairs. He also added a private three-edge path
between the terminals to turn a shortest nice path into a shortest
nice cycle for a robust assignment problem
\cite[Theorems~3.3.3 and~3.3.6, Appendix~A]{Bindewald2017}.
We add a private $s$--$t$ path of adjustable length, the
\emph{return path}, and call $J$ the \emph{core}. The return path
has two ways of being matched, its \emph{patterns}. A route that
changes the pattern must contain a flip through both the return
path and a nice path of the core. Within either pattern, flips stay
inside the core. We choose the length so that the cheapest change
of pattern sets the bottleneck of the whole route.

\begin{lemma}\label[lemma]{lem:earvalue}
Suppose $|V(J)|=2m$ and $J$ contains a nice $s$--$t$ path. Add a
private $s$--$t$ path $P$ of odd length $L\ge3$, with new internal
vertices of degree two, to obtain $G$. If $(L+d_J(s,t))/2\ge m$,
then for any two perfect matchings that differ on $P$,
\[
                    \kappa_G(X,Y)=K(G)=\frac{L+d_J(s,t)}2 .
\]
\end{lemma}
\begin{proof}
The degree-two internal vertices of $P$ can be matched in only two
ways, the patterns. One uses both end edges of $P$, the other
neither. A flip changing the pattern traverses all of $P$ and
returns along a simple $s$--$t$ path $Q$ in $J$. The matching off
the cycle covers $J-V(Q)$, so $Q$ is nice and the flip costs at
least $(L+d_J(s,t))/2$. Every route between patterns pays at least
$(L+d_J(s,t))/2$ at such a flip.

Choose a shortest nice $Q$. Its outside matching extends either
alternating half of $P\cup Q$ and gives a flip attaining this cost.
Within one pattern, the difference of two matchings lies in $J$.
Flipping its cycles joins them at cost at most $m$. Hence either
endpoint can reach the appropriate half of $P\cup Q$ within the
stated bound. This also bounds all same-pattern pairs.
\end{proof}

\subsection{One penalty for each unsatisfied clause}

We now build a core in which a nice path chooses a truth
assignment. The core is a chain of blocks, one per variable
followed by one per clause. In a variable block the path chooses a
truth value. In a clause block it either takes an option for a true
literal or pays a length penalty to skip the clause. The path that
skips every clause is nice and easy to exhibit, so it is used to
construct the endpoint matchings. The length of the shortest nice
path then sets the bottleneck by \cref{lem:earvalue}.

A formula in conjunctive normal form (CNF) is a conjunction of
clauses, each a disjunction of literals, where a literal is a
variable or its negation. In a formula $F$, write $u(F)$ for the
minimum, over truth assignments, of the number of unsatisfied
clauses. Count repeated clauses and literal occurrences with
multiplicity.

\begin{lemma}\label[lemma]{lem:affine}
Let $F$ have $v\ge1$ variables, $q\ge1$ clauses of one to three
literals, and $w$ literal occurrences. Put $S=v+q+w$.
There is an absolute constant $C$ such that, for positive integers
$g,B$ and an even positive integer $n$ satisfying
\[
           \min\{B,n/2-B\}\ \ge\ C S^2(1+g),
\]
one can construct a connected simple bipartite graph $G$ of order
$n$ and maximum degree at most five, together with perfect
matchings $X,Y$, for which
\[
              \kappa_G(X,Y)=K(G)=B+g\,u(F).
\]
Its cycle rank $|E(G)|-|V(G)|+1$ is $v+3w+1$. The construction takes
time polynomial in $n+S$.
\end{lemma}
\begin{proof}
\emph{Choices along a path.}
Build $J$ as a series of blocks, one for each variable followed by
one for each clause, and call the two color classes of $J$ left and
right. Between consecutive blocks put a \emph{separator} edge $l_i
r_i$, where $l_i$ is a left vertex and $r_i$ a right vertex. A block
starts at the preceding right vertex and ends at the following left
vertex. The first block starts at the right terminal $s$ and the
last ends at the left terminal $t$. Each block offers \emph{options},
which are internally disjoint paths through a sequence of left--right
pairs: an option enters each pair on the left, uses the pair edge,
and leaves on the right. An option with $j$ pairs has length $2j+1$.

A variable with $k$ occurrences has two options, one per truth value.
Give each option $\max\{1,k\}$ pairs. Index the pairs by occurrence
when $k>0$. For each occurrence mark its pair on the one option that
makes its literal false. A clause has a one-pair option for each
literal occurrence and one further one-pair option for skipping the
clause. Mark the pair of each literal option for that occurrence.
Every occurrence is thus marked twice, once in a variable block and
once in a clause block. So far every route taking one option per
block has the same odd length $d=O(S)$, including separators. On
each skip option replace its pair edge by a path of length $2g+1$.
Skipping a clause now costs $2g$ extra edges. \Cref{fig:clause-path}
shows the block choices and the private return path $P$ that will
close the cycle used to construct the endpoints.
\input{clause-path}

\emph{Enforcing consistency.}
Call a path that takes exactly one full option in each block a
\emph{block route}. We add gadgets that make a block route nice
precisely when it chooses a consistent assignment. Each occurrence
has two marked pairs, one in a variable block and one in a clause
block. Add a private left vertex adjacent to the right end of each
marked pair, and a private right vertex adjacent to the left end of
each pair. Replace each of these four adjacencies by an internally
disjoint path of odd length
\[
                         W=d+2gq+2 .
\]
We call these paths \emph{connections}.
\Cref{fig:occurrence} shows the connections for one occurrence.
On an odd path with degree-two interiors, a matching that covers its
interiors uses both end edges or neither. Once this choice is made,
all edges of the matching on the path are forced.
\input{occurrence}

Let $Q$ be a block route, and call a marked pair \emph{surviving}
if $Q$ does not remove it. We claim that $Q$ is nice precisely when
every occurrence keeps at least one surviving pair. If $Q$ removes
both pairs, the private left vertex cannot be matched: its two
connections lead to the right ends of those pairs. Conversely,
choose one surviving marked pair for each occurrence. Match its two
ends to the two private vertices through their respective paths.
The chosen pairs are disjoint because each mark belongs to one
occurrence. Match the interiors of unused connections in pairs, and
match every remaining unused pair internally. An unused skip option
is an odd path including its two ends, so its vertices pair off as
well. All separators are on $Q$. This covers exactly $J-V(Q)$.

It remains to see that the nice $s$--$t$ paths are the block routes.
The block route taking every skip keeps every pair and is therefore
nice. It has length $d+2gq$. Any other nice path $Q$ is at most as
long. Such a path cannot use an interior vertex of a connection,
whose only way through has all $W>d+2gq$ edges. After removing the
connections, the separators are bridges between successive blocks.
Hence $Q$ must cross each separator, so it is a block route.

For a truth assignment, let a block route follow its variable
options. Taking the option for a true literal keeps the variable
pair of that occurrence, and taking the option for a false literal
removes both pairs. The route is nice if and only if, in every
clause, it skips the clause or takes an option for a true literal.
The shortest nice route for the assignment skips exactly the
unsatisfied clauses. Minimizing first over clause choices and then
over assignments gives
\[
                        d_J(s,t)=d+2g\,u(F).
\]

\emph{Length, order and degree.}
The block paths before subdivision have $O(S)$ vertices. There are
$4w$ long connections of length $O(S(1+g))$ and $q$ skip subdivisions.
Thus $|V(J)|=2m=O(S^2(1+g))$. Its two color classes have equal
size: the terminals, separators, option pairs and private vertices
all come in opposite-color pairs, and each odd subdivision adds
equally to the two classes.

Add the return path $P$ of length $L=2B-d$. For a sufficiently large
absolute $C$, the size assumption gives $L\ge3$ and $B\ge m$.
To construct the endpoints, choose any assignment and follow its
variable options and all clause skips. This block route $Q_0$ uses
no marked literal pair, so the surviving-pair rule constructs a
matching off $P\cup Q_0$. Extend it by the two alternating halves
of that cycle to obtain $X$ and $Y$. The shortest nice path need
only exist for the proof. It is not an input to the reduction.
Since the cheapest change of pattern costs at least $B\ge m$,
\cref{lem:earvalue} gives $\kappa_G(X,Y)=K(G)=B+g\,u(F)$.

The order so far is $2m+L-1=2B+2m-d-1\le n$. The reserve
$n/2-B$ in the hypothesis ensures room for this many vertices.
If vertices are lacking, attach the remaining even number as one
pendant path at an internal vertex of a long connection. Starting at
the leaf forces consecutive pairs of new vertices to match each
other, up to the last pair next to the attachment. Every old perfect
matching thus has a unique extension, and an alternating cycle
cannot use a bridge of the pendant path. This sets the order to $n$
and preserves every flip cost. In particular, the extended pair
still attains the connectivity threshold.

Finally we check the maximum degree and the cycle rank. Each
separator vertex is incident to at most four options and one
separator edge. Each terminal meets at most four options and $P$.
A marked vertex has degree at most three, as does the attachment
vertex after padding. All other vertices also satisfy the degree
bound, and the graph is connected and simple. For the cycle rank, a
block with $j$ options contributes $j-1$, for $v+w$ in total: a
variable block contributes one and a clause block its number of
occurrences. Each of the two private vertices per occurrence
contributes one more, and $P$ adds one. Subdividing edges or
attaching a pendant path preserves the rank, giving $v+3w+1$.
\end{proof}

For example, take $F=(x)\land(\neg x)$ and $g=1$. Each variable
option has length five, each literal option has length three, and
the two separators add two edges. Thus $d=13$. Either truth
assignment makes one clause false, so one skip of two extra edges is
necessary and sufficient. A shortest nice path has length $15$, while
the all-skip path used to construct the endpoints has length $17$.
The core has $174$ vertices, including eight connections of $19$
edges each. Choose $B=90$, so the return path has length $167$.
\Cref{lem:earvalue} applies because the cost of crossing between
patterns exceeds $87$, the number of vertices in each color class
of the core. The two endpoints have bottleneck $(167+15)/2=91$, even
though they were constructed using the longer all-skip path.

\subsection{Deciding, recognizing and comparing optimal caps}

In \cref{lem:affine}, the base $B$ places the optimum at a chosen
threshold, and the penalty $g$ separates successive values of the
clause penalty. Both may be functions of the order $n$. For the
upper bounds, \cref{lem:highcert} certifies whether $\kappa\le h$
in the large-cap range. Deciding a promise needs one such
certificate at $b-1$, recognizing an exact value needs the two caps
$h-1,h$, and comparing two values uses a separate high-cap range for
each graph. In the following theorem $a,b,h$ are polynomial-time
computable integer functions of the even order $n$. Assume $2\le
a<b\le n/2$ and $2\le h\le n/2$ whenever the corresponding
thresholds are used. All size conditions are asymptotic, and
completeness uses polynomial-time many-one reductions that respect
the promises.

\Needspace{12\baselineskip}
\begin{theorem}\label{thm:hierarchy}
On simple bipartite graphs the following hold. All three hardness
statements hold on connected graphs of maximum degree at most five.
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=*]
\item With $g=b-a$, the promise $[a,b]$ is $\mathsf{NP}$-complete
whenever $b-1\ge\lceil3n/8\rceil$ and, for some fixed $\varepsilon>0$,
\begin{equation}\label{eq:room}
            \frac{\min\{a,n/2-a\}}{1+g}=\Omega(n^\varepsilon).
\end{equation}
\item Suppose $h-1\ge\lceil3n/8\rceil$ and $n/2-h=\Omega(n^\varepsilon)$
for some fixed $\varepsilon>0$. Deciding $\kappa=h(n)$ is
$\mathsf{DP}$-complete, where $\mathsf{DP}$ consists of differences
of two $\mathsf{NP}$ languages.
\item For input $i=1,2$, write $n_i$ for the order and $\kappa_i$
for the optimum. Given two instances with
$\kappa_i\ge\lceil3n_i/8\rceil$ for each $i$, deciding
$\kappa_1\ge\kappa_2$ is $\Theta_2^{\mathsf P}$-complete. Here
$\Theta_2^{\mathsf P}$ allows deterministic polynomial time with
logarithmically many queries to an $\mathsf{NP}$ oracle. Hardness
holds even when $n_1=n_2$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{(i) A gap.}
On promised inputs the test $\kappa\le b-1$ distinguishes the two
cases. Its $\mathsf{NP}$ certificate comes from \cref{lem:highcert}
at $b-1$, even if $a$ is below the certificate range. For hardness
take a 3-SAT instance, that is, a CNF formula with at most three
literals per clause. Use \cref{lem:affine} with $B=a(n)$ and
$g=b(n)-a(n)$. To choose the output order, double an even $n$ until
its thresholds meet the size condition in the lemma. By \eqref{eq:room}
a polynomial in $S$ bounds the first successful order, so the
thresholds and the graph can be computed in polynomial time.
Satisfiability gives $\kappa=a$, and unsatisfiability gives
$\kappa\ge a+g=b$.

\emph{(ii) An exact value.}
The desired language is the difference between the tests at $h$ and
$h-1$, both in $\mathsf{NP}$. For hardness use the $\mathsf{DP}$-complete
SAT--UNSAT problem~\cite{PapadimitriouYannakakis1982}: the input is
a pair of formulas, the first must be satisfiable and the second
unsatisfiable. We may take the inputs $F_1,F_2$ in 3-CNF. Indeed,
$\mathsf{DP}$ is the class of differences of two $\mathsf{NP}$
languages, and reducing membership in each language separately to
3-SAT on the same input leaves exactly the members of the difference.

For a formula $F$, its \emph{guarded formula} is obtained by
introducing a new variable $z$, replacing each clause $C$ by $\neg
z\lor C$, and adding the unit clause $z$. When $F$ is satisfiable
its guarded formula has penalty zero. Otherwise it has penalty at
least one, and setting $z$ false attains one. Its clauses have at
most four literals. Replace each four-literal clause $A\lor B\lor
C\lor D$ by $(A\lor B\lor w')\land(\neg w'\lor C\lor D)$ using a
fresh $w'$. For fixed old values, if some literal is true then a
suitable $w'$ satisfies both clauses. If all are false, either value
of $w'$ violates exactly one. This replacement preserves the minimum
penalty and leaves clauses with at most three literals.

Use two disjoint copies of the guarded $F_1$ and one of the guarded
$F_2$, with separate variables in each copy. Their total minimum is
one precisely for a yes-instance of SAT--UNSAT. Set $B=h(n)-1$ and
$g=1$. The hypotheses again leave polynomial room to choose an order
meeting \cref{lem:affine}. The bottleneck equals $h(n)$ exactly when
the total penalty is one.

\emph{(iii) A comparison.}
The promise puts $\kappa_i$ in $[\lceil3n_i/8\rceil,n_i/2]$.
Every cap in this interval is in the certificate range of
\cref{lem:highcert}, so we can find each value by binary search
with $O(\log n_i)$ queries to an $\mathsf{NP}$ oracle. Compare the two values.

For hardness, comparing maximum clique sizes is
$\Theta_2^{\mathsf P}$-complete~\cite[abstract]{SpakowskiVogel2000}.
Taking complements, we may compare the maximum independent-set sizes
$\alpha_1,\alpha_2$ of two nonempty graphs. Equalize their orders by
adding a clique of new vertices to the smaller graph, with each new
vertex adjacent to every old vertex. Its independence number is
unchanged, since any independent set using a new vertex is a
singleton.

For each resulting graph of order $N$, introduce a unit clause $x_v$
per vertex and $N+1$ copies of $\neg x_u\lor\neg x_v$ per edge $uv$.
The all-false assignment costs $N$, whereas selecting both endpoints
of an edge costs more than $N$. Thus an optimal assignment selects
an independent set and its minimum penalty is $N-\alpha_i$. Apply
\cref{lem:affine} to both formulas at the same sufficiently large
even $n$, with $B=\lceil2n/5\rceil$ and $g=1$. Both optima are at
least $B$ and so meet the promise. The larger optimum belongs to the
graph with the smaller independence number, so output the second
matching instance first.
\end{proof}

We now compare the two regimes at one no threshold, using the
simpler algorithm of \cref{thm:improvement}. \Cref{thm:additive}
will handle every fixed positive linear width.

\begin{corollary}\label[corollary]{cor:common-threshold}
On connected simple bipartite graphs of maximum degree at most
five, fix $b=\lceil9n/20\rceil$. For sufficiently large even $n$,
the following hold.
\[
\begin{array}{cl}
\text{Yes threshold }a & \text{Complexity of }[a,b]\\[2pt]
\lfloor3n/10\rfloor & \text{deterministic polynomial time},\\
b-\lceil n^{1-\varepsilon}\rceil & \text{$\mathsf{NP}$-complete for each fixed
rational }0<\varepsilon<1.
\end{array}
\]
\end{corollary}
\begin{proof}
The first statement follows from \cref{thm:improvement}. In the
second, $b-a=\lceil n^{1-\varepsilon}\rceil$ and $b-1\ge\lceil3n/8\rceil$
for sufficiently large $n$. Both $a$ and $n/2-a$ are linear in $n$,
whereas $1+g$ has order $n^{1-\varepsilon}$. The ratio in
\eqref{eq:room} therefore has order $n^\varepsilon$. The thresholds
are computable by integer powering and comparison, so
\cref{thm:hierarchy}(i) applies.
\end{proof}

At $h=\lceil2n/5\rceil$, \cref{thm:hierarchy}(i) with $a=h$,
$b=h+1$ gives $\mathsf{NP}$-completeness of deciding $\kappa\le h$,
and \cref{thm:hierarchy}(ii) gives $\mathsf{DP}$-completeness of
deciding $\kappa=h$. \Cref{thm:hierarchy}(i) also gives
$\mathsf{NP}$-completeness of deciding whether $\kappa\le h$ at
$h=p-\lceil p^\alpha\rceil$ for every fixed rational $0<\alpha<1$.

%% file: clause-path.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,line width=1pt,
  point/.style={circle,draw,fill=white,inner sep=1.6pt},
  left shore/.style={point,fill=black},
  route/.style={line width=1.7pt}]

\node at (2.12,1.32) {Variable block};
\node at (8.12,1.32) {Clause block};
\node[point,label=left:$s$] (s) at (0,0) {};
\node[left shore,label=above:$l_1$] (separator-left) at (4.2,0) {};
\node[point,label=above:$r_1$] (separator-right) at (5.66,0) {};
\node[left shore,label=right:$t$] (t) at (10.58,0) {};

\node[left shore] (true-left) at (1.2,.62) {};
\node[point] (true-right) at (3.03,.62) {};
\node[left shore] (false-left) at (1.2,-.62) {};
\node[point] (false-right) at (3.03,-.62) {};
\draw[route] (s)--(true-left)--(true-right)--(separator-left);
\draw (s)--(false-left)--(false-right)--(separator-left);
\draw[route] (separator-left)--(separator-right);
\node[above] at (2.12,.7) {$x=\mathrm{true}$};
\node[below] at (2.12,-.7) {$x=\mathrm{false}$};
\node at (2.12,-.38) {$\ast$};

\node[left shore] (literal-left) at (6.9,.62) {};
\node[point] (literal-right) at (9.34,.62) {};
\node[left shore] (skip-left) at (6.45,-.62) {};
\node[point] (skip-first) at (7.56,-.62) {};
\node[left shore] (skip-second) at (8.68,-.62) {};
\node[point] (skip-right) at (9.8,-.62) {};
\draw (separator-right)--(literal-left)--(literal-right)--(t);
\draw[route] (separator-right)--(skip-left)--(skip-first)--
  (skip-second)--(skip-right)--(t);
\node[above] at (8.12,.7) {literal $x$};
\node[below] at (8.12,-.7) {skip};
\node at (8.12,.38) {$\ast$};

\draw[dotted,rounded corners=4pt]
  (s)--(0,-1.47)--(10.58,-1.47)--(t);
\node[below] at (5.29,-1.5) {Private return path $P$};
\end{tikzpicture}
\caption{The blocks for $F=(x)$ at $g=1$. The thick path $Q_0$
sets $x$ true and takes the five-edge skip option. For the same
assignment, the three-edge literal option gives a shorter nice
path. Stars mark the two marked pairs, which are joined by the
connections in \cref{fig:occurrence}.
Filled vertices lie in the left color class. The dotted path $P$
stands for the private return path, with its internal vertices
omitted. A perfect matching off $P\cup Q_0$ extends by either
alternating half of this cycle to give an endpoint matching.}
\label{fig:clause-path}
\end{figure}

%% file: occurrence.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line width=1pt,pair/.style={line width=1.5pt},
 long/.style={dashed},dot/.style={circle,draw,fill=white,
 inner sep=1.6pt}]
\node[dot,label=left:{private right}] (r) at (0,0) {};
\node[dot,fill=black,label=right:{private left}] (l) at (6,0) {};
\foreach \row/\y/\lab/\side in {a/.57/{variable pair}/above,b/-.57/{clause pair}/below}{
 \node[dot,fill=black] (\row L) at (2.05,\y) {};
 \node[dot] (\row R) at (3.95,\y) {};
 \draw[pair] (\row L)--node[\side,inner sep=2pt]{\lab}(\row R);
 \draw[long] (r)--node[midway,fill=white,inner sep=1pt]{$W$}(\row L);
 \draw[long] (l)--node[midway,fill=white,inner sep=1pt]{$W$}(\row R);
}
\end{tikzpicture}
\caption{The connections for one literal occurrence. Filled vertices are in the left color class. Each dashed connection
is a private odd path of $W$ edges, longer than the all-skip route. If the chosen
block options leave a marked pair intact, its two ends can match both private vertices. Removing
both pairs leaves neither private vertex a possible partner along
these paths.}\label{fig:occurrence}
\end{figure}

%% file: connectivity.tex
\subsection{When one pair determines connectivity}\label{sec:global}

In the preceding reductions the given pair attains $K(G)$ by
construction. For an arbitrary bipartite graph, a similar pair
can be found efficiently when $K(G)$ is large. The key is to look
at the components just before the flip graph becomes connected.

\begin{theorem}\label{thm:global-pair}
Let $G$ be a simple bipartite graph on $n=2p$ vertices with a
perfect matching. Put $k=K(G)$. If $k>5n/12$, then
$\mathcal F_{k-1}(G)$ has exactly two components. Two perfect
matchings $X,Y$ lie in the same component if and only if
$|X\cap Y|>p-k$. In particular, for any $X$, every $Y$ minimizing
$|X\cap Y|$ satisfies $\kappa_G(X,Y)=K(G)$.
\end{theorem}
\begin{proof}
Put $r=p-k$, so $p>6r$. If two matchings share more than $r$ edges,
they differ on cycles of total cost less than $p-r=k$. Flipping
those cycles one at a time puts the matchings in the same component
at cap $k-1$. This proves the ``if'' direction of the equivalence.

Increasing the cap from $k-1$ to $k$ connects the flip graph.
Hence some flip of cost $k$ joins matchings $A_0,A_1$ in different
components at cap $k-1$. Its cycle $C$ is induced. A chord would
split the flip into two strictly cheaper flips as in the proof of
\cref{lem:highcert}, and these would join the two components at cap
$k-1$. Let $E_i=A_i\cap E(C)$ for $i=0,1$.

Only $2r$ vertices lie outside $C$. Every perfect matching $M$
therefore uses at least $p-2r$ edges of $C$, since each edge off
the induced cycle meets an outside vertex. These edges lie in $E_0$
or in $E_1$. As $p-2r>2r$, some $E_i$ shares more than $r$ edges
with $M$, and $M$ lies in the component of $A_i$. This accounts for
every matching, so there are exactly two components.

Let $M,N$ lie in the component of $A_i$. Each shares at most $r$
edges with $A_{1-i}$ and at most $2r$ edges with the exterior.
Every edge of $C$ outside $A_{1-i}$ lies in $E_i$, so each contains
at least $p-3r$ edges of $E_i$. Since $|E_i|=k$, we have
\[
       |M\cap N|\ge 2(p-3r)-k=p-5r>r .
\]
This proves the equivalence. For the last statement, fix $X$.
Every matching in the other component shares at most $r$ edges
with $X$, and every other matching shares more. So every minimizer
$Y$ of $|X\cap Y|$ lies in the other component. The least cap
joining $X$ to such a $Y$ is $k$.
\end{proof}

\Needspace{10\baselineskip}
The conclusion can fail at smaller caps (\cref{fig:three-squares}).
Take three disjoint squares and choose two adjacent vertices in
each square $i$, a left vertex $u_i$ and a right vertex $v_i$, with
indices modulo three. Add the edges $u_i v_{i+1}$. A perfect
matching uses all three new edges or none, since each square must
lose equally many vertices of each color to the new edges. The
eight matchings using no new edge are connected by square flips.
Just one matching uses all three new edges. Reaching it costs at
least three, and a six-cycle on the $u_i,v_i$ suffices from the
matching $X$ containing every $u_i v_i$. Thus $K(G)=3$, although
the graph has twelve vertices and $5n/12=5$. Yet flipping each
square once from $X$ gives a matching $Y$ with $|X\cap Y|=0$ and
$\kappa_G(X,Y)=2$.
\input{three-squares}

\begin{corollary}\label[corollary]{cor:global}
Let $G$ range over connected simple bipartite graphs of maximum
degree at most five that have a perfect matching. For the global
promise, both conclusions of \cref{cor:common-threshold} hold on
this class. Deciding whether $\mathcal F_{\lceil9n/20\rceil-1}(G)$
is connected is $\mathsf{NP}$-complete on the same class.
\end{corollary}
\begin{proof}
Let $b>5n/12$. We reduce the global promise to the pair promise
without changing $G$. Find any perfect matching $X$.
Give its edges weight one and all other edges weight zero.
A minimum-weight perfect matching $Y$ minimizes $|X\cap Y|$.
Both steps take polynomial time and use no knowledge of $K(G)$.
If $K(G)\le a$, every pair has bottleneck at most $a$.
If $K(G)\ge b$, \cref{thm:global-pair} gives
$\kappa_G(X,Y)=K(G)\ge b$. Thus any algorithm for the pair promise
decides the global promise. Since $\lceil9n/20\rceil>5n/12$, the
algorithm and the $\mathsf{NP}$ upper bound in
\cref{cor:common-threshold} apply at $b=\lceil9n/20\rceil$.

For hardness, \cref{lem:affine} constructs a pair with
$\kappa_G(X,Y)=K(G)$. Dropping the endpoints in the reduction of
\cref{thm:hierarchy}(i) therefore preserves both cases. This proves
the first statement. Finally take $a=b-1$. The ratio in
\eqref{eq:room} is linear in $n$ and $b-1\ge\lceil3n/8\rceil$ for
all sufficiently large even $n$. The same two reductions apply,
and integrality makes the yes case exactly connectivity at cap
$b-1$. The finitely many smaller orders can be checked by enumeration.
\end{proof}

%% file: three-squares.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.70, line width=1pt,
  v/.style={circle,draw,fill=white,inner sep=1.6pt},
  m/.style={line width=1.7pt},
  other/.style={dashed,black!55}]
\foreach \shiftx/\panel/\name in {-6.1/0/Y,0/1/X,6.1/2/Z}{
  \begin{scope}[xshift=\shiftx cm]
    \foreach \angle in {0,-120,-240}{
      \begin{scope}[rotate=\angle]
        \coordinate (v) at (-.5,{sqrt(3)/2});
        \coordinate (u) at ( .5,{sqrt(3)/2});
        \coordinate (a) at (-.5,{1+sqrt(3)/2});
        \coordinate (b) at ( .5,{1+sqrt(3)/2});
        \draw[other] (u)--(b)--(a)--(v)--(u)--(1,0);
        \ifcase\panel
          \draw[m] (u)--(b) (v)--(a);
        \or
          \draw[m] (u)--(v) (a)--(b);
        \or
          \draw[m] (u)--(1,0) (a)--(b);
        \fi
      \end{scope}
    }
    \foreach \angle in {0,-120,-240}{
      \begin{scope}[rotate=\angle]
        \node[v] at (-.5,{sqrt(3)/2}) {};
        \node[v,fill=black] at (.5,{sqrt(3)/2}) {};
        \node[v,fill=black] at (-.5,{1+sqrt(3)/2}) {};
        \node[v] at (.5,{1+sqrt(3)/2}) {};
      \end{scope}
    }
    \node at (0,-1.92) {$\name$};
  \end{scope}
}
\draw[{Stealth}-{Stealth}] (-4.15,0)--node[above,font=\footnotesize] {$\kappa=2$} (-1.95,0);
\draw[{Stealth}-{Stealth}] (1.95,0)--node[above,font=\footnotesize] {$\kappa=3$} (4.15,0);
\end{tikzpicture}
\caption{Thick edges form the matchings. Three square flips take
$X$ to the disjoint matching $Y$. The central six-cycle takes $X$
to $Z$, the only matching using the three edges between squares.
At cap two, $Z$ is isolated.}
\label{fig:three-squares}
\end{figure}

%% file: additive.tex
\section{An additive approximation scheme}\label{sec:additive}

An additive error of $\eta n$ lets us treat all flips of cost at most
$\eta n$ alike. The key is to group the perfect matchings into
polynomially many classes so that these flips connect each class.

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:additive}
For every fixed rational $\eta>0$, there is a deterministic
polynomial-time algorithm on simple bipartite graphs of order $n$
with a perfect matching that gives upper estimates
\[
 \kappa_G(X,Y)\le z_{X,Y}\le\kappa_G(X,Y)+\eta n,\qquad
 K(G)\le z_G\le K(G)+\eta n .
\]
The pair estimate takes the specified perfect matchings $X,Y$ as
input. The global estimate needs only $G$.
\end{theorem}

In particular, for any fixed rational $\delta>0$ we can decide both
promises when $b-a=\lfloor\delta n\rfloor$ and the thresholds are
admissible. Take $\eta=\delta/3$ and accept if and only if the
estimate is below $b$. On a yes-instance the estimate is at most
$b-\lfloor\delta n\rfloor+\delta n/3<b$, using
$\lfloor\delta n\rfloor\ge\delta n/2$ for $\delta n\ge1$. On a
no-instance it is at least $b$. The polynomial degree depends on the
accuracy $\eta$. There is no degree bound on the input graph.

Here is the plan of the algorithm. Fix a cap $h$ proportional to $n$.
We partition the vertices into a bounded number of parts so that a
perfect matching uses only a bounded number of edges between parts.
Matchings using the same such edges can reach each other at cap $h$.
This leaves polynomially many classes. To join two classes, we
must choose a matching in each so that they disagree on as few edges
as possible. Inside each part, these two matchings are perfect
matchings after slightly different vertex deletions. We approximate
their minimum disagreement by cutting the part along levels of an
assignment dual, that is, along the dual potentials of a
minimum-cost assignment problem. Errors add over disjoint parts,
while a route through the classes takes only the largest cost of a
step.

\subsection{A cut forced by a critical flip}

For a bipartite graph $H$ and a perfect matching $M$, contract each
matched pair to one vertex. Put an arc $i\to j$ if the left vertex
of pair $i$ is adjacent to the right vertex of pair $j$. Loops may
be ignored. We call the resulting directed graph the $M$-direction,
the term of Hatzel, Rabinovich and
Wiederrecht~\cite[Definition~2.1 of the full version]{HatzelEtAl2019}.
A flip on a cycle alternating with $M$ contracts to a directed
cycle.

A graph is \emph{matching covered} if every edge lies in a perfect
matching. For matching covered graphs,
the same authors~\cite[\S2 and Definition~4.1
of the full version]{HatzelEtAl2019} call the maximum number of edges
of one perfect matching across a cut its \emph{matching porosity}.
We use the same count on any graph with a perfect matching. We need
only a bounded number of cuts. A cut can have many graph edges even
when every perfect matching uses few of them.

\begin{lemma}\label[lemma]{lem:forcedcut}
Suppose $H$ has a perfect matching, at most $p$ vertices on each side,
and $K(H)>h$, where $h\ge5$ is an integer. Set
$d=\lfloor(h+1)/6\rfloor$. There is a set $U$ of left vertices with
\[
 d\le |U|\le |V(H)|/2-2d,\qquad
 |N_H(U)|\le |U|+\lceil p/d\rceil .
\]
\end{lemma}
\begin{proof}
Put $k=K(H)$. Since $\mathcal F_k(H)$ is connected and
$\mathcal F_{k-1}(H)$ is disconnected, some flip of cost $k$ joins
two different components at cap $k-1$. Call this flip \emph{critical}.
Let $C$ be its cycle and $M$ its starting matching. Index the
matched pairs of $C$ by $\mathbb Z_k$ so that $M$ uses $L_iR_i$ and
the other half uses $L_iR_{i+1}$. The cycle therefore gives a
directed $k$-cycle in the $M$-direction. Call its vertices the
\emph{cycle pairs}.

We claim that the length of any directed path between cycle pairs
is at least their \emph{undirected} distance on the contracted
cycle. Cut the path at every visit to a cycle pair. Consider a
segment of $\ell$ arcs from pair $i$ to pair $j$, with $i\ne j$.
Expanding the pairs gives a path $R$ of length $2\ell-1$ from $L_i$
to $R_j$. Its first and last edges are outside $M$, and it
alternates through matched pairs off $C$.

Suppose $R$ were shorter than both arcs of $C$ between its ends.
Use $R$ first with the arc whose end edges are in $M$. After this
flip the first and last edges of $R$ are matched, so $R$ alternates
with the other arc. The second flip restores every pair off $C$ and
completes the original exchange on $C$. Thus two flips would have
the effect of the critical flip. Each new cycle is shorter than
$2k$, so each flip costs less than $k$. This contradicts
criticality. Hence some arc of $C$ between the ends of $R$ is no
longer than $R$. Thus, writing $d_{\rm cyc}$
for distance on the contracted cycle, we obtain
\[
 2d_{\rm cyc}(i,j)=\operatorname{dist}_C(L_i,L_j)
 \le \operatorname{dist}_C(L_i,R_j)+1\le 2\ell .
\]
The bound is immediate for coincident ends. Summing it over the
segments of a directed path and applying the triangle inequality
proves the claim.

By the claim, the cycle pairs within directed distance $t$ of pair
zero are those at cyclic distance at most $t$. Take the directed
ball of radius $t$ from pair zero. For $d\le t<2d$ it contains at
least $t+1$ cycle pairs and at most $2t+1$. At least $2d$ cycle
pairs remain outside because $k\ge6d$. The next layers of these $d$
balls are disjoint, so one has size at most $p/d$. Choose that $t$
and take the left vertices of its ball as $U$. Every neighbor of $U$
lies in the right vertex of a pair of the ball or of its next
layer. Hence $|N_H(U)|\le |U|+\lceil p/d\rceil$. The ball has at
least $d$ pairs and leaves out at least $2d$ of the $|V(H)|/2$ pairs,
which gives the bounds on $|U|$.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Partitioning without knowing the critical flip}

Write $O_\rho(1)$ for a bound that depends only on $\rho$. Call a set
of edges between parts \emph{feasible} if its edges are disjoint and
each part has a perfect matching avoiding their endpoints.

\begin{lemma}\label[lemma]{lem:partition}
Fix a constant $\rho>0$. For any integer $h\ge\rho n$ we can
partition a bipartite graph $G$ with a perfect matching into
$O_\rho(1)$ parts in deterministic polynomial time so that
\begin{enumerate}[nosep,label=\textup{(\roman*)}]
\item every perfect matching uses at most $O_\rho(1)$ edges between
parts, and
\item for every feasible set of edges between parts, the graph left
in each part after their endpoints are removed has connectivity
threshold at most $h$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $h\ge n/2$ use one part. For $h<5$ we can use singleton parts
since $n<5/\rho$. We may therefore assume $5\le h<n/2$.
Fix any perfect matching $F$ of $G$. It will serve as the reference
for every cut, even when the matchings being compared use different
edges. Start with one part and keep every part a union of pairs
of $F$. Write $n=2p$,
$d=\lfloor(h+1)/6\rfloor$, and $c=\lceil p/d\rceil$. Both $p/d$
and $c$ are bounded in terms of $\rho$, because $h\ge\rho n$.
Maintain an upper bound $q$,
initially zero, on the total number of edges between parts in any
one perfect matching. The algorithm repeats a search and, when the
search succeeds, a split.

\emph{Search.}
Consider a part indexed by a set $S$ of pairs of $F$, and use the
$F$-direction restricted to $S$. Write $\Gamma_S(U)$ for the indices
in $S\setminus U$ receiving an arc from $U$. Look for $U\subset S$
with
at least $d$ pairs on either side of the cut and with
$|\Gamma_S(U)|\le q+c$. The following search
is guaranteed to succeed if a witness exists with at least $2d$
pairs outside.

Enumerate sets $Z\subseteq S$ of size at most $q+c$. For each $Z$,
start with $U=\varnothing$. For each $x\in S\setminus Z$ in turn,
let $R_x$ be the set reachable from $x$ after deleting $Z$, including
$x$ itself. Replace $U$ by $U\cup R_x$ whenever the union has size
at most $|S|-d$. Return $U$ as soon as $|U|\ge d$. Every such union
is closed under outgoing arcs except for arcs to $Z$.

To verify the guarantee, let $W$ be a witness with $|S\setminus W|\ge2d$
and consider the iteration with $Z=\Gamma_S(W)$. Deleting $Z$ leaves
no arc from $W$ to its complement, so $R_x\subseteq W$ for $x\in W$.
Until success,
$|U\cup R_x|\le(d-1)+(|S|-2d)<|S|-d$,
and the union is always made. Thus every index of $W$ joins $U$ by
the time it is scanned, unless the search has already succeeded.
Since $|W|\ge d$, this proves the guarantee for any scan order.

\emph{Split.}
Separate the pairs of a successful $U$ from the rest of $S$.
In any perfect matching at most $q+c$ edges go from the left of
$U$ to the right of $S\setminus U$, since their right endpoints
receive arcs from $U$, and at most $q$ more go to
other old parts. Since $U$ consists of whole pairs, as many
matching edges enter as leave. Thus $5q+2c$ is a valid new bound,
counting the old $q$ and at most $2(2q+c)$ additional edges.
Each new part has at least $d$ pairs, so there are at most
$i\le p/d=O_\rho(1)$ splits. After $i$ splits the recurrence
gives $q=c(5^i-1)/2$. Hence each search enumerates only
polynomially many sets $Z$ for fixed $\rho$.

\emph{Stop.}
Suppose all searches fail, and fix any feasible set of edges between
parts. Consider one part with index set $S$. Write $G_S$ for the
graph on the pairs of $S$ and $H$ for the graph left after deleting
the endpoints of the fixed edges. Then $H$ has a perfect matching
and at most $p$ vertices on each side. Suppose $K(H)>h$.
\Cref{lem:forcedcut} applies with the same $d$ and gives a left set
$T$ in $H$. Let $U$ be its indices under $F$.

Some vertices of $T$ may have lost their $F$-partners, which are
endpoints of fixed edges. In $G_S$,
all $|T|$ partners belong to $N_{G_S}(T)$, and the other neighbors
correspond exactly to $\Gamma_S(U)$. Restoring the deleted vertices
adds at most $q$ right neighbors. Hence
\[
 |\Gamma_S(U)|=|N_{G_S}(T)|-|T|
 \le |N_H(T)|+q-|T|\le c+q .
\]
Also $d\le |U|=|T|\le |V(H)|/2-2d\le |S|-2d$.
The search would therefore have succeeded. This contradiction
shows $K(H)\le h$, for every part and every feasible choice of
edges between parts.
\end{proof}

Call the set of edges of a matching between parts its \emph{signature}.
In the two degenerate cases take $q=0$ for one part and $q=p$ for
singleton parts.
With at most $q$ inter-part edges
per matching, there are at most $(1+|E(G)|)^q$ candidate signatures.
Test each for feasibility, first for disjointness and then for a
perfect matching in each part after removing the endpoints of its
edges.
All matchings with one feasible signature communicate at cap $h$,
by \cref{lem:partition}, changing one part at a time. Different
signatures may also communicate at that cap.

%% file: boundary.tex
\subsection{Comparing matchings with prescribed deletions}\label{sec:deletions}

In a part with vertex set $V$, two signatures may cover different
sets $A,B\subseteq V$ of its vertices, through their edges to other
parts. The matchings realizing the two signatures inside the part
are then perfect matchings of $H-A$ and of $H-B$, where $H$ is the
graph of the part. For a bipartite graph $H$ on $V$ let
\[
  D(H,A,B)=\min_{M,N}|N\setminus M|,
\]
where $M$ is a perfect matching of $H-A$ and $N$ of $H-B$.
Call such a pair $(M,N)$ a \emph{feasible pair} and $|N\setminus M|$
its \emph{cost}. The value is infinite if no feasible pair exists.
The order of the arguments matters when $|A|\ne|B|$. Minimizing
this cost maximizes the intersection, as in two-stage matching
\cite{ChimaniEtAl2022}. Here the two graphs come from a single
graph by deleting a bounded number of vertices. We allow the two
color classes of $H$ to have different sizes. Only $H-A$ and $H-B$
need to admit perfect matchings.

\begin{lemma}\label[lemma]{lem:boundary}
Fix integers $j,u\ge0$. If $|A\cup B|\le u$, we can detect
infeasibility or find a feasible pair in deterministic polynomial
time with cost at most
\[
                   D(H,A,B)+\frac{2|V|}{j+2}.
\]
\end{lemma}
\begin{proof}
We induct on $j$, proving the statement for every fixed $u$
at each step. This is necessary because $u$ grows in the recursive
calls.
Write $m=|V|$. Choose an arbitrary feasible $M$, then minimize
$|N\setminus M|$ with $M$ fixed by a minimum-cost assignment
on $H-B$. The edge cost $c_e$ is zero on $M$ and one elsewhere.
The two feasibility tests are independent. If either fails, no pair
exists. If $w=|N\setminus M|\le 2m/(j+2)$, return this pair, since
$D(H,A,B)\ge0$. This includes $j=0$. If $u=0$ then $w=0$.

We may assume $w>2m/(j+2)$ from now on. The error bound comes from
decomposing $H$ along the dual of the assignment problem just
solved.

\emph{The levels.}
Take integer assignment potentials $\pi$ on $V\setminus B$
satisfying, for every edge $xy$ of $H-B$
with $x$ on the left,
\[
  \pi(x)-\pi(y)\le c_{xy},\qquad
  \pi(x)-\pi(y)=c_{xy}\quad\text{if }xy\in N.
\]
These are the usual assignment labels~\cite{Munkres1957}.
One can also compute them directly. For each $xy\in N$ and
each neighbor $z$ of $x$ in $H-B$, put an arc $y\to z$ of
weight $c_{xy}-c_{xz}$. On a positive cycle, replacing each $xy$
by $xz$ would reduce the cost of $N$ by the weight of the cycle, so
none exists. Let $\pi(z)$ be the maximum weight of a walk ending
at $z$ with arbitrary start, allowing an empty walk. Removing
cycles does not decrease the weight, so $m$ rounds of arc
relaxation suffice. Set $\pi(x)=\pi(y)+c_{xy}$ for $xy\in N$. Each
arc gives $\pi(z)\ge\pi(y)+c_{xy}-c_{xz}$, as required.

Write $V_t=\{v\in V\setminus B:\pi(v)=t\}$ and
$P_t=\{v\in V\setminus B:\pi(v)\ge t\}$ for the \emph{levels} and
\emph{prefixes}. Let $\Delta_t$ be the number of left vertices in
$P_t$ minus the number of right vertices there. We claim
\begin{equation}\label{eq:layers}
 0\le \Delta_t
   =|\{xy\in N\setminus M:x\in V_t\text{ on the left}\}|
   \le u,\qquad \sum_t\Delta_t=w .
\end{equation}
Indeed, an edge of $N$ either stays on one level or goes from a
left vertex down one level, depending on whether it lies in $M$.
Thus only edges going from $V_t$ to $V_{t-1}$ contribute to the
imbalance of $P_t$. This gives the equality and the lower bound in
\eqref{eq:layers}. For the upper
bound, a left vertex in $P_t$ matched by $M$ to a vertex outside
$B$ has its partner in $P_t$, by the zero-cost inequality.
Exceptions are unmatched left vertices in $A\setminus B$ and
left vertices matched into $B\setminus A$. Together they number
at most $u$. This proves \eqref{eq:layers}.

\emph{Small levels account for many vertices.}
Put $L=(j+2)u$. Call a nonempty level \emph{small} if it contains
at most $L$ vertices. Any other level has more than $L$ vertices,
so there are at most $m/L$ of them. By \eqref{eq:layers} their
total contribution to $w$ is at most $um/L=m/(j+2)$. Since
$w>m/(j+2)$, the small levels contribute more than $m/(j+2)$.
The contribution of a level counts edges of $N$ with distinct left
endpoints, so the small levels contain more than $m/(j+2)$ distinct
left vertices.

\emph{Every feasible pair crosses the selected cuts sparsely.}
Arrange the vertices in blocks and cut between consecutive ones.
Place $B$ first as a separate block if nonempty. Order the
nonempty levels by decreasing potential. Keep each small level
as a block and merge each maximal run of larger levels into one
block. Apart from the cut just after $B$, each internal block
boundary has prefix $B\cup P_t$ for some $t$ with at least one
of $V_t,V_{t-1}$ of size at most $L$. If levels are missing, use
the boundary immediately next to the small level.

Consider \emph{any} perfect matching on $H-A$ or $H-B$.
Let $a$ count its edges from a left vertex inside the prefix to
a right vertex outside, and $b$ those in the reverse direction.
At most $u$ of the former start in $B$, because $|B|\le u$.
On every other such edge $xy$, we have $\pi(x)-\pi(y)\le c_{xy}\le1$,
and the potential drops by at least one because $x$ lies in the
prefix and $y$ outside. It drops by exactly one, so the edge goes
from $V_t$ to $V_{t-1}$. One of these levels is small or empty,
and the matching uses each of its vertices at most once. Thus
$a\le L+u$.

The imbalance of the covered vertices in the prefix, left minus
right, is $a-b$. For $H-B$ this is $\Delta_t\ge0$. For $H-A$ the
covered vertices in the prefix differ from $P_t$ by adding
$B\setminus A$ and removing $P_t\cap A$, at most $u$
vertices in total. Hence $a-b\ge-u$ and $b\le L+2u$.
Each matching therefore uses at most
\[
                         C=2L+3u
\]
edges across each boundary. This also covers the cut just after
$B$, where every crossing edge has an endpoint among the at most $u$
vertices of $B$.

\emph{Dynamic program.}
We now compute an approximate feasible pair by sweeping the blocks
$S_1,\ldots,S_r$ in order. A \emph{state} at a cut records two sets
of crossing edges, one per matching, each of size at most $C$.
Require each set to be a matching, avoiding $A$ for $M$ and $B$ for
$N$. Use empty sets at both ends of the order. For a block $S=S_i$,
consider consecutive states $(P,Q)$ and $(P',Q')$, with the first
coordinate for $M$. Require $P\cup P'$ and $Q\cup Q'$ each to be a
matching. Every edge avoiding $S$ must have the same status at both
cuts in its coordinate (\cref{fig:blocks}). These conditions
propagate every crossing edge from its first endpoint to its
second.
\input{blocks}

Write $V(F)$ for the endpoints of an edge set $F$. Inside $S$, both
matchings must avoid the crossing edges at the two cuts. The
remaining problem there has graph $H[S]$ and deletions
\[
 A_S=S\cap(A\cup V(P\cup P')),\qquad
 B_S=S\cap(B\cup V(Q\cup Q')).
\]
Their union has size at most $u+4C$, since an edge crossing an
adjacent cut has at most one endpoint in $S$. Solve this problem
exactly by enumeration for a small level or the block $B$.
For a merged block use the inductive algorithm with parameter
$j-1$ and bound $u+4C$. Discard infeasible transitions. Write
$d_i(P,Q,P',Q')$ for the returned cost inside $S$.
Starting with $T_0(\varnothing,\varnothing)=0$, compute
\[
 T_i(P',Q')=\min_{P,Q}
 \left\{T_{i-1}(P,Q)+d_i(P,Q,P',Q')+|(Q'\setminus P')\setminus Q|\right\}.
\]
The minimum runs over feasible transitions and is infinite if none
exists. The last term counts each inter-block edge used only by the second
matching once, at its first cut. Store the minimizing predecessor
and local solutions at every finite entry.

\emph{Correctness and error.}
Every feasible pair induces a valid sequence of states by the
crossing bound, and the terms along this sequence add up to its
cost. Conversely, a chosen edge between distinct blocks
appears at every cut between its endpoints. At either endpoint its
vertex is removed from the corresponding internal problem. All
other required vertices are covered exactly once inside their own
blocks. Backtracking from $T_r(\varnothing,\varnothing)$ therefore
gives a feasible pair of the recorded cost.

Now fix the state sequence of an optimum pair. Its restrictions
inside the blocks are feasible for the corresponding local problems,
and the table can only improve on the cost it obtains along this
sequence. Only merged blocks incur error. They contain at most
$m-m/(j+2)$
vertices altogether by the small-level count. Thus the error is
at most
\[
 \frac{2}{j+1}\left(m-\frac{m}{j+2}\right)=\frac{2m}{j+2}.
\]
Finally we bound the running time. There are $O(m^{2C})$ choices for
a set of at most $C$ edges, so at most $O(m^{8C})$ pairs of
consecutive states per block. There
are at most $m$ blocks. The exact blocks have bounded size. For a
merged block, $u+4C$ depends only on $j,u$, so the induction
hypothesis at $j-1$ gives polynomial time per transition.
The table never enumerates whole sequences of states.
\end{proof}

%% file: blocks.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.82cm,font=\small,line width=1pt,
    leftv/.style={circle,inner sep=1.8pt,fill=black},
    rightv/.style={circle,inner sep=1.5pt,draw,fill=white}]
  \fill[black!6] (3,0) rectangle (7,3);
  \foreach \x/\lab in {3/{(P,Q)},7/{(P',Q')}}{
    \draw[dashed,black!70] (\x,-.12)--(\x,3.25);
    \node[above] at (\x,3.22) {$\lab$};}
  \node at (1.3,2.67) {Earlier blocks};
  \node at (5,2.67) {Block $S$};
  \node at (8.7,2.67) {Later blocks};
  \draw (1.2,1.96) node[leftv]{} -- node[above] {$e$} (8.8,1.96) node[rightv]{};
  \draw (1.65,1.13) node[rightv]{} -- node[above] {$f$} (4,1.13) node[leftv]{};
  \draw (6,1.13) node[rightv]{} -- node[above] {$g$} (8.35,1.13) node[leftv]{};
  \draw (4.1,.35) node[leftv]{} -- node[above] {$i$} (5.9,.35) node[rightv]{};
\end{tikzpicture}
\caption{The cut states $(P,Q)$ and $(P',Q')$ before and after
block $S$, and four edges of the second matching. Edge $e$ skips $S$ and
must occur in both $Q$ and $Q'$. Edge $f$ ends in $S$, and $g$ starts
there in the block order. Of these three edges, only $g$ is charged
at this step if absent from the first matching. Edge $i$ is handled
inside $S$. Black and white indicate the two color classes.}
\label{fig:blocks}
\end{figure}

%% file: quotient.tex
\subsection{The graph of signatures}

Use the partition of \cref{lem:partition} at cap $h$. Take the
complete graph on the feasible signatures, the \emph{graph of
signatures}. For signatures $P,Q$ let
\[
 w(P,Q)=\min\{|Y\setminus X|:X\text{ has signature }P,\
                              Y\text{ has signature }Q\}.
\]
These weights are symmetric since perfect matchings have the same
size. The two signatures fix the inter-part edges. Choices inside
distinct parts are independent. Consequently, writing $S$ for a
part and $V(P)$ for the endpoints of $P$, we have
\begin{equation}\label{eq:sigcost}
 w(P,Q)=|Q\setminus P|+
 \sum_S D\big(G[S],S\cap V(P),S\cap V(Q)\big).
\end{equation}
Each inter-part edge meets $S$ at most once, so the union of
the two deletion sets in the $S$-term has size at most $2q$, where
$q$ bounds
the size of one signature. The two matchings can use different numbers
of internal edges in the same part. This is why the order of the two
deletions in \eqref{eq:sigcost} matters.

The graph of signatures decides connectivity in the flip graph.
For any integer $t\ge h$, two perfect matchings communicate at cap
$t$ exactly when their signatures communicate using edges of weight
at most $t$. The two directions use different facts.

\emph{Projection.} Suppose two perfect matchings communicate at cap
$t$. Project a route of cost at most $t$ to its sequence of
signatures and omit repeated consecutive signatures. A flip changing
the signature from $P$ to $Q$ has cost at least $w(P,Q)$, since its
endpoints are a candidate pair in the minimum. So the projected
steps are signature edges of weight at most $t$. This implication
holds even for $t<h$.

\emph{Lifting.} Suppose the signatures of the two matchings
communicate through edges of weight at most $t$. For each such edge
choose a pair of perfect matchings attaining its weight, its
\emph{witnesses}. Their symmetric difference splits into alternating
cycles of total cost at most $t$. Flip the cycles separately.
Intermediate matchings may have other signatures. The arrival and
departure matchings at a common signature can also be different.
By \cref{lem:partition} we can join them at cap $h\le t$.
The same argument connects the specified endpoints to the first
and last witnesses. If the signatures coincide, the partition
lemma joins the endpoints directly.

\begin{proof}[Proof of \cref{thm:additive}]
We may assume $0<\eta<1/2$, since $n/2$ is always an upper bound.
Put $h=\lfloor\eta n\rfloor$. If $h<5$, the order is bounded in
terms of $\eta$ and we can enumerate the flip graph. Otherwise
$h\ge5$, so $h\ge\eta n/2$ and \cref{lem:partition} applies with
$\rho=\eta/2$.

Order each pair of signatures arbitrarily. Apply \cref{lem:boundary}
to each term of \eqref{eq:sigcost} with $j=\lceil2/\eta\rceil$.
Use the resulting estimate $\widehat w$ in both directions. Since
the parts have $n$ vertices altogether, it satisfies
\[
 w(P,Q)\le\widehat w(P,Q)
 \le w(P,Q)+\sum_S\frac{2|S|}{j+2}\le w(P,Q)+\eta n .
\]
Sort the signature edges by nondecreasing $\widehat w$ and add them
in that order.
For a specified pair, record the first weight at which its two
signatures communicate. For the global problem record the first
weight at which the signature graph is connected. Use zero for
an event already true before adding edges. In either case return
the larger of the recorded weight and $h$.

Lifting applies at a cap equal to the returned value, which is at
least $h$. It shows that each returned value is an upper bound,
since $w\le\widehat w$. Conversely, project a route attaining
$\kappa_G(X,Y)$. Every projected step has estimated weight at most
$\kappa_G(X,Y)+\eta n$. The route uses the maximum of these weights,
so the error is independent of the number of steps. As $h\le\eta n$,
we obtain
\[
 z_{X,Y}\le \max\{h,\kappa_G(X,Y)+\eta n\}
           =\kappa_G(X,Y)+\eta n .
\]
The partition and estimated weights are common to all pairs.
Projecting a spanning tree of the flip graph at cap $K(G)$ shows
that the signature graph is connected by weight $K(G)+\eta n$.
The number of signatures and the time per edge
are polynomial for fixed $\eta$.
\end{proof}

Exact weights need not be computed to certify reachability.

\begin{corollary}\label[corollary]{cor:linearnp}
On bipartite graphs with a perfect matching, both $\kappa_G(X,Y)\le h$
and $K(G)\le h$ are in $\mathsf{NP}$ for $h\ge\rho n$ with any
fixed $\rho>0$.
\end{corollary}
\begin{proof}
Compute the partition and list the feasible signatures. A
certificate guesses a simple path between the endpoint signatures,
or a spanning tree for the global test. For each of its edges it
gives two perfect matchings of the required signatures differing on
at most $h$ edges of each matching. This is what it means for the
edge to have weight at most $h$. The
equivalence at $t=h$ proves completeness and soundness. The list is
polynomial, and no route inside a signature has to be supplied.
\end{proof}

\Needspace{13\baselineskip}
\subsection{Complexity at different gap sizes}

\begin{corollary}\label[corollary]{cor:scales}
Fix a rational $0<\beta<1/2$ and put $b=\lceil\beta n\rceil$.
For both the pair and global promises on connected simple bipartite
graphs of maximum degree at most five with a perfect matching, the
following hold for sufficiently large even orders and admissible
thresholds.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}Xl@{}}
\toprule
Width $g=b-a$ & Complexity\\
\midrule
$\lfloor\delta n\rfloor$, fixed rational $\delta>0$ &
Deterministic polynomial time\\
$\lceil n^{1-\varepsilon}\rceil$, fixed rational $0<\varepsilon<1$ &
$\mathsf{NP}$-complete\\
$1$ & $\mathsf{NP}$-complete\\
\bottomrule
\end{tabularx}
\end{center}
\end{corollary}
\begin{proof}
The first row follows from \cref{thm:additive}, even without the
degree and connectivity restrictions. For the other two rows,
certify the test at cap $b-1$ by \cref{cor:linearnp}, since
$b-1\ge\beta n/2$ for sufficiently large $n$.
Apply
\cref{lem:affine} with $B=b-g$. Both $B$ and $n/2-B$ grow linearly,
and $1+g$ is bounded by a fixed sublinear power of $n$ up to a
constant. As in \cref{thm:hierarchy}(i), doubling the even order
until the size requirement holds gives polynomial output size.
The constructed pair attains $K(G)$, so the reduction from 3-SAT
works for both problems.
\end{proof}

For instance, with $\beta=9/20$ we can distinguish values at most
$b-\lfloor n/20\rfloor$ from values at least $b$. Replacing
$\lfloor n/20\rfloor$ by $\lceil\sqrt n\rceil$ gives an
$\mathsf{NP}$-complete promise. The algorithm for fixed linear
widths has a large exponent. \Cref{sec:linear-width,app:weighted}
give a different algorithm based on a sharp bound for the overlap
of two classes of matchings, with an explicit search for width
$\lfloor7n/80\rfloor$.

\begin{corollary}\label[corollary]{cor:nice}
Fix a rational $\eta>0$. Given a bipartite graph $J$ with
opposite-color terminals $s,t$, we can find a nice path of length
at most $d_J(s,t)+\eta|V(J)|$ or report that none exists in
deterministic polynomial time.
\end{corollary}
\begin{proof}
Take $A=\varnothing$ and $B=\{s,t\}$ in \cref{lem:boundary}, so
that $M$ is a perfect matching of $J$ and $N$ of $J-\{s,t\}$.
The symmetric difference of feasible $M,N$ consists of one
$s$--$t$ path and disjoint cycles. The path is nice, since $M$
matches the remaining vertices, and has length at most
$2|N\setminus M|+1$. Conversely, on a nice path of length
$2\ell+1$ match its vertices in $M$ and its internal vertices
in $N$, using a common perfect matching off the path. This gives
$|N\setminus M|=\ell$. Thus $d_J(s,t)=2D(J,A,B)+1$ when feasible.
Take $j=\lceil4/\eta\rceil$. The returned pair gives a path of
length at most $2D(J,A,B)+1+4|V(J)|/(j+2)$, which is at most
$d_J(s,t)+\eta|V(J)|$.
\end{proof}

\subsection{A bound for smaller widths}\label{sec:nearlinear}

The running time of \cref{lem:boundary} grows quickly with the
requested accuracy. The reason is that each recursive call fixes
the edges at two cuts, and their endpoints become new deletions.
We can avoid these extra deletions
by allowing the two matchings to change their choices at the cuts.
The resulting bound is useful even when the width is a vanishing
fraction of the order.

\begin{theorem}\label{thm:nearlinear}
Fix $\rho>0$. On simple bipartite graphs of order $n$ with a perfect
matching, let $2\le a<b\le n/2$, $b\ge\rho n$, $g=b-a$ and
$r=\lceil 2n/g\rceil$. Both the pair and the global promise can be
decided deterministically in time
\[
                       n^{O_\rho(r\log(2r))}.
\]
In particular, for $g=\lceil n/\log_2 n\rceil$ the time is
$2^{O_\rho((\log n)^2\log\log n)}$.
\end{theorem}
\begin{proof}
Use \cref{lem:partition} at $h=\lfloor b/2\rfloor$. This is at
least $\rho n/3$, so the number of signatures is polynomial in $n$
for fixed $\rho$. Each term of \eqref{eq:sigcost} has
$O_\rho(1)$ deleted vertices. Apply \cref{lem:sweep} in
\cref{app:sweep} to each term with parameter $r$, charging all
left vertices present in the second matching. In each part the
estimated cost exceeds the true cost by at most a $1/r$ fraction
of the charged vertices. Across the parts the error in one
weight is at most $n/r\le g/2$.

Keep precisely the signature edges whose estimated weights are
strictly below $b$. If the optimum is at most $a$, every step of a
witnessing route has estimated weight at most $a+g/2<b$, so
projection preserves the required paths. Conversely, every
retained edge has true weight at most its estimated weight, hence
at most $b-1$. It lifts at cap $b-1$, and $h\le b-1$ suffices within
each signature. Thus connectivity of the specified signatures, or
of the whole graph of signatures, gives the respective test.
The running time follows from \cref{lem:sweep}.
\end{proof}

The bound is quasipolynomial whenever $n/g$ is at most a fixed power
of $\log n$. In this range, $\mathsf{NP}$-hardness under
polynomial-time promise-preserving reductions would put all of
$\mathsf{NP}$ in
deterministic quasipolynomial time. The example width is computable
exactly. It is the least integer $j$ with $n^j\ge 2^n$.

At the $\mathsf{NP}$-complete widths $g=\lceil n^{1-\varepsilon}\rceil$ of
\cref{cor:scales} the same time bound is subexponential in the order,
namely $2^{O_{\rho,\varepsilon}(n^\varepsilon(\log n)^2)}$.
Here $r=O(n^\varepsilon)$.
The same substitution also gives an additive approximation for
shortest nice paths, with no lower bound on the path length.
On a graph of order $n$, the proof of
\cref{cor:nice} with \cref{lem:sweep} in place of \cref{lem:boundary}
finds a path of length at most
$d_J(s,t)+2n/r$ or reports infeasibility in time $n^{O(r\log(2r))}$
for integers $1\le r\le 4n$.
\Cref{sec:parameters} records two further algorithms, parameterized
by the cycle rank and by the distance of the cap from its maximum $p$.

%% file: shortcuts.tex
\section{The number of flips under a cap}\label{sec:length}

So far we have minimized the largest flip on a route. We now count
the flips. For a nonnegative integer cap $h$, the distance
$D_h^G(X,Y)$
counts the fewest alternating-cycle flips of cost at most $h$
between two perfect matchings $X,Y$ of a graph $G$.
It is infinite if no such route exists. A flip on a cycle of
length $2k$ costs $k$, so cap two permits squares and cap three
also permits six-cycles. On the opening ladder, the two distances
are two and one. To get a larger separation, we add a separate
ladder for each cycle of length at least six in the symmetric
difference $X\triangle Y$. Square flips cannot use the edges between
the original graph and the ladders. Flips on six-cycles can, and
they use the ladders to move around the original cycle in fewer
steps.

\begin{theorem}\label{thm:shortcut}
Let $G$ be a simple bipartite graph on $n$ vertices with perfect
matchings $X,Y$. One can construct a simple bipartite graph $G'$
with at most $3n$ vertices and extensions $X',Y'$, perfect matchings
of $G'$ that contain $X$ and $Y$, that satisfy
\[
          D_2^{G'}(X',Y')=D_2^G(X,Y),
          \qquad
          D_3^{G'}(X',Y')\le 2|X\setminus Y|.
\]
The construction also outputs the stated cap-three route, in
polynomial time. If $G$ has maximum degree at most $\Delta$, then
$G'$ has maximum degree at most $\max\{\Delta+1,4\}$.
\end{theorem}
\begin{proof}
We attach a separate ladder to each cycle of $X\triangle Y$ of
length at least six. The four-edge cycles can be flipped directly.
On a cycle of length $2k$ with $k\ge3$, write its left and right
vertices as $u_i$ and $v_i$, respectively, for $0\le i<k$. The
edges from $X$ are $u_i v_i$ and those from $Y$ are $u_i v_{i+1}$,
with subscripts taken modulo $k$.

Add a ladder with two rows of $k$ vertices. Label the vertices of
its two color classes $a_i$ and $b_i$, in perimeter order
$a_0,b_0,a_1,b_1,\ldots,a_{k-1},b_{k-1}$. The perimeter edges
are $a_i b_i$ and $a_{i+1}b_i$. Add the edges $u_i b_i$
and a private three-edge path $a_0xyv_0$. The two new vertices
$x,y$ have degree two.
In both extensions match the ladder by the edges $a_i b_i$ and
match the path's internal vertices by $xy$. Each old vertex is
incident to at most one new edge. A ladder vertex has at most
three ladder neighbours and at most one attachment. The addition
uses $2k+2$ vertices per cycle, so $|V(G')|\le3n$.

\emph{Square routes.}
We first prove the equality. A square containing a path interior
would have to use the whole three-edge path and the
edge $a_0v_0$, which is absent. After excluding these paths, the
edges between the original graph and the
ladders are the $u_i b_i$, and they form a matching. Any cycle
using exactly two such edges contains a path in $G$ between their
left endpoints and a path in a ladder between their right endpoints.
Both paths have length at least two, so the cycle has length at least
six. A cycle using four or more such edges has length at least eight,
since the edges are disjoint. Thus every square
lies in $G$ or in a ladder. A square route in $G'$ projects to one
in $G$ by omitting ladder flips, which change no edge of the
original graph. Conversely a square route
in $G$ lifts by keeping the added matching edges fixed. This
proves the equality, including when the distance is infinite.

\input{shortcut-figure}

\emph{A route at cap three.}
We next construct a route from $X'$ to $Y'$. It stays at cap three
and has at most $2|X\setminus Y|$ flips.
Begin by flipping the six-cycle that replaces
$\{u_0v_0,a_0b_0,xy\}$ by $\{u_0b_0,a_0x,yv_0\}$.
This step, shown in \cref{fig:shortcut}(a), moves $v_0$ onto the
private path and attaches the original cycle to the ladder by the
edge $u_0 b_0$.
For each $i=0,\ldots,k-2$ make the exchange
\[
 \{u_i b_i,\ u_{i+1}v_{i+1},\ a_{i+1}b_{i+1}\}
 \quad\longrightarrow\quad
 \{u_i v_{i+1},\ u_{i+1}b_{i+1},\ a_{i+1}b_i\}.
\]
Each is a six-cycle. At step $i$, this cycle installs the target
edge $u_i v_{i+1}$
and advances the attachment to $u_{i+1}b_{i+1}$
(\cref{fig:shortcut}(b)). The last such exchange leaves
$u_{k-1}$ matched to $b_{k-1}$.
Replace $\{u_{k-1}b_{k-1},a_0x,yv_0\}$ by
$\{u_{k-1}v_0,a_0b_{k-1},xy\}$ by flipping one more six-cycle.
The old cycle now agrees with $Y$, and the ladder is matched by the
perimeter matching $\{a_{i+1}b_i:0\le i<k\}$.

To reset the ladder, split the flip on its perimeter along its
interior rungs, one square at a time, as in \cref{lem:highcert}.
The perimeter has cost $k$ and each final flip is a square,
so by the count there the reset takes $k-1$ flips. \Cref{fig:shortcut}(c)
shows the
three-column case. We used $k+1$ flips on six-cycles and $k-1$ square
flips, for $2k$ steps. The
attachments for different cycles are disjoint, so the routes on
different cycles do not interfere.
Including the
original four-edge cycles, the total is at most $2|X\setminus Y|$.
\end{proof}

\subsection{A finite distance separation}

For an even $m$ and any fixed cap $h\ge2$, the flip graph of the
$m$ by $m$ square grid has diameter $\Omega(m^3)$
\cite[Theorem~7]{HartarskyEtAl2026}. We change the underlying graph
by attaching ladders to the grid. In the augmented graph, one pair
retains its large square distance and admits a much shorter route
when six-cycles are allowed. Both distances are finite.

\begin{corollary}\label[corollary]{cor:shortcuts}
There is a family of connected simple bipartite graphs of maximum
degree at most five, with orders $N$ tending to infinity and
endpoint pairs for which $D_2=\Theta(N^{3/2})$ and
$D_3=\Theta(N)$.
\end{corollary}
\begin{proof}
For even $m\ge2$, take the cell graph of an $m$ by $m$ board. Its
vertices are the unit cells, and two cells are adjacent if they
share a side. Perfect matchings
are domino tilings, and square flips are exactly flips of the
two dominoes in a $2$ by $2$ block. Parlier and Zappa show that
a pair at the diameter can be chosen with symmetric difference
equal to the cycles around successive rings of the board
\cite[Theorems~3.2 and~C]{ParlierZappa2017}. The square distance
is $(m^3-m)/6$. Every cell lies on one of the rings and has a
different partner in the two tilings.

Apply \cref{thm:shortcut} to this pair. The augmented graph is
connected and has order $m^2\le N\le3m^2$. Its maximum degree is at
most five because the cell graph has maximum degree at most four.
The square distance remains $(m^3-m)/6=\Theta(N^{3/2})$. The
constructed cap-three route has at most $m^2$ flips, because the
two tilings share no edge. For the lower bound, each of the
$m^2/2$ edges of the initial tiling must be removed at some point,
and a cap-three flip removes at most three of them. Thus
$m^2/6\le D_3\le m^2$, and $D_3=\Theta(N)$.
\end{proof}

On the $8$ by $8$ board the outer three rings have lengths
$28$, $20$, and $12$, and the center is a square. The augmented
graph has $64+30+22+14=130$ vertices. By the distance formula and
\cref{thm:shortcut}, $D_2=(8^3-8)/6=84$. The constructed cap-three route
takes $28+20+12+1=61$ flips, so $D_3\le61$.

\subsection{A binary budget}

\begin{corollary}\label[corollary]{cor:binary-budget}
Let $G$ be simple and bipartite with maximum degree at most six.
For a nonnegative integer $K$ given in binary, the decision
$D_2^G(X,Y)\le K$ is $\PSPACE$-complete even if the input supplies
a cap-three route of at most $|V(G)|$ flips.
\end{corollary}
\begin{proof}
Reduce from square-flip reachability on bipartite graphs of
maximum degree five \cite[Theorem~1]{BonamyEtAl2019}. For an
original graph $G_0$, use \cref{thm:shortcut} and set
$K=2^{|E(G_0)|}$. A shortest square route repeats no state, so
every finite square distance in $G_0$ is below
$K$. The augmentation
preserves this distance, has maximum degree at most six, and
supplies the promised cap-three
route. Hence the original pair is reachable if and only if
$D_2\le K$. For membership, guess square flips while storing the
current matching and a binary counter up to $K$, which has
polynomially many bits. This uses
polynomial space \cite{Savitch1970}.
\end{proof}

\Cref{sec:depth} relates the bottleneck to the number of steps
needed when one may add or remove a single edge at a time.

%% file: shortcut-figure.tex
\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line width=1pt,
    vertex/.style={circle,draw,fill=white,inner sep=1.25pt,outer sep=0pt},
    removed/.style={line width=1.6pt},
    inserted/.style={dashed},
    idle/.style={dotted}]
\begin{scope}[xshift=0cm]
\node[vertex,label=left:{$u_0$}] (u0) at (-.64,.54) {};
\node[vertex,label=above:{$v_0$}] (v0) at (0,.96) {};
\node[vertex,label=right:{$y$}] (y) at (.64,.54) {};
\node[vertex,label=right:{$x$}] (x) at (.64,-.16) {};
\node[vertex,label=below:{$a_0$}] (a0) at (0,-.58) {};
\node[vertex,label=left:{$b_0$}] (b0) at (-.64,-.16) {};
\draw[removed] (u0)--(v0) (y)--(x) (a0)--(b0);
\draw[inserted] (v0)--(y) (x)--(a0) (b0)--(u0);
\node at (0,-1.27) {(a) First flip};
\end{scope}
\begin{scope}[xshift=3.3cm]
\node[vertex,label=left:{$u_i$}] (ui) at (-.64,.54) {};
\node[vertex,label=above:{$b_i$}] (bi) at (0,.96) {};
\node[vertex,label=right:{$a_{i+1}$}] (ai) at (.64,.54) {};
\node[vertex,label=right:{$b_{i+1}$}] (bj) at (.64,-.16) {};
\node[vertex,label=below:{$u_{i+1}$}] (uj) at (0,-.58) {};
\node[vertex,label=left:{$v_{i+1}$}] (vj) at (-.64,-.16) {};
\draw[removed] (ui)--(bi) (ai)--(bj) (uj)--(vj);
\draw[inserted] (bi)--(ai) (bj)--(uj) (vj)--(ui);
\node at (0,-1.27) {(b) Advance};
\end{scope}
\begin{scope}[xshift=7.1cm]
\node[vertex,label=above:{$a_0$}] (a0) at (-.9,.7) {};
\node[vertex,label=above:{$b_0$}] (b0) at (0,.7) {};
\node[vertex,label=above:{$a_1$}] (a1) at (.9,.7) {};
\node[vertex,label=below:{$b_2$}] (b2) at (-.9,-.3) {};
\node[vertex,label=below:{$a_2$}] (a2) at (0,-.3) {};
\node[vertex,label=below:{$b_1$}] (b1) at (.9,-.3) {};
\draw[removed] (a0)--(b2) (b0)--(a1) (a2)--(b1);
\draw[inserted] (a0)--(b0) (b2)--(a2) (a1)--(b1);
\draw[idle] (b0)--(a2);
\node at (0,-1.27) {(c) Restore, $k=3$};
\end{scope}
\end{tikzpicture}
\caption{The exchanges that use and then restore an added ladder.
Thick edges belong to the matching before the indicated operation,
and dashed edges belong to it afterward. (a) The first six-cycle
matches $u_0$ to $b_0$. (b) The next six-cycle moves the attachment
from $u_i b_i$ to $u_{i+1}b_{i+1}$. (c) Once the last attachment
has been released, two square flips restore a three-column ladder.
Flip the right square to use the dotted rung, then the left
square to remove it.}
\label{fig:shortcut}
\end{figure}

%% file: conclusion.tex
\section{Conclusion}

The direct route gives a linear approximation to the bottleneck.
\Cref{thm:apx} rules out improving its exponent by any fixed positive
constant unless $\mathsf P=\PSPACE$. Yet the bottleneck divided by
$n$ can be estimated to any fixed additive accuracy on bipartite
graphs. The same holds for the connectivity threshold divided by
$n$. The partition in \cref{lem:partition} lets us handle both
quantities on one graph of signatures.

For $b=\lceil\beta n\rceil$ with fixed rational $0<\beta<1/2$,
\cref{cor:scales} separates every fixed positive linear width from
every width $\lceil n^{1-\varepsilon}\rceil$ with fixed rational
$0<\varepsilon<1$. The first is decidable in deterministic
polynomial time and the second is $\mathsf{NP}$-complete. At width
$\lceil n/\log_2 n\rceil$, between these two regimes,
\cref{thm:nearlinear} gives a quasipolynomial algorithm.
Can the crossing sets in \cref{app:sweep} be represented more
compactly to give polynomial time? For hardness at this width,
\Cref{prop:lastclause} limits
one approach even when the connection
lengths are chosen separately, and \Cref{app:transfer} records
further limitations of the formula construction. It also remains
open whether one
can obtain running time $f(1/\eta)n^{O(1)}$ for
\cref{thm:additive}, with the exponent independent of $\eta$.

Another question is how far the bound $5n/12$ in
\cref{thm:global-pair} can be lowered. Separately, with yes
threshold two,
the chain reduction is $\PSPACE$-hard at every no threshold bounded
by a fixed sublinear power of $n$, whereas the additive scheme
decides the promise for every fixed
positive linear no threshold in the admissible range.

For planar graphs, an embedding of the source constraint graph
alone does not give an embedding of the joined terminal pairs.
Proving an arbitrary mixed-length gap on planar graphs would
require an embedding argument for the chain construction or a
different reduction.

%% file: local.tex
\section{Local matching lists}\label[appendix]{app:local}

We list the local matchings used in \cref{lem:local}, with the
labels of the adjacency table in \cref{sec:reduction}. Recall that a
local matching is encoded by a permutation of $1,2,3,4$. Its $i$th
digit is the white partner of black terminal~$i$ for each port $i$
in the incoming set, and its fourth digit is the white partner of
the black interior. At a relay port~3 is absent. Insert it as a
formal fixed point, so that every absent port is a fixed point of
the permutation. Discard the formal fixed points
when reading the actual matching. The permutation passes the test
if every digit at a present black vertex, including the interior,
is a white neighbour in the table. In the table, $12$ denotes
$\{1,2\}$, with the same convention for other subsets.
\begin{center}\small
\begin{tabular}{lll}
\toprule
$S$ & AND & OR\\
\midrule
$\varnothing$ & --- & ---\\
$1$ & 4231 & 4231\\
$2$ & --- & 1432\\
$3$ & --- & 1243\\
$12$ & 2431, 4231 & 1432, 2431, 4231\\
$13$ & 4213, 4231 & 1243, 4213, 4231\\
$23$ & 1423 & 1243, 1342, 1432\\
$123$ & 1423, 2413, 2431, 4213, 4231 & 1243, 1342, 1432, 2341, 2431,\\
 & & 2413, 4213, 4231, 4312\\
\bottomrule
\end{tabular}
\end{center}
The table gives all permutations passing the test, so its nonempty
entries are the legal incoming sets. The nonempty AND
entries contain port~1 or both light ports. For OR they are all the
nonempty subsets, and the relay uses exactly the OR entries with
$3\notin S$.
In each entry every
string after the first differs from an earlier string by a transposition.
For example, the OR entry for $12$ gives the route
$1432,2431,4231$. One can therefore reach the first string from every
matching with the same incoming set.

%% file: forest.tex
\section{Recognizing a proposed square route}\label[appendix]{sec:forest}

A square route can be specified by its squares alone, without an
order. In the ladder of \cref{fig:forest-example}, the two squares share one
edge and their symmetric difference is the endpoint difference.
The shared edge cancels from the difference but is needed to order
the flips. The following criterion recovers an order. It lets one
process a proposed family of squares by successively removing leaves.

For a family $D$ of squares of a finite simple graph $G$, let $J[D]$
be the graph whose vertices are the squares in $D$, with two adjacent
when they share an edge of $G$. Write $\bigtriangleup$ for symmetric
difference over a family of edge sets.
\begin{lemma}\label[lemma]{lem:forest}
Suppose any two distinct squares of $G$ share at most one edge.
Let $M,M'$ be perfect matchings and let $D$ satisfy
\[
 M\triangle M'=\mathop{\bigtriangleup}_{C\in D}E(C).
\]
If $J[D]$ is a forest, then $M$ can reach $M'$ by flipping every
square of $D$ exactly once.
\end{lemma}
\begin{proof}
Induct on $|D|$. The empty family gives $M=M'$. Otherwise choose a
square $C$ of degree at most one in the forest. An edge belongs to
$M\triangle M'$ precisely when an odd number of squares in $D$ use it.

If $C$ is isolated, all four of its edges belong to $M\triangle M'$.
Its vertices already have degree two in that difference, so $C$ is a
whole alternating cycle. Flip it in $M$. If $C$ has a unique neighbour,
let $wx$ be their single shared edge. Exactly two squares use $wx$,
since a third one would also be adjacent to $C$. Only $C$ uses each
edge of its other three-edge path $xyzw$. Those three edges therefore
alternate between $M$ and $M'$. The matching containing $xy$ and $zw$
covers all four vertices of
$C$ with these two opposite edges, so $C$ can be flipped there.

After the flip the endpoint difference is the symmetric difference
of the edge sets for $D\setminus\{C\}$, whose intersection graph is
still a forest. Induction gives a route for the remaining squares.
If the first flip modified $M$, use it at the start of that route.
If it modified $M'$, use its inverse at the end. Either way each
proposed square is flipped exactly once.
\end{proof}

%% file: prior-gaps.tex
\section{Mixed-length gaps from the earlier edge gadget}\label[appendix]{app:bonamy-gaps}

We show that the earlier edge gadget of Bonamy et al.\
\cite[Figures~5--6 and Appendix~A.3 of the full version]{BonamyEtAl2019}
also gives gaps of mixed length. Their reduction takes a simple
constraint-logic graph as input. For a fixed integer $a\ge2$, replace
each of their marked edges, specified below, by an odd path of length
$2a-3$. Each
perfect matching of the original graph extends uniquely, using both
end edges of a replacement path when its original edge is selected
and neither otherwise. Every flip in the subdivided graph traverses a
replacement path in full if it uses it at all. Thus a projected
flip changing $j$ marked edges costs $j(a-2)$ more than it did before
subdivision.

Here is the mark count for the square routes used in the original
reduction. By Appendix~A.1 of their full version, each square is
either inside a vertex gadget or inside an edge gadget with its two
connector-pair edges included. The latter two edges belong to the
vertex gadgets.

In a vertex gadget, write $ij$ for the edge from black $i$ to
white $j$ in the table of \cref{sec:reduction}. Use the layout of
Figure~5(b,c) with black terminal $1$ at the upper left and port
$2$ on the left. The three marked edges are $24,32,43$ for AND
and $12,31,23$ for OR. A square consists of two black vertices
and two of their common white neighbours. This enumerates the
squares and the unique marked edge of each, as follows.
\begin{center}\small
\begin{tabular}{@{}lcl@{}}
\toprule
Gadget & Black pair, white pair & Marked edge\\
\midrule
AND & $(12,24),\ (13,12),\ (34,13)$ & $24,\ 32,\ 43$\\
OR & $(12,24),\ (13,14),\ (14,12)$ & $12,\ 31,\ 12$\\
   & $(23,34),\ (24,23),\ (34,13)$ & $23,\ 23,\ 31$\\
\bottomrule
\end{tabular}
\end{center}

In the edge gadget of Figure~5(a), name the four private vertices
from top to bottom $A,B,C,D$. The top connectors are adjacent to
$A,B$, the bottom connectors to $C,D$, and $BC$ is an edge.
The marked edges are the left connection to $A$, the edge $BC$,
and the right connection to $D$. The square on the two top
connectors uses the first mark. The square on the two bottom
connectors uses the last. The other two squares each use $BC$ and
one unmarked connector-pair edge. These are the squares that
appear in the local transitions of Figure~6(b).

Thus every square in the yes route uses exactly
one marked edge. Its lift
has length $4+(2a-4)=2a$ and cost $a$. This verifies completeness
for the subdivided construction, including the unchanged case
$a=2$.

For soundness, say a pair splits when one connector is matched
at the vertex gadget and the other at the edge gadget. The black--white
count used in \cref{lem:balance} applies at each gadget, so the
number of split pairs at any one gadget is even.
In a split edge gadget both pairs split. Hence the
source edges with split pairs form
a subgraph with no vertices of degree one. A nonempty such subgraph
in a simple graph has at least three edges.

Consider the first flip that
creates a split. Every split edge gadget after the flip is newly
split, and there are at least three. In each newly split edge gadget at least two connectors and one private vertex
change partners. At least one marked
edge changes there as well.
Indeed, if the old gadget is neutral, the edge
$BC$ enters the matching when the two remaining connectors are
matched to $A,D$. Otherwise both connectors at one endpoint were
matched to $A,D$, and the split switches one of these partners to the
other endpoint. A change at $A$ toggles its marked left connection,
and a change at $D$ toggles its marked right connection. The flip thus changes at least nine vertices in the
original graph, at least three of them on marked edges. Its cost after subdivision is at least
$5+3(a-2)=3a-1$.

In a matching without splits, an edge points toward an endpoint
whose vertex gadget matches both connectors there. At most one
endpoint can do so, since $A,D$ need partners. A neutral gadget
contributes to neither endpoint. Every completion by orienting the
neutral edges is legal, and the completions communicate by changing
the neutral edges one at a time. If two unsplit matchings claim
opposite ends of an edge, all four connector partners change, as do
the partners of $A,D$ and the two marked connections incident to them.
This costs at least $3+2(a-2)$ for that edge.
If two or more edges have opposite claims, their disjoint sets of
changed vertices give cost at least $6+4(a-2)=4a-2$.

In a flip of cost less than $3a-1$, starting
from an encoded orientation, there can therefore be no split and at
most one edge with opposite claims, since $4a-2\ge3a-1$.
With no conflicting edge, the partial
orientations have a common completion. With one conflict, choose two
completions that agree elsewhere and reverse just that edge. Both
are legal. Applying this to each flip proves soundness for
$[a,3a-1]$ and hence for $[a,b]$ whenever $a<b\le3a-1$.
Subdivision preserves the degree bound and bipartiteness. At $a=2$
the argument applies to the original gadgets, in particular to
$[2,4]$ and $[2,5]$.

%% file: additional-overlap.tex
\section{Further consequences of cycle splitting}\label[appendix]{app:additional-overlap}

\subsection{Routes that fix the common edges}

There is one setting in which $\lambda(G)$ itself is the exact worst
bottleneck. Require a route to retain every edge common to its two
endpoints, and maximize the optimum over endpoint pairs.
Splitting uses only vertices of the difference cycles of the endpoints
and gives the upper
bound $\lambda(G)$. For the lower bound take the two reference
matchings for a longest induced conformal cycle. Fixing their common
outside edges leaves just the two alternating choices on that cycle.
A flip between them costs $\lambda(G)$. If $\lambda(G)=0$, the
splitting argument shows that the perfect matching is unique. All other results allow common endpoint edges to move.

\subsection{A red-edge test for smaller yes thresholds}

Let $n=2p$ be the order. A different test
applies when the yes threshold $a$ is small compared with $p-6t$,
where $t=p-b+1$. This includes
some cases outside the range of \cref{thm:improvement}. The test
asks for a single matching with
enough edges of both halves of the induced cycle.

\begin{proposition}\label[proposition]{prop:widehigh}
Let $2\le a<b\le p$ be integers, $h=b-1$, and $t=p-h$.
If $6t+a\le p$, the promise $[a,b]$ can be decided in deterministic
polynomial time on bipartite graphs.
\end{proposition}
\begin{proof}
Run the splitting procedure at cap $h$. If it reaches $Y$, accept.
Otherwise it gives an induced conformal cycle of length $2\ell>2h$
and the outside matching needed to construct reference matchings
$A_0,A_1$ as in the proof of \cref{thm:improvement}. Put
\[
 z(M)=|M\cap E_0|,\qquad B=2\ell-p-t .
\]
A matching with $z(M)\ge t$ shares at least $t$ edges with $A_0$ and
reaches it in one overlap step.
By \eqref{eq:overlap}, a matching with $z(M)\le B$ shares at least
$2\ell-p-B=t$ edges with $A_1$ and reaches it in
at most one step. Since $\ell\ge p-t+1$ and $p\ge6t+a$, we have
$B+1-a\ge3t$, so $B\ge t$ and the two tests cover all states.

If the two endpoints pass a test for the same reference, accept.
Otherwise interchange $X,Y$ if necessary so that $z(X)<t$ and
$z(Y)>B$. A matching $M$ with $t\le z(M)\le B$ would connect the
references and hence the endpoints at cap $h$. To find such a matching,
color $E_0$ red and all other edges blue. Among perfect matchings with
at most $B$ red edges, let $z^*$ be the maximum red count. This
budget is feasible at $X$, because $z(X)<t\le B$.
The deterministic polynomial-time algorithm
of D\"urr, El Maalouly and Wulf~\cite[Theorem~1]{DurrEtAl2023}
returns a feasible matching with red count at least $z^*/3$.
Accept if its count is at least $t$ and reject otherwise.

Every acceptance gives reachability at cap $b-1$ and thus excludes
the no case. On a yes-instance, follow a route at cap $a$. One flip
changes $z$ by at most $a$. Just before $z$ first exceeds $B$, its
value is in $[B+1-a,B]$, and $B+1-a\ge3t$. This matching is among
those considered. Thus $z^*\ge3t$ and the algorithm accepts.
\end{proof}

For example, let $a=2$ and $b=\lceil 3n/7\rceil$. Here
$t=p-b+1\le p/7+1$, so $6t+2\le p$ for sufficiently large even
$n$. In the same range, $s=p-b=\lfloor p/7\rfloor$ and $p\le8s$
for all sufficiently large $p$, so \cref{thm:improvement} does not
apply.

%% file: parameters.tex
\section{Cycle rank and distance from the maximum cap}\label[appendix]{sec:parameters}

Write $n=2p$ for the order of a graph with a perfect matching.
We give two more ways to decide whether $\kappa\le h$. The first is
fast when the cycle rank is small: at every cap, the cycle rank bounds
the number of matchings that need to be searched. The second applies
to bipartite graphs and is fast when the cap is close to $p$. It
enumerates the vertices outside a large induced cycle.

\begin{proposition}\label[proposition]{prop:rank}
Let $G$ be a finite simple graph with perfect matchings $X,Y$. Put
$r=|E(G)|-|V(G)|+c$, where $c$ counts its connected components. The bottleneck can be computed in
$2^{O(r)}n^{O(1)}$ time.
\end{proposition}
\begin{proof}
The \emph{binary cycle space} of $G$ consists of the edge sets with
even degree at every vertex, with symmetric difference as addition.
Fix a spanning forest. For each edge outside it, that edge and the
forest path joining its ends form a fundamental cycle. These $r$
cycles give a basis, so the space has $2^r$ elements.
Fix the input matching $X$. Every perfect matching $M$ gives a distinct
vector $X\triangle M$ in this space. Enumerate all $2^r$ vectors,
take the symmetric difference of each with $X$, and retain the
perfect matchings.

Return zero if $X=Y$. Otherwise give each pair $M,N$ of states
weight $p-|M\cap N|$. Sort the pairs by weight and join their
components in that order, in the manner of Kruskal's algorithm.
The first weight at which $X,Y$ communicate
is their bottleneck. Indeed, the
difference of any two perfect matchings splits into alternating even
cycles in any graph, so the overlap characterization of \cref{sec:growing} applies. There are at most $4^r$ pairs, which gives the
claimed time including sorting.
\end{proof}

In particular, cycle rank $O(\log n)$ permits polynomial time. Bounded
treewidth alone gives a different outcome. Bonamy et al.\
\cite{BonamyEtAl2019} prove $\PSPACE$-completeness at cap two on
bipartite graphs of bounded bandwidth. If in an ordering of the
vertices the endpoints of each edge are at most $k$ positions apart,
consecutive windows of $k+1$ vertices give a path decomposition of
width at most $k$.
These hard instances therefore have bounded treewidth.

For the second way, suppose $G$ is bipartite with maximum degree
$\Delta\ge2$ and the cap
$2\le h<p$ has \emph{deficit} $t=p-h$. Run the splitting procedure in
\cref{lem:highcert}. It either finds a route or exhibits an induced
cycle on $2\ell>2h$ vertices. In the latter case there are
$2(p-\ell)<2t$ outside vertices. To list every perfect matching,
enumerate a partner for each such vertex, discarding inconsistent
choices, and remove the covered vertices.
If the whole cycle remains, it has two perfect matchings. Otherwise
the remaining graph consists of paths, each with a unique perfect
matching when its order is even and none when it is odd. This also
handles an empty remainder. Every state appears among these choices.
Listing them and testing all pairs for overlap takes
$\Delta^{O(t)}n^{O(1)}$ time. In bounded degree this is polynomial
at $t=\lceil\log_2 n\rceil$.

The formula construction also gives a quantitative implication at
polylogarithmic deficit. Fix a rational $\beta>2$ and take
$t(n)=\lceil(\lceil\log_2 n\rceil)^\beta\rceil$. A polynomial-time
algorithm at cap $n/2-t(n)$ on connected bipartite graphs of maximum
degree five would decide 3-SAT in time $2^{O(S^{2/\beta})}$ for
formula size $S$ as in \cref{lem:affine}. Indeed, set
$j=\lceil D S^{2/\beta}\rceil$ for a sufficiently large fixed integer
$D$ and choose $n=2^j$. Then $t(n)\ge D^\beta S^2$, and both $t(n)$
and $B=n/2-t(n)$ meet the lemma's size requirement with $g=1$ for
large $S$. The formula is satisfiable precisely when $\kappa\le B$.
Constructing the graph and running the proposed algorithm take
polynomial time in $2^j$. The same reduction at $B=\lceil2n/5\rceil$
and polynomial order gives a $2^{o(S)}$ algorithm for 3-SAT from any
$2^{o(r)}n^{O(1)}$ cap decision algorithm, since the cycle rank is
$O(S)$.

%% file: duration.tex
\section{Time spent below perfect size}\label[appendix]{sec:depth}

A flip exchanges several edges at once. Suppose instead that one may
add or remove a single edge at each step, always keeping a matching.
A perfect matching of a graph is an independent set of maximum size
in its line graph, and the line-graph formulation calls this rule
\emph{token addition/removal}
(TAR). Here $T$ may be any finite simple graph with perfect matchings
$X,Y$, and $p=|V(T)|/2$ is their size. A \emph{walk} is a sequence
of matchings $M_0=X,\ldots,M_m=Y$ in which
consecutive matchings differ by one such step. Call its members
states. A state of size less than $p$ is \emph{degraded}.

The \emph{depth} of a walk is its largest deficit $p-|M_i|$.
Its \emph{duration} is the largest number of consecutive degraded
states between visits to perfect size. For distinct $X,Y$, denote the
minimum depth by $\tar(X,Y)$ and the minimum duration by $\Dur(X,Y)$.
Each minimum ranges over all walks from $X$ to $Y$. De Berg, Jansen and Mukherjee
\cite[\S3 of the conference version]{DeBergJansenMukherjee2018}
study the deficit threshold for independent sets. For matchings, Ito et al.\
\cite[\S3, Proposition~2 and Lemma~1]{ItoEtAl2011} give a depth-two walk along each
alternating cycle and characterize when maximum matchings communicate
at depth one. We recall the argument because the same walk attains
the duration bound.

\begin{proposition}\label[proposition]{prop:tar2}
For distinct perfect matchings, $\tar(X,Y)=2$.
\end{proposition}
\begin{proof}
A walk must first remove an edge $uv$ from the perfect matching.
Only $u,v$ are then exposed, so the only possible addition restores $uv$.
To reach a different perfect matching a walk must remove a second
edge.

For the upper bound, write an alternating cycle in cyclic order as
$x_1,y_1,\ldots,x_k,y_k$, where the edges $x_iy_i$ are matched.
Remove the edge $x_1y_1$.
For $i=2,\ldots,k$, remove the edge $x_iy_i$ and add the edge
$y_{i-1}x_i$. Finally add the edge $y_kx_1$.
Each added edge has both endpoints free, and the deficit alternates
between one and two until the last addition restores perfect size.
Apply this walk to each cycle of $X\triangle Y$.
\end{proof}

On a square, going from $\{ab,cd\}$ to $\{bc,da\}$ takes four single-edge
changes in this construction. The states between perfect matchings are
$\{cd\},\varnothing,\{bc\}$, so the duration is three
(\cref{fig:duration-example}).
\input{square-walk}

\Needspace{7\baselineskip}
\begin{proposition}\label[proposition]{prop:dur}
For distinct perfect matchings $X,Y$,
\[
                     \Dur(X,Y)=2\kappa_T(X,Y)-1 .
\]
A walk of depth two attains this minimum.
\end{proposition}
\begin{proof}
In a flip route attaining $\kappa_T(X,Y)$, simulate each flip of cost
$k$ by the walk above. It takes $2k$ steps and visits $2k-1$ degraded
states between perfect matchings. Each flip ends at perfect size,
so successive runs of degraded states are separated. The longest run
has $2\kappa_T(X,Y)-1$ states, and the walk has depth two. This proves
the upper bound and the last statement.

Conversely, take any single-edge walk and cut it at every visit to a
perfect matching. Consider a segment from $P$ to $P'$ with $\ell$
degraded states. Each of its $\ell+1$ steps changes one edge, and
together they must change every edge in
$P\triangle P'$. Putting $r=|P\setminus P'|$ gives $2r\le\ell+1$.
If $P=P'$, discard the segment. Otherwise flip the cycles of
$P\triangle P'$ separately, each at cost at most $r$.
If the longest run has $D$ degraded states, the replacement flip
route costs at most $(D+1)/2$. This holds at every depth and proves
the lower bound.
\end{proof}

\begin{corollary}\label[corollary]{cor:dur}
For every fixed integer $b\ge3$, it is $\PSPACE$-complete to distinguish
minimum duration three from minimum duration at least $2b-1$ for
distinct perfect matchings in a simple bipartite graph of maximum
degree at most five. The same holds for walks restricted to depth
at most two.
\end{corollary}
\begin{proof}
Apply the reduction of \cref{thm:gap} with $a=2$ and the given $b$,
and append the disjoint square described in \cref{sec:bounds}. The
endpoints are distinct and the bottleneck in yes-instances is exactly
two. By \cref{prop:dur} the minimum duration is three in a
yes-instance and at least $2b-1$ in a no-instance.
For membership, test reachability
by square flips in polynomial space.
\end{proof}

%% file: square-walk.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line width=1pt,font=\small,
 v/.style={circle,draw,fill=white,inner sep=1pt},
 m/.style={line width=1.6pt},other/.style={dashed,black!60}]
\foreach \sh/\tag/\size in {0/A/2,2.7/B/1,5.4/C/0,8.1/D/1,10.8/E/2}{
 \begin{scope}[xshift=\sh cm]
 \foreach \a/\x/\y in {a/0/1,b/1/1,c/1/0,d/0/0}
  {\ifdim\y pt=0pt
    \node[v,label=below:$\a$] (\tag\a) at (\x,\y) {};
   \else\node[v,label=above:$\a$] (\tag\a) at (\x,\y) {};\fi}
 \foreach \a/\b in {a/b,b/c,c/d,d/a}{\draw[other] (\tag\a)--(\tag\b);}
 \node at (0.5,-0.8) {size $\size$};
 \end{scope}}
\foreach \a/\b in {a/b,c/d}{\draw[m] (A\a)--(A\b);}
\draw[m] (Bc)--(Bd); \draw[m] (Db)--(Dc);
\foreach \a/\b in {b/c,d/a}{\draw[m] (E\a)--(E\b);}
\foreach \x/\lab in {1.2/{$-ab$},3.9/{$-cd$},6.6/{$+bc$},9.3/{$+da$}}
 {\draw[-{Stealth}] (\x,0.5)--node[above,font=\scriptsize]{\lab} (\x+1.3,0.5);}
\draw (2.7,-1.1)--(2.7,-1.25)--(9.1,-1.25)--(9.1,-1.1);
\node at (5.9,-1.6) {three consecutive degraded states};
\end{tikzpicture}
\caption{Single-edge changes between the two perfect matchings of a square.
Thick edges belong to the current matching. The bracket counts all three
intermediate matchings, including the empty one.}
\label{fig:duration-example}
\end{figure}

%% file: linear-width.tex
\section{Direct tests for two linear widths}\label[appendix]{sec:linear-width}

The exponent of the polynomial in \cref{thm:additive} depends on the
accuracy. Here we give direct tests with no recursive enumeration
of signatures. At $b=\lceil9n/20\rceil$ the width in
\cref{thm:improvement} is about $0.15n$. The tests below work at
width about $0.10n$ on all bipartite graphs and at width
$0.0875n$ when the
maximum degree is at most five. They also yield a sharp bound on
the overlap of matchings on opposite sides of a long cycle. Write
$\Delta(G)$ for the maximum degree of a graph $G$.

\begin{theorem}\label{thm:width}
Let $G$ be a simple bipartite graph on $n=2p$ vertices with a perfect
matching. For integers $2\le a<b\le p$ put $s=p-b$ and $g=b-a$.
Suppose $p>8s$. Both the pair and the global promise admit
deterministic polynomial-time algorithms if either
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $g\ge 2s-1$, or
\item $\Delta(G)\le5$ and $6239g>10882s$.
\end{enumerate}
In particular, at $b=\lceil9n/20\rceil$ and maximum degree at most
five, width $\lfloor7n/80\rfloor$ suffices for all sufficiently large
even $n$.
\end{theorem}

Here is the idea. On the direct route, we
first try to shorten the most expensive flip. If this fails, its
cycle divides the perfect matchings into two classes, one near each
of its alternating halves.
Each class is easy to traverse. The
question is whether two matchings in different classes can share
enough edges to join them. Part (i) bounds this overlap. Part (ii)
searches for a pair with large overlap by optimizing edge weights
in each class separately.

\subsection{Two ways to shorten a flip}\label{sec:returns}

Start with the direct route from $X$ to $Y$. Call a flip large if
it costs at least $b$. There is at most one large flip since the
total cost is at most $p<2b$. If there is none, the route has cost
less than $b$ and we accept.
Otherwise let $C$ be its cycle, of length $2k$, and let $W$ be the common
matching on the $2r$ exterior vertices, where $r=p-k\le s$. Number
the positions on $C$ from zero in the order
$L_0,R_0,L_1,R_1,\ldots,L_{k-1},R_{k-1}$, with left vertices $L_i$
and right vertices $R_i$. Its halves are
$E_0=\{L_iR_i\}$ and $E_1=\{L_iR_{i-1}\}$, with indices modulo $k$.
The two reference matchings are $A_i=E_i\cup W$. Since $p>8s$ and
$r\le s$, we will use that $k>7r$ and $b>7s$.

A \emph{return} $P$ is a simple path from a left vertex of $C$ to
a right vertex of $C$ using no cycle edges and with all internal
vertices exterior. The exterior vertices are matched among
themselves by $W$, so the edges of a return
alternate outside and inside $W$,
starting and ending outside $W$. Its length is odd. Write $2d_P+1$
for it, and write $\delta_P$ for the signed displacement along the
shorter arc of $C$ between its ends, positive in the displayed
order. Break a
tie either way. An \emph{attachment} is an edge with just one end on $C$.

\emph{One return.}
The first test looks for a return $P$ with $2d_P+1<|\delta_P|$. If
there is one, replace the flip on $C$ by two flips, each on $P$ and
one arc of $C$ between its ends.
Flip $P$ first with the arc whose end edges are matched. The first flip
matches the end edges of $P$, so the second cycle alternates.
An arc of length $\ell$ gives cost $(\ell+2d_P+1)/2<k$.
The two costs sum to $k+2d_P+1\le p+r+1<2b$. Thus at most one
replacement flip is large. A chord is a return with $d_P=0$, so
the test includes the chord split of
\cref{lem:highcert}.

If the test fails, $C$ is induced and every return satisfies
$1\le d_P\le r$ and $|\delta_P|\le2d_P+1<k$. For a return $P$
define its two nonnegative integer \emph{slacks} by
\[
 h_+(P)=d_P-(\delta_P-1)/2,\qquad
 h_-(P)=d_P-(-\delta_P-1)/2.
\]

\emph{Two returns.}
Suppose $\delta_P>0>\delta_Q$, the returns $P,Q$ share their first
edge or their last edge, and $h_+(P)+h_-(Q)\le1$. From $A_0$ flip
$P$ with its short arc, and from $A_1$ flip $Q$ with its short arc.
Call the results $U$ and $V$.
Each flip costs at most $2r+1<b$. The arcs go in opposite directions
from a common endpoint and have total length at most $4r+2<2k$.
They share no edge. Each new matching therefore keeps the other's
new cycle edges. The two matchings agree on
$(\delta_P-1)/2+(-\delta_Q-1)/2$ cycle edges. They also share an
attachment and at least $r-d_P-d_Q+1$ edges of $W$, since both paths
visit the exterior pair incident with the shared attachment. Their
overlap is at least
\[
 r+2-h_+(P)-h_-(Q)\ge r+1.
\]
So $U$ and $V$ differ on cycles of total cost at most $k-1$.
Join them by the direct route and reverse the second short flip.
This replaces the large flip by a route with at most one large
flip, of cost less than $k$.
The two returns may intersect elsewhere
since the short flips are applied to separate matchings.

Both tests use independent breadth-first searches. Direct the edges
of $W$ from right to left and all other allowed
edges from left to right, so that directed paths from $C$ to $C$ are
returns. Enumerate the endpoints and, for the
second test, the shared attachment. Exclude all other cycle vertices.
With the ends fixed, a shortest return with the specified ends and
attachment minimizes the relevant slack.
After a replacement, restart with the only remaining large flip,
if any. Its cost strictly decreases, so at most $p$ replacements
are needed. Accept if the large flip disappears.

\subsection{A sharp bound on the overlap of opposite matchings}

Keep the final $C,W$ when neither test applies. For any perfect
matching $M$ put $z_i(M)=|M\cap E_i|$. Superimpose $W$ on the edges
of $M$ outside $E(C)$, retaining parallel copies. Every exterior
vertex has degree two in the union, one edge from each matching, and
every cycle vertex has degree at most one. Hence the components are
alternating cycles, including doubled edges, and paths between cycle
vertices. The path components have both end edges in $M$ and
hence end at opposite colors, so they are returns.
Let $\mathcal R(M)$ be these returns and $u=|\mathcal R(M)|$.
Each return matches two cycle vertices to the exterior, so
$z_0+z_1=k-u$. The sum of right positions minus left positions on
$C$ is $k$. An edge of $M$ on $C$ contributes $+1$ or $-1$ to this
difference, according as it lies in $E_0$ or $E_1$, and the two end
edges of a return $P$ contribute $\delta_P$. This gives
\begin{equation}\label{eq:displacement}
 \sum_{P\in\mathcal R(M)}\delta_P
 \equiv 2z_1+u\equiv -(2z_0+u)\pmod{2k}.
\end{equation}
Since $|\delta_P|\le2d_P+1$ and the returns use distinct edges of
$W$, the absolute value of the sum is at most $2r+u\le3r<k$.
The two numbers $2z_1+u$ and $2z_0+u$ sum to $2k$.
They cannot both equal $k$, because the sum in
\eqref{eq:displacement} is congruent to each of them modulo $2k$ and
has absolute value less than $k$.
So exactly one of them is below $k$.
Say $M$ is on \emph{side $i$} if $2z_{1-i}+u$ is the smaller.
The sum in \eqref{eq:displacement} is then $(-1)^i(2z_{1-i}+u)$,
also when it is zero. Hence $z_{1-i}\le r$ and $z_i\ge k-2r$.
Call the edges counted by $z_{1-i}$ the minority edges of $M$.

\begin{lemma}\label[lemma]{lem:overlap-sharp}
If $r>0$, any two matchings on opposite sides have at most
$3r-2$ common edges. Equality occurs in graphs of maximum degree three.
\end{lemma}
\begin{proof}
Take $U,V$ on sides zero and one with $u,v$ returns. For $U$ on
side zero, \eqref{eq:displacement} gives
$\sum_{P\in\mathcal R(U)}(\delta_P-1)/2=z_1(U)$. For $V$ on side
one it gives $\sum_{P\in\mathcal R(V)}(-\delta_P-1)/2=z_0(V)$.
Hence the shortfall $D=2r-z_1(U)-z_0(V)$ in their minority counts
satisfies
\begin{equation}\label{eq:returns-slack}
 D=\sum_{M\in\{U,V\}}\left(r-\sum_{P\in\mathcal R(M)}d_P\right)
  +\sum_{P\in\mathcal R(U)}h_+(P)
  +\sum_{P\in\mathcal R(V)}h_-(P).
\end{equation}
For each matching, the term in parentheses counts the edges of $W$
that lie on none of its returns. All terms are nonnegative.

Now count the edges that $U$ and $V$ share.
Let $A$ count shared attachments, $m$ entire common returns and
$w$ common edges in $W$. Write $c$ for the number of common cycle
edges and $r-f$ for the number of common edges entirely in the
exterior, including the $w$ in $W$. Set
\[
 S=|U\cap V|=c+A+r-f,\qquad L=3r-S,\qquad e=2f-u-v .
\]
Here $u,v\le f$, and $e$ counts exterior edges in exactly one
matching, since $U,V$ have $r-u,r-v$ exterior edges respectively.
Every common cycle edge is a minority edge of one matching.
Thus $c\le2r-D$ and $L\ge D+f-A$.

\emph{Charging shared attachments.}
We bound the right side of \eqref{eq:returns-slack} from below by
charging it to what $U$ and $V$ share. An edge of $W$ that lies on
a return of a matching is not in that matching. So a common edge of
$W$ lies on no return of either matching, and the first sum in
\eqref{eq:returns-slack} is at least $2w$.
Set aside the $m$ common returns. Each contributes
$h_+(P)$ for $U$ and $h_-(P)$ for $V$, and
$h_+(P)+h_-(P)=2d_P+1\ge3$, for its two attachments.
Every other shared attachment is an end edge of a return $P$ of $U$
and of a different return $Q$ of $V$.
At such an attachment the incident slacks sum to at least two by the
second test. If the signs are wrong, one slack already contributes at least
two since $d_P\ge1$.
A return has only two ends, and its slack may be needed at both.
Charging only one per remaining shared attachment is therefore safe,
and gives $D\ge2w+3m+(A-2m)=2w+A+m$.

A second count keeps track of returns that are counted twice.
For the remaining returns, truncate each slack at two. The two slacks
at a shared attachment still sum to at least two.
A return counted twice has both attachments shared. It must contain
an interior matching edge absent from the other matching, since
otherwise the fixed edges of $W$ would make it an entire common
return. Distinct such returns use distinct exclusive edges, by
disjointness within a matching and exclusivity between matchings.
There are at most $e$ repetitions,
each costing at most two. Thus
\[
 D\ge2w+3m+2(A-2m)-2e=2w+2A-m-2e.
\]
Finally we bound $A$. Superimpose $W$ on the common edges off $C$.
In each component the two kinds of edge alternate.
Only a path with both ends on $C$ has more common edges than edges of
$W$. Its excess is one, and it is an entire common return.
Hence $A+r-f\le r+m$. Together the bounds give
\begin{equation}\label{eq:crossing-count}
 A\le f+m,\quad L\ge f+m+2w,\quad L\ge f+A-m-2e+2w.
\end{equation}

\emph{Ruling out $L\le1$.}
We show that $L\ge2$. Suppose $L\le1$. If $f=0$, the matchings
agree on the entire exterior and use opposite
halves of $C$, so $S=r$ and $L=2r\ge2$. Hence $f\ge1$, and the
second bound in
\eqref{eq:crossing-count} forces $L=f=1$ and $m=w=0$.
If $u=0$, then $A=0$, $U$ uses all of $E_0$ and $D\ge r$, giving
$L\ge r+1$. The same argument
excludes $v=0$. Hence $u=v=1$ and $e=0$.
Now $A\le f+m=1$. If $A=1$, the third bound in
\eqref{eq:crossing-count} gives $L\ge2$, a contradiction. So $A=0$,
and $L\ge D+f-A$ forces $D=0$ and $c=2r$.

All terms of \eqref{eq:returns-slack} vanish.
The two returns
visit all $r$ edges of $W$ and have displacements $q=2r+1$ and
$-q$. Each has $r-1$ interior matching edges, and all of these are
common, since $r-f=r-1$.
Together with $W$ these form the same chain, oriented from its
exterior right endpoint to its exterior left endpoint in both returns.

Rotate $C$ so that the positive return goes from position $0$ to
$q$. The negative return goes from an even position $x\in[0,2k)$
to $x-q$ modulo $2k$. Using the second entrance and first exit on
the common chain gives a return from $x$ to $q$. The first test
bounds their cyclic distance by $q$, so $0\le x\le2q$. Either
equality gives a shared attachment. Thus $2\le x\le2q-2$.
On the unwrapped cycle the arcs $[0,q]$ and $[x-q,x]$ share
$\min(x,2q-x)\ge2$ consecutive edges. For a single return, deleting
its two cycle endpoints leaves
paths with unique perfect matchings. On their respective short arcs
$U$ takes the internal $E_1$ edges
and $V$ the internal $E_0$ edges. Their common segment contains one
edge of each half. Each matching has a minority edge missing from the
intersection, contradicting $c=2r$.

\emph{Sharpness.}
Fix $r\ge2$, $k>7r$ and $1\le t<r$. Outside a $2k$-cycle take
$W=\{a_i b_i:1\le i\le r\}$ with $a_i$ on the left, and add
$a_i b_{i+1}$ for $i<r$. Add just four attachments
\[
  L_0 b_1,\qquad a_r R_{r-2},\qquad
  a_t R_{-t-1},\qquad L_{2r-t-1}b_{t+1}.
\]
There are three returns. The full chain runs from $L_0$ to
$R_{r-2}$ and has displacement $2r-3$ and $h_+=2$. The prefix from
$L_0$ to $R_{-t-1}$ and the suffix from $L_{2r-t-1}$ to $R_{r-2}$
have displacements $-(2t+1)$ and $-(2(r-t)+1)$ and $h_-=0$.
Neither test applies. From $A_0$ flip the full return with its short
arc to obtain $U$. From $A_1$ flip the prefix and suffix with their
short arcs to obtain $V$. These last two flips are disjoint.
The three arcs occur consecutively in the order prefix, full chain,
suffix, with total length $4r-1<2k$. Thus $U,V$ share all $r-2$
minority edges of $U$ and all $r$ of $V$. They also share two
attachments and $r-2$ interior edges. This gives $S=3r-2$ in
maximum degree three (\cref{fig:split-chain}). Here the full return
shares both attachments, but only $U$ uses $a_tb_{t+1}$. Thus $e=1$
and both lower bounds on $L$ in \eqref{eq:crossing-count} are tight.
\end{proof}
\input{split-chain}

\begin{proof}[Proof of \cref{thm:width}]
For the pair promise, run the two tests. If they eliminate the large
flip, accept. Otherwise they stop at a large flip, and we may assume
$r>0$: for $r=0$ the graph is just the induced cycle, and we reject
opposite endpoints.
By the bound on the majority count, each matching reaches its own
reference at cap $3r<b$.
Accept if the original endpoints are on the
same side.

Now let the endpoints be on opposite sides, with $r>0$. A
yes route between them has a crossing flip
whose endpoints share at least $p-a=s+g$ edges. In part (i) this
is at least $3r-1$, impossible by \cref{lem:overlap-sharp}.
So we reject.
In part (ii), the algorithm of \cref{app:weighted} finds an
opposite pair sharing more than $s$ edges whenever a pair sharing
at least $s+g$ exists. Accept exactly when the search finds a pair with overlap greater
than $s$. Overlap greater than $s$ gives a direct route at
cap $b-1$. Thus every acceptance excludes a no-instance and every
rejection excludes a yes-instance.

For the global promise use \cref{thm:global-pair}, since
$b=p-s>5n/12$. Choose any perfect matching and minimize overlap
with it by weighted bipartite matching. If $K(G)\le a$, every
pair is a yes-instance. If $K(G)\ge b$, this pair attains $K(G)$.

Finally, let $b=\lceil9n/20\rceil$ and maximum degree be at most
five. Then $s=\lfloor n/20\rfloor$
and $p>8s$. For $g=\lfloor7n/80\rfloor$ we have
$g\ge(7s-3)/4$, so $520g-907s\ge3s-390>0$ for $s\ge131$.
Thus $g/s>907/520>10882/6239$, which is (ii).
\end{proof}

%% file: split-chain.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.66cm,y=.78cm,font=\small,line width=1pt,
  same/.style={line width=1.75pt},
  onlyu/.style={line width=1pt,dashed},
  onlyv/.style={line width=1.15pt,dash pattern=on 1pt off 1.65pt},
  plain/.style={line width=1pt,black!55}]
\draw[plain] (-.7,0)--(15.7,0);
\foreach \x in {1,3,6,8,11,13}
  \draw[same] (\x,0)--(\x+1,0);
\foreach \x in {1,3,11,13}
  \draw[plain] (\x,1.45)--(\x+1,1.45);
\foreach \x in {2,12}
  \draw[same] (\x,1.45)--(\x+1,1.45);
\draw[same] (5,0)--(4,1.45) (10,0)--(11,1.45);
\draw[onlyv] (0,0)--(1,1.45) (15,0)--(14,1.45);
\draw[onlyu] (1,1.45) .. controls (2.9,3.55) and (12.1,3.55) .. (14,1.45);
\foreach \x in {0,...,15}{
  \ifodd\x\fill (\x,0) circle (2pt);
  \else\filldraw[fill=white] (\x,0) circle (2pt);\fi}
\foreach \x/\i in {1/2,3/1,11/4,13/3}{
  \fill (\x,1.45) circle (2pt);
  \filldraw[fill=white] (\x+1,1.45) circle (2pt);
  \node[below] at (\x+.13,1.4) {$a_{\i}$};
  \node[below] at (\x+.87,1.4) {$b_{\i}$};}
\foreach \x/\lab in {0/R_{-3},5/L_0,10/R_2,15/L_5}
  \node[below] at (\x,-.06) {$\lab$};
\node at (7.5,2.4) {$a_2b_3$};
\node at (7.5,.52) {$C$};
\end{tikzpicture}
\caption{A sharp example with $r=4$ and $t=2$. The lower line shows
part of $C$. The upper row shows the chain with the pairs $a_i b_i$
and the edges $a_ib_{i+1}$. Thick edges are common to $U,V$. The dashed edge belongs
only to $U$ and the dotted edges only to $V$. The full return of $U$
shares its two attachments with different returns of $V$. The shared
edges number six on $C$ and four outside it.}
\label{fig:split-chain}
\end{figure}

%% file: weighted.tex
\section{Finding a crossing by linear optimization}\label[appendix]{app:weighted}

We prove the search claim in \cref{thm:width}(ii). Keep the setting
of \cref{lem:overlap-sharp} after both tests stop, with
$r>0$, $p>8s$, $\Delta(G)\le5$ and $B=6239g-10882s>0$.
We must find an opposite pair with overlap greater than $s$ if
one with overlap at least $s+g$ exists. Recall that an opposite pair
has one matching on each side.

We can maximize a linear objective separately on either side.
Jointly maximizing the overlap would require optimizing a product
of two incidence vectors. Instead we construct two lists of matchings,
one from each side.
If their average incidence vectors are $x,y$, the mean overlap over
all pairs from the lists is $x\cdot y$. We give a lower bound for
this product that can be enforced by separate linear searches.

\subsection{A lower bound for averages}

Let $\mathcal A$ be the set of all attachments and $j=|\mathcal A|$.
Let $\mathcal J$ consist of the edges entirely outside $C$ other
than those of $W$. Every exterior vertex has degree at most five and
reserves one incidence for $W$. Counting the other incidences gives
\begin{equation}\label{eq:incidence-budget}
 j+2|\mathcal J|\le8r.
\end{equation}
This is the only use of the degree bound. We choose edge weights
$q_\ell$ as follows.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Edge set & $E(C)$ & $\mathcal A$ & $\mathcal J$ & $W$\\
\midrule
$q_\ell$ & $1/2$ & $3/8$ & $19/40$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
For convex combinations $x,y$ of incidence vectors on sides zero
and one, respectively, put
\begin{equation}\label{eq:width-score}
 H(x,y)=\sum_{\ell\in E(G)}q_\ell\min(x_\ell,y_\ell)
  -\frac18\sum_{\ell\in\mathcal A}(x_\ell+y_\ell)
  -\frac{361}{1600}r+\frac{j}{12800}.
\end{equation}

Two considerations determine the weights. The value $3/8$ combines
the attachment count $A$ and the exclusive edge count $e$ into
$A-2e$, the expression controlled by \eqref{eq:crossing-count}.
The value $19/40$ makes the loss per exterior incidence nearly
the same for an attachment and an edge of $\mathcal J$, as the
next proof shows.

\begin{lemma}\label[lemma]{lem:score-average}
For all such $x,y$ we have $x\cdot y\ge H(x,y)$.
\end{lemma}
\begin{proof}
We first compare the products at the vertices of $C$.
At one vertex, let $X,Y$ be the two-coordinate restrictions
of $x,y$ to its two incident cycle edges, in the same order. Their
coordinates sum to
$1-\eta,1-\theta$, where $\eta,\theta$ are the respective sums on
attachments. Put $d=\|X-Y\|_1/2\le1$ and
$c_*=\sum_i\min(X_i,Y_i)=1-(\eta+\theta)/2-d$.
For two-coordinate vectors, $2X\cdot Y$ is the product of the
coordinate sums minus the product of the imbalances $X_1-X_2$ and
$Y_1-Y_2$. The two imbalances differ by at most $2d$.
Their product is at least $-d^2$ since $4ab=(a+b)^2-(a-b)^2$.
Adding it to the product of the coordinate sums gives
\[
 2X\cdot Y\ge(1-\eta)(1-\theta)-d^2
       \ge c_*-(\eta+\theta)/2+\eta\theta .
\]
The second inequality uses $d\ge d^2$.
Sum over all vertices of $C$ and divide by four. A cycle edge is
counted at both its vertices and an attachment at one, so the left
side becomes the cycle term of $x\cdot y$ plus half its attachment
term. We obtain the cycle term
and the attachment penalty in \eqref{eq:width-score}. The remaining
term is at least $\frac14\sum_{\ell\in\mathcal A}x_\ell y_\ell$
since each $\eta\theta$ contains its diagonal terms. Including
the attachment terms of $x\cdot y$ itself gives
coefficient $5/4$ for each attachment product.

The products left in $x\cdot y$ are those on $\mathcal A$, on
$\mathcal J$ and on $W$.
For $t>0$ and $z=\min(x_\ell,y_\ell)$ we have
$t x_\ell y_\ell\ge tz^2\ge q_\ell z-q_\ell^2/(4t)$.
Take $t=5/4$ on $\mathcal A$ and $t=1$ on $\mathcal J$.
The resulting loss is at most
\[
 \frac{360j+722|\mathcal J|}{12800}
 =\frac{361(j+2|\mathcal J|)-j}{12800}
 \le\frac{361}{1600}r-\frac{j}{12800}
\]
by \eqref{eq:incidence-budget}. The products on $W$ are nonnegative.
\end{proof}

\subsection{The gain from a crossing}

\begin{lemma}\label[lemma]{lem:score-cross}
If $U,V$ on opposite sides have $S=|U\cap V|\ge s+g$, then
\[
 H(U,V)-s\ge\frac{B+10721(s-r)}{6400}\ge\frac{B}{6400},
\]
where matchings denote their incidence vectors.
\end{lemma}
\begin{proof}
Use $A,c,f,m,w,u,v,e,L$ from the proof of
\cref{lem:overlap-sharp}. In particular $L=3r-S$ and $e=2f-u-v$.
The common edges in $\mathcal J$ number $r-f-w$, and each return
uses two attachments. Substituting $c=2r-L+f-A$ and putting $d=A-2e$
gives
\begin{align*}
 12800H(U,V)
 &=6400c+4800A+6080(r-f-w)-3200(u+v)-2888r+j\\
 &=15992r-6400L-1600d-6080(f+w)+j .
\end{align*}
The union of the two attachment sets has size $2(u+v)-A$.
Consequently
\[
 j\ge 4f-2A+d\ge 2f-2m+d .
\]
We used $A\le f+m$ in the second inequality. The other bounds in
\eqref{eq:crossing-count} give $d\le L-f+m-2w$ and
$f+m+2w\le L$. Thus
\begin{align*}
 1600d+6080(f+w)-j
 &\le1599d+6078f+6080w+2m\\
 &\le1599L+4479f+1601m+2882w\\
 &\le6078L .
\end{align*}
It follows that $6400H(U,V)\ge7996r-6239L$. Substitution of
$L\le3r-s-g$ gives
$6400(H(U,V)-s)\ge6239g-161s-10721r$. This is the claimed bound,
because $B+10721(s-r)=6239g-161s-10721r$.
\end{proof}

\subsection{The searches and the stopping rule}

A search must stay on its own side.
Two matchings on the same side share at least
$2(k-2r)-k=p-5r$ cycle edges. Opposite matchings differ on
at least $p-3r+2>5r$ matched edges by \cref{lem:overlap-sharp}.
Hence a flip of cost at most $5r$ stays on its side. Within one
side, a suboptimal matching differs from a better one there on
cycles of total cost at most $5r$. At least one of these cycles
improves the objective.

Start at the corresponding reference and use the walk search
from \cref{thm:improvement} with length bound $5r$. For a linear
objective given by edge weights $w$, the gain on arc $i\to j$ at
matching $M$ is
$w(i,M(j))-w(i,M(i))$. A positive closed walk splits into simple
cycles, at least one of which has positive gain. Flip that cycle
and repeat until no improvement is possible. For integer weights of magnitude
$O(N)$ there are at most $O(pN)$ improvements.

\emph{Averaging.}
It remains to enforce the lower bound of \cref{lem:score-average}
for the averages of the two lists.
Replace each minimum in \eqref{eq:width-score} by
$z_\ell x_\ell+(1-z_\ell)y_\ell$, obtaining $F(x,y,z)$.
Minimizing over $z\in[0,1]^{E(G)}$ gives $H(x,y)$. For fixed $z$,
maximizing $F$ over the two matchings requires just the two linear
searches. Set
\[
 N=1+\left\lfloor6400|E(G)|/B\right\rfloor,\qquad T=N^2 .
\]
Start at any point $z^1$ in the box with coordinates in multiples
of $1/N$. In round $t$ choose matchings $U_t,V_t$ maximizing
$F(U_t,V_t,z^t)$ on their respective sides. Multiplying the linear
weights by $40N$ gives integers of magnitude $O(N)$. Update by
\[
 z_\ell^{t+1}=\min\{1,\max\{0,z_\ell^t-(U_{t,\ell}-V_{t,\ell})/N\}\}.
\]
The update is a gradient step with learning rate $1/N$, projected
onto the box.
This coordinatewise projection uses the standard squared-distance
argument for online gradient descent~\cite{Zinkevich2003}.
For any fixed $z$ in the box, clipping cannot increase distance
to $z_\ell$. Put $d_t=U_{t,\ell}-V_{t,\ell}$ at one coordinate.
Expanding the square and using $d_t^2\le1$ gives
\[
 (z_\ell^t-z_\ell)d_t\le
 \frac N2\big[(z_\ell^t-z_\ell)^2-(z_\ell^{t+1}-z_\ell)^2\big]
 +\frac1{2N}.
\]
Summing over the $T$ rounds bounds the sum on the left by
$N/2+T/(2N)=N$. Multiply by $q_\ell\le1$ and sum over edges.
With $\bar U,\bar V$ the averages, choose $z$ minimizing
$F(\bar U,\bar V,z)$. Since $F$ is affine in the pair of
matching vectors for fixed $z$, \cref{lem:score-average} gives
\[
 \bar U\cdot\bar V\ge H(\bar U,\bar V)
 \ge \frac1T\sum_{t=1}^T F(U_t,V_t,z^t)-\frac{|E(G)|}{N}.
\]
Suppose $|U\cap V|\ge s+g$ for some opposite pair $U,V$.
By optimality in each round and \cref{lem:score-cross},
\[
 F(U_t,V_t,z^t)\ge F(U,V,z^t)\ge H(U,V)\ge s+B/6400 .
\]
Since $|E(G)|/N<B/6400$, we have $\bar U\cdot\bar V>s$.

Test all pairs $U_i,V_j$, allowing different rounds. Their mean
overlap is exactly $\bar U\cdot\bar V$, so some pair has
overlap greater than $s$ whenever required. The search
can stop as soon
as it finds one, or report failure if a round's maximum is strictly
below the necessary bound $s+(B+10721(s-r))/6400$.
Finally $B$ is a positive integer, so $N\le1+6400|E(G)|$. The
searches, updates and pair comparisons all take deterministic
polynomial time.

%% file: transfer.tex
\section{How a nice-path gap transfers to flips}\label[appendix]{app:transfer}

The construction of \cref{lem:earvalue} also gives a quantitative
transfer for any suitable core: a gap in the length of a shortest
nice path becomes a gap in the bottleneck.
\Cref{cor:nice} handles fixed positive
linear errors on such a core. We record the size loss
of the transfer and two limitations of the particular formula construction in \cref{lem:affine}.

\begin{proposition}\label[proposition]{prop:transfer}
Let $J$ be a connected simple bipartite graph of order $2m$ with
oppositely colored terminals $s,t$ and a nice path. Suppose $D$ is
odd and $1\le D<D+2k\le 2m-1$, where $k$ is an integer. In polynomial
time one can transform the promise $d_J(s,t)\le D$ versus
$d_J(s,t)\ge D+2k$ into $[b-k,b]$ on $n=20m$ vertices, where
$b=\lceil9n/20\rceil$. The output pair attains the connectivity
threshold. The output has maximum degree at most five if $J$ has maximum
degree at most five and both terminals have degree at most four.
\end{proposition}
\begin{proof}
Here $b=9m$. Add a private return path of odd length
$L=2(b-k)-D$. It is at least $3$, and since $D+2k\le 2m-1$ we have
$L\ge16m+1$.
The two patterns on the return path give two perfect matchings of
the resulting graph. They can be constructed without finding a
shortest nice path. Pair consecutive vertices along a nice path, or along its interior,
and use a perfect matching of its complement. This shows that
both $J$ and $J-\{s,t\}$ have perfect matchings. Find one matching
in each graph and extend them
by the appropriate patterns on the return path. By \cref{lem:earvalue},
their bottleneck is $(L+d_J(s,t))/2=b-k+(d_J(s,t)-D)/2$, since $L/2>m$.
It is at most $b-k$ if $d_J(s,t)\le D$ and at least $b$ if
$d_J(s,t)\ge D+2k$. The order $2m+L-1$ is at most $20m$.
If vertices are lacking, attach the even number of
remaining vertices as a pendant path at an internal vertex of the
return path. Its leaf forces a fixed matching on the new vertices,
so the bottleneck of every pair is unchanged.
By \cref{lem:earvalue} the chosen pair still attains $K(G)$ for
the resulting graph $G$.
\end{proof}

The first limitation concerns the penalty.
The formula construction in \cref{lem:affine} cannot give a
linear fraction of the order as a penalty by increasing $g$. Its $4w$ private connections alone contain
$4w(W-1)>8wgq$ internal vertices, whereas the entire penalty
$g\,u(F)$ is at most $gq$. The penalty as a fraction of the
output order is less than $1/(8w)$.

The second limitation concerns the connection lengths.
Even choosing the lengths separately for each occurrence can leave
a shortcut. The following family shows the loss on formulas in which
every variable occurs only twice.

\begin{proposition}\label[proposition]{prop:wires}
For each even $q\ge2$, take $v=q/2$ variables and the $q$ unit clauses
$(x_1),\ldots,(x_v),(\neg x_1),\ldots,(\neg x_v)$ in that order.
Use the block construction of \cref{lem:affine}, ordering variables by
index and each variable's occurrences by clause order. Allow each
private connection its own positive odd length. Let $d$ be the
baseline block length. If $d_J(s,t)\ge d+2k$ for an integer $k\ge1$,
the private connections alone have at least $q(q+k)$ internal vertices.
\end{proposition}
\begin{proof}
Exactly $q/2$ clauses are false under every assignment. Each variable
option has length five and each literal option length three. Counting
the $v+q-1$ separators gives $d=7q-1$. For $1\le i\le v$, write
$w_i$ for the sum of the two connection lengths from the left ends
of the positive occurrence's marked pairs to its private right vertex.

We exhibit a nice path shorter than the assumed lower bound.
Follow the false options for variables before $i$. At the start of
the false option for $x_i$, take one edge to the left end of its
first pair. Go through the private right vertex to the left end of
the literal pair in clause $(x_i)$. Finish that option, then take
the literal in every remaining clause. This simple path has length
\[
       6(i-1)+1+w_i+2+4(q-i)=4q+2i-3+w_i .
\]
It is nice. For the positive occurrence of $x_i$, match the private
left vertex to the surviving right end of the marked variable pair.
For a previous variable, its positive clause was bypassed
entirely, and the marked variable pair for its negative clause survives on the
true option. For every other occurrence at least one complete marked
pair survives as well, because its clause was bypassed or its
variable block was not entered.
Use such a pair for the two private vertices.
Match the remaining unused pairs, separators, skip paths and connection
interiors as in \cref{lem:affine}.

The assumed lower bound on the shortest nice path forces
$w_i\ge 3q+2k-2i+2\ge2q+2k+2$, since $i\le v=q/2$. The two paths
counted by $w_i$ have $w_i-2$ internal vertices. They are disjoint
across the $q/2$ positive occurrences. They therefore number at
least $(q/2)(2q+2k)=q(q+k)$, as claimed.
\end{proof}
For these inputs, obtaining a bottleneck gap $k$ from the baseline
by the return-path formula costs at least $qk$ vertices. This
obstruction concerns the specified block construction and order.

\subsection{A test for arbitrary formulas and connection lengths}

The next limitation holds for every formula in the construction.
Keep all variable blocks before all clause blocks.
Within each group use any order, and order the occurrences in each
variable block arbitrarily. Give each of the four connections per
occurrence its own positive odd length. Allow the skip in clause $j$
to cost $2p_j$ additional edges for integers $p_j\ge1$. Write $d$
for the length of a route taking one option per block with no skips.
The \emph{penalty} of an assignment is the sum of $p_j$ over its false
clauses. The graph and its construction data are given explicitly.

\begin{proposition}\label[proposition]{prop:lastclause}
For integers $c\ge0$ and $k\ge1$, consider the following promise
on a core $J$ of order at most $n$.
\begin{enumerate}[nosep,label=\textup{(\roman*)}]
\item Some assignment has penalty at most $c$.
\item Every nice path has length at least $d+2(c+k)$.
\end{enumerate}
The two cases can be distinguished in time
$2^{n/(4k+4)}n^{O(1)}$ for thresholds of polynomial bit length.
\end{proposition}
\begin{proof}
For an occurrence, let $w_L$ be the length from the left end of its
marked variable pair through the private right vertex to the left
end of its literal pair. Define $w_R$ similarly using the right ends
and the private left vertex. Call the occurrence \emph{heavy} if
$\min\{w_L,w_R\}\ge 2k+4$. Its four connections contain
$w_L+w_R-4\ge4k+4$ internal vertices. These sets are disjoint over
occurrences.

Retain only the clauses all of whose occurrences are heavy. At most
$n/(4k+4)$ variables occur in them. Test by enumeration whether
these clauses admit an assignment of penalty at most $c$, counting
only the retained clauses. This takes the stated time.
Such an assignment is necessary in case (i). We show that it
excludes case (ii).

Extend a successful assignment arbitrarily to all variables.
If every false clause was retained, take its skip and use a true
literal in each satisfied clause. The resulting nice path has length
at most $d+2c$, contrary to (ii).
Otherwise, let $j$ be the \emph{last} false clause
that was discarded. It has a light occurrence; choose one.
The assignment uses the
variable option marked for this occurrence because its
literal is false.

Follow the assignment to the appropriate end of that marked pair.
Take the shorter of the two paths of lengths $w_L,w_R$ through a
private vertex to the corresponding end of the literal pair in
clause $j$. Finish the literal option. In later clauses use true
literals when possible and skip the false clauses. All later false
clauses were retained, by the choice of $j$, so the suffix costs at
most $2c$ extra edges. Compare with a block route using the same
suffix and no skips through clause $j$. Between like ends of the two
marked pairs, the jump replaces at least
four edges by fewer
than $2k+4$ edges. Even for adjacent blocks the route between like
ends crosses one pair edge, a separator and two edges incident with
the separator. The length is strictly below $d+2c+2k$, again
contrary to (ii).

To see that the path is nice, consider a jump between left ends.
The right end of the variable pair survives. Match it to the private
left vertex along its connection. For a jump between right ends,
the left end of the literal pair survives instead. Match it to the
private right vertex. For every other occurrence at least one whole
marked pair survives. Indeed, an earlier clause was bypassed, and
every later literal taken is true. Use the surviving-pair rule of
\cref{lem:affine}. The omitted separators match internally, as do
the remaining unused pairs, skip paths and connection interiors.
This covers the complement.
\end{proof}

For $k=\lceil n/\log_2 n\rceil$ the enumeration uses at most
$n^{1/4}$ assignments. In a reduction using \cref{lem:earvalue},
the two cases give a flip gap of at least $k$ when the yes case
is witnessed by the assignment in (i). Here $n$ can be the order
after adding the return path and padding. Thus improving the gap of
the source formula alone cannot give $\mathsf{NP}$-hardness at this width
through these two conditions unless $\mathsf P=\mathsf{NP}$. A
short nice path obtained in some other way need not certify (i).

%% file: sweep.tex
\section{Comparing two matchings while allowing changes at a cut}
\label[appendix]{app:sweep}

We prove the estimate used in \cref{thm:nearlinear}. In the
algorithm of \cref{lem:boundary}, fixing a
crossing edge removes its endpoints from their respective blocks. Doing this
at every recursive step makes the number of deletions grow. Instead
we allow either matching to use edges from the union of the two
current matchings. At a vertex where they agree, the common partner
is forced. Thus we can change earlier decisions without increasing
the number of disagreements already counted.

Let $H$ be a bipartite graph with color classes $L$ and $R$ and deletion sets
$A,B$. As in \cref{sec:deletions}, a feasible pair consists of
perfect matchings $M$ of $H-A$ and $N$ of $H-B$. For a set
$W\subseteq L\setminus B$ of \emph{charged} vertices define
\[
       c_W(M,N)=|\{xy\in N\setminus M:x\in W,\ y\in R\}|.
\]
Thus only edges of $N\setminus M$ that leave a charged vertex count.
A charged vertex absent from
$M$ always costs one. In each recursive call we
change the charged set while keeping both deletion sets fixed.

\begin{lemma}\label[lemma]{lem:sweep}
Let $n\ge2$ bound the order of $H$, put $u=\max\{1,|A\cup B|\}$,
and let $1\le r\le 4n$ be an integer. In deterministic time
$n^{O(ur\log(2r))}$ we can report infeasibility or find a feasible
pair whose cost $c_W$ exceeds the minimum by at most $|W|/r$.
\end{lemma}

\subsection{Choosing levels and sharing the error budget}

The algorithm is recursive. A call has
an accuracy parameter $z$, initially $r$. Later values
may be rational. Write $m=|W|$. For $z>0$ we require error at most $m/z$.
A call with $z=0$ will have $m=0$ and must return any feasible
pair or detect infeasibility.

Choose any feasible first matching $M$ and a best response $N$
as in \cref{lem:boundary}. On $H-B$ the cost of $xy$ is one
exactly when $x\in W$ and $xy\notin M$, and zero otherwise. This tests
feasibility and gives cost $w=c_W(M,N)$. If $m=0$ or $wz\le m$,
return this pair. Otherwise the call is nontrivial and $z>1$.

Use the assignment levels $V_i$ of \cref{lem:boundary}, and put
$s_i=|W\cap V_i|$. The same tightness and imbalance argument gives
\[
 0\le\Delta_i
 =|\{xy\in N\setminus M:x\in W\cap V_i,\ y\in R\}|
 \le\min\{u,s_i\},\qquad \sum_i\Delta_i=w .
\]
Indeed, every edge of $M$ present in $H-B$ still has cost zero.
So an edge of $N$ drops a level only if it leaves a charged vertex.

We will select a positive integer $t$ and cut immediately \emph{after}
each level with $1\le s_i\le ut$, in decreasing order with $B$ first.
Write $S(t)$ for the sum of the $s_i$ over the selected levels, so
$S(0)=0$. Put $T=\lceil 2z\rceil$ and let $H_T=\sum_{j=1}^T1/j$ be
the harmonic number. Choose $1\le t\le T$
maximizing $S(t)/t$. Then
\begin{equation}\label{eq:sweep-charge}
                   \frac{S(t)}{t}>\frac{m}{4z H_T}.
\end{equation}
To prove this, group the levels with $s_i>0$ by $j=\lceil s_i/u\rceil$.
A level in group $j$ has $s_i>(j-1)u$, so
the groups with $j>T$ contain fewer than $m/(uT)$ levels.
Their total imbalance is at most $um/(uT)=m/T\le m/(2z)$.
For $j=1$ use $\Delta_i\le s_i$. For $j\ge2$ we have
$\Delta_i\le u< s_i/(j-1)\le 2s_i/j$.
Since $w>m/z$ and $S(0)=0$, summation by parts gives
\[
 \frac{m}{2z}
 <2\sum_{j=1}^T\frac{S(j)-S(j-1)}{j}
 =2\left(\frac{S(T)}T+
           \sum_{j=1}^{T-1}\frac{S(j)}{j(j+1)}\right)
 \le 2H_T\frac{S(t)}t .
\]

Use the cuts just chosen to form consecutive blocks. Include a
trailing block if any vertices remain. Each matching in any feasible
pair has at most $C=2ut+3u$ edges at each cut. Indeed, consider a
perfect matching on $H-A$ or $H-B$. Its edges from a left vertex in
the prefix to the right of the cut start either in $B$ or on the
last level of the prefix. In the latter case the left vertex is
charged, because only such edges can drop a level.
There are at most $u+ut$ such edges. The covered
imbalance is at least $-u$,
as in \cref{lem:boundary}. Hence there are at most $ut+2u$ edges
in the other direction.

For a block $D$, let $F_D$ be the charged vertices of its final
selected level, or the empty set for a trailing block. We will
handle $F_D$ by guessing at most two allowed partners per vertex.
Set
\[
 W_D=(W\cap D)\setminus F_D,\qquad S=S(t),\qquad
 z'=z\frac{m-S}{m}.
\]
The choice of $t$ gives $S>0$.
Each recursive call uses $W_D$ and $z'$.
When $S=m$ all these sets are empty. Otherwise
\begin{equation}\label{eq:sweep-budget}
                 \sum_D |W_D|/z'=(m-S)/z'=m/z.
\end{equation}

\subsection{What to keep on each side of a block}

Suppose we have processed a prefix $P$ and are about to process
$D$. Write $U=P\cup D$ and $Z=V(H)\setminus U$. A \emph{record} for
$P$ consists of two partial matchings using original edges of $H$
touching $P$. They cover exactly the required vertices in $P$, avoid
the respective deletions everywhere and contain no edge wholly
outside $P$. The \emph{state} is the ordered pair of sets of edges
across the cut at $P$, each of size at most $C$. For each state keep
one record of minimum cost on $W\cap P$ among those generated. This
cost counts a charged left vertex in $P$ even when its partner lies
outside $P$. Start with the empty record for the empty prefix.

Two records in the same state can replace each other in any feasible
completion. Indeed, the crossing edges agree separately in each
matching, and the cost at left vertices outside the prefix is
unchanged. We also use a second observation. Restrict the edges
touching $P$ to the union of the two matchings of a record. Then any
feasible pair has cost on $W\cap P$ at most the cost of that record.
At a vertex where the record agrees, only its common edge is available.

On the unprocessed side we need an analogous restriction, but have
no record yet. Consider for a moment any feasible pair. Call the
endpoints in $Z$ of its crossing edges at $U$, together with the
vertices of $(A\cup B)\cap Z$, the \emph{marks}.
There are at most $2C+u$
marks. In $Z$ take the union of the two matchings. Each mark has
internal degree at most one: a deleted vertex is covered by at most
one of the two matchings, and the endpoint of a crossing edge is
covered by that edge.
An unmarked vertex has degree two
unless it belongs to a common internal edge, which is an isolated
component. Thus the components meeting marks are isolated marks or
paths between marks with unmarked interiors.

Omit components without marks. Shorten each odd path between marks
to one edge and each even path of positive length to two edges,
keeping one interior vertex of the correct color. These edges may
be artificial. For each matching separately, the shortened path
permits exactly the original choices of which ends it covers.
An odd path covers both ends or neither, and an even path covers
one end. All interior vertices must be covered. The original pair
therefore restricts to a pair on the shortened graph. Conversely,
any feasible pair on it extends across the original paths within
the original union. Restore omitted components as they were.
In this extension the two matchings agree at every charged left
vertex in $Z$ at which the original pair agreed. So the cost at
charged left vertices in $Z$ cannot increase from that of
the original pair.
This statement concerns the extension back to $H$. The recursive
call charges no vertex of $Z$.

\subsection{The transition and its guarantee}

For each record at $P$ perform the following steps.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item Restrict the edges touching $P$ to the union of the record.
Guess a set of at most $2C$ remaining edges across the cut at $U$.
Discard the other edges across that cut. Mark the endpoints in
$Z$ of the guessed edges together with $(A\cup B)\cap Z$.
\item Replace $H[Z]$ by a guess of the shortened graph. Enumerate
disjoint pairs of marks, leaving the others isolated. Join opposite
colors by an edge and equal colors by a path through a distinct
unmarked vertex of $Z$ of the other color. Keep only the marks
and these interior vertices in $Z$. Keep $A,B$ unchanged.
\item For each $x\in F_D$ guess at most two of its remaining incident
edges and forbid all others at $x$. Recurse on this graph, charging
only $W_D$ and using $z'$. Discard infeasible calls.
\item Restrict the returned pair to the edges touching $U$. Discard
it if either crossing set at $U$ exceeds $C$. Otherwise insert this
record under the state it actually gives at $U$, keeping only the
cheapest record for each state.
\end{enumerate}
In particular, the returned pair need not respect the old state at
$P$. The guessed graph on $Z$ need not come from a feasible pair.
Even a wrong guess gives only original edges in the new record,
since artificial edges lie wholly in $Z$. At the final cut every
record is a feasible pair on $H$.

\begin{proof}[Proof of \cref{lem:sweep}]
Induct on $m$. Feasibility and the stopping rule were checked
above. Each recursive call has fewer charged vertices since $S>0$.
To prove the cost guarantee, start with an optimal pair on $H$.
After each block we maintain the existence of a feasible pair on
$H$ with two properties. Its restriction to the prefix is a stored
record, and its total
cost exceeds the optimum by at most the sum of the error allowances
for blocks processed so far. This is true at the empty prefix.

For the next block $D$, take the record of this pair. Guess its crossing
union at $U$, its shortened graph in $Z$ and its union of incident
edges at each $x\in F_D$. These guesses are among those enumerated,
and they preserve a feasible pair
with the same cost on $W_D$. By induction the returned cost there
is at most this cost plus the block allowance, which is $|W_D|/z'$
if $W_D$ is nonempty and zero otherwise. Extend over $Z$ as above.
Costs on $W\cap P$, on $F_D$ and on $W\cap Z$ cannot increase, since
the allowed edges there preserve
every previous agreement. The resulting pair on $H$ obeys the cut
bound, so its new record is eligible. Replacing it by the stored
record with the same new state can only lower the cost. This proves
the invariant. At the last cut \eqref{eq:sweep-budget} gives the
claimed error, also when all block errors are zero.

Finally we bound the running time. There are $n^{O(ut)}$ states, guesses and recursive calls at one
node, including all blocks. In particular, the replacement
for the suffix uses $O(ut)$ vertices and edges, all vertices taken
from $Z$. Each call has order at most $n$. The nonrecursive work fits the
same bound. By \eqref{eq:sweep-charge},
\[
           z-z'=zS/m>t/(4H_T)\ge t/(4H_{2r}).
\]
Thus the sum of $t$ along any branch is at most $4rH_{2r}$.
For example, assign a node a budget $4zH_{2r}$. Each child
has at least $t$ less budget, while the number of children and the
work at this node are each at most $n^{O(ut)}$. Induction on
the integer part of the budget gives the stated time, including
polynomial work at leaves.
The rational parameters also have polynomial bit length, since
each step multiplies by a ratio of integers at most $n$ and
$m$ decreases strictly.
\end{proof}

%% file: references.bib
@inproceedings{BonamyEtAl2019,
  author    = {Marthe Bonamy and Nicolas Bousquet and Marc Heinrich and
               Takehiro Ito and Yusuke Kobayashi and Arnaud Mary and
               Moritz M{\"u}hlenthaler and Kunihiro Wasa},
  title     = {The Perfect Matching Reconfiguration Problem},
  booktitle = {44th International Symposium on Mathematical Foundations of
               Computer Science ({MFCS} 2019)},
  series    = {LIPIcs},
  volume    = {138},
  pages     = {80:1--80:14},
  publisher = {Schloss Dagstuhl -- Leibniz-Zentrum f{\"u}r Informatik},
  year      = {2019},
  doi       = {10.4230/LIPIcs.MFCS.2019.80},
  note      = {Full version: arXiv:1904.06184}
}

@article{DyerMuller2015,
  author = {Martin Dyer and Haiko M{\"u}ller},
  title = {Graph classes and the switch {Markov} chain for matchings},
  journal = {Ann. Fac. Sci. Toulouse Math. (6)},
  volume = {24}, number = {4}, pages = {885--933}, year = {2015},
  doi = {10.5802/afst.1469}
}

@inproceedings{DurrEtAl2023,
  author = {Anita D{\"u}rr and {El Maalouly}, Nicolas and Lasse Wulf},
  title = {An Approximation Algorithm for the Exact Matching Problem in Bipartite Graphs},
  booktitle = {APPROX/RANDOM 2023}, series = {LIPIcs},
  volume = {275}, pages = {18:1--18:21}, year = {2023},
  doi = {10.4230/LIPIcs.APPROX/RANDOM.2023.18}
}

@article{DyerMuller2019,
  author = {Martin Dyer and Haiko M{\"u}ller},
  title = {Counting Perfect Matchings and the Switch Chain},
  journal = {SIAM J. Discrete Math.}, volume = {33},
  number = {3}, pages = {1146--1174}, year = {2019},
  doi = {10.1137/18M1172910}
}

@phdthesis{Bindewald2017,
  author = {Viktor Bindewald},
  title = {Bulk-Robust Assignment Problems: Hardness, Approximability and Algorithms},
  school = {Technische Universit{\"a}t Dortmund}, year = {2017},
  url = {https://eldorado.tu-dortmund.de/items/243b090b-56bb-4904-862b-4b7aa70a4bf8}
}

@inproceedings{PapadimitriouYannakakis1982,
  author = {Christos H. Papadimitriou and Mihalis Yannakakis},
  title = {The Complexity of Facets (and Some Facets of Complexity)},
  booktitle = {14th ACM Symposium on Theory of Computing}, year = {1982},
  pages = {255--260}, doi = {10.1145/800070.802199}
}

@inproceedings{SpakowskiVogel2000,
  author = {Holger Spakowski and J{\"o}rg Vogel},
  title = {{$\Theta_2^p$}-Completeness: A Classical Approach for New Results},
  booktitle = {FSTTCS 2000}, series = {Lecture Notes in Computer Science},
  volume = {1974}, pages = {348--360}, year = {2000},
  doi = {10.1007/3-540-44450-5_28}
}

@article{HearnDemaine2005,
  author  = {Robert A. Hearn and Erik D. Demaine},
  title   = {{PSPACE}-completeness of sliding-block puzzles and other problems
             through the nondeterministic constraint logic model of computation},
  journal = {Theoret. Comput. Sci.},
  volume  = {343},
  number  = {1--2},
  pages   = {72--96},
  year    = {2005},
  doi     = {10.1016/j.tcs.2005.05.008}
}

@article{ItoEtAl2022Shortest,
  author  = {Takehiro Ito and Naonori Kakimura and Naoyuki Kamiyama and
             Yusuke Kobayashi and Yoshio Okamoto},
  title   = {Shortest Reconfiguration of Perfect Matchings via Alternating
             Cycles},
  journal = {SIAM J. Discrete Math.},
  volume  = {36},
  number  = {2},
  pages   = {1102--1123},
  year    = {2022},
  note    = {Preliminary version in ESA 2019, LIPIcs 144, 61:1--61:15},
  doi       = {10.1137/20M1364370}
}

@inproceedings{BarishShibuya2025,
  author    = {Robert D. Barish and Tetsuo Shibuya},
  title     = {Reconfiguring Planar Perfect Matchings via Bounded Length
               Alternating Cycles},
  booktitle = {Fundamentals of Computation Theory ({FCT} 2025)},
  series    = {Lecture Notes in Computer Science},
  volume    = {16106},
  pages     = {45--56},
  publisher = {Springer},
  year      = {2025},
  doi       = {10.1007/978-3-032-04700-7_4}
}

@article{CardinalSteiner2025,
  author  = {Jean Cardinal and Raphael Steiner},
  title   = {Inapproximability of shortest paths on perfect matching polytopes},
  journal = {Math. Program.},
  volume  = {210},
  pages   = {147--163},
  year    = {2025},
  doi     = {10.1007/s10107-023-02025-4},
  note    = {Preliminary version in IPCO 2023}
}

@article{DeBergJansenMukherjee2018,
  author  = {Mark de Berg and Bart M. P. Jansen and Debankur Mukherjee},
  title   = {Independent-set reconfiguration thresholds of hereditary graph
             classes},
  journal = {Discrete Appl. Math.},
  volume  = {250},
  pages   = {165--182},
  year    = {2018},
  note    = {Preliminary version in FSTTCS 2016},
  doi       = {10.1016/j.dam.2018.05.029}
}

@article{ItoEtAl2011,
  author  = {Takehiro Ito and Erik D. Demaine and Nicholas J. A. Harvey and
             Christos H. Papadimitriou and Martha Sideri and Ryuhei Uehara and
             Yushi Uno},
  title   = {On the complexity of reconfiguration problems},
  journal = {Theoret. Comput. Sci.},
  volume  = {412},
  number  = {12--14},
  pages   = {1054--1065},
  year    = {2011},
  doi       = {10.1016/j.tcs.2010.12.005}
}

@inproceedings{HiraharaEtAl2025,
  author    = {Shuichi Hirahara and Naoto Ohsaka and Tatsuhiro Suga and
               Akira Suzuki and Yuma Tamura and Xiao Zhou},
  title     = {Reachability of Independent Sets and Vertex Covers Under
               Extended Reconfiguration Rules},
  booktitle = {36th International Symposium on Algorithms and Computation
               ({ISAAC} 2025)},
  series    = {LIPIcs},
  volume    = {359},
  pages     = {39:1--39:20},
  year      = {2025},
  note      = {Full version: arXiv:2510.24226},
  doi       = {10.4230/LIPIcs.ISAAC.2025.39}
}

@article{Savitch1970,
  author  = {Walter J. Savitch},
  title   = {Relationships between nondeterministic and deterministic tape
             complexities},
  journal = {J. Comput. System Sci.},
  volume  = {4},
  number  = {2},
  pages   = {177--192},
  year    = {1970},
  doi       = {10.1016/S0022-0000(70)80006-X}
}

@article{HartarskyEtAl2026,
  author  = {Ivailo Hartarsky and Lyuben Lichev and Fabio Lucio Toninelli},
  title   = {Local dimer dynamics in higher dimensions},
  journal = {Ann. Inst. H. Poincar{\'e} D Comb. Phys. Interact.},
  volume  = {13},
  number  = {4},
  pages   = {625--645},
  year    = {2026},
  doi     = {10.4171/AIHPD/200}
}

@misc{Boskovic2026,
  author = {Vladimir Bo{\v{s}}kovi{\'c}},
  title  = {Flip dynamics on perfect matchings beyond bipartite and planar graphs},
  year   = {2026},
  note   = {arXiv:2607.16101},
  url    = {https://arxiv.org/abs/2607.16101}
}

@misc{KangLegrandDuchesne2026,
  author = {Ross J. Kang and Cl{\'e}ment Legrand-Duchesne},
  title  = {Dirac's theorem and the switch geometry of perfect matchings},
  year   = {2026},
  note   = {arXiv:2604.17911},
  doi    = {10.48550/arXiv.2604.17911},
  url    = {https://arxiv.org/abs/2604.17911v1}
}

@inproceedings{Viglietta2013,
  author = {Giovanni Viglietta},
  title = {Partial Searchlight Scheduling is Strongly {PSPACE}-Complete},
  booktitle = {Proceedings of the 25th Canadian Conference on Computational Geometry},
  year = {2013},
  url = {https://www.cccg.ca/proceedings/2013/papers/paper_2.pdf}
}

@inproceedings{Ohsaka2023,
  author    = {Naoto Ohsaka},
  title     = {Gap Preserving Reductions Between Reconfiguration Problems},
  booktitle = {40th International Symposium on Theoretical Aspects of
               Computer Science ({STACS} 2023)},
  series    = {LIPIcs},
  volume    = {254},
  pages     = {49:1--49:18},
  year      = {2023},
  doi       = {10.4230/LIPIcs.STACS.2023.49}
}

@inproceedings{HiraharaOhsaka2024,
  author    = {Shuichi Hirahara and Naoto Ohsaka},
  title     = {Probabilistically Checkable Reconfiguration Proofs and
               Inapproximability of Reconfiguration Problems},
  booktitle = {Proceedings of the 56th Annual {ACM} Symposium on Theory of
               Computing ({STOC} 2024)},
  pages     = {1435--1445},
  year      = {2024},
  doi       = {10.1145/3618260.3649667}
}

@misc{KarthikManurangsi2023,
  author = {{Karthik C. S.} and Pasin Manurangsi},
  title = {On Inapproximability of Reconfiguration Problems: {PSPACE}-Hardness and some Tight {NP}-Hardness Results},
  year = {2023},
  note = {arXiv:2312.17140v1},
  url = {https://arxiv.org/abs/2312.17140v1}
}

@article{ParlierZappa2017,
  author = {Hugo Parlier and Samuel Zappa},
  title = {Distances in Domino Flip Graphs},
  journal = {Amer. Math. Monthly},
  volume = {124},
  number = {8},
  pages = {710--722},
  year = {2017},
  url = {https://orbilu.uni.lu/handle/10993/30049}
}

@inproceedings{Wulf2025,
  author = {Lasse Wulf},
  title = {Computing the Polytope Diameter is Even Harder than {NP}-Hard
           (Already for Perfect Matchings)},
  year = {2025},
  booktitle = {66th IEEE Annual Symposium on Foundations of Computer Science},
  doi = {10.1109/FOCS63196.2025.00029},
  note = {Full version: arXiv:2502.16398}
}

@inproceedings{Zinkevich2003,
  author = {Martin Zinkevich},
  title = {Online Convex Programming and Generalized Infinitesimal Gradient Ascent},
  booktitle = {Proceedings of the Twentieth International Conference on Machine Learning},
  year = {2003}, pages = {928--936},
  publisher = {AAAI Press},
  url = {https://www.martin.zinkevich.org/publications/ICML03.pdf}
}

@inproceedings{HatzelEtAl2019,
  author = {Meike Hatzel and Roman Rabinovich and Sebastian Wiederrecht},
  title = {Cyclewidth and the Grid Theorem for Perfect Matching Width of Bipartite Graphs},
  booktitle = {Graph-Theoretic Concepts in Computer Science ({WG} 2019)},
  series = {Lecture Notes in Computer Science}, volume = {11789},
  publisher = {Springer}, address = {Cham}, year = {2019}, pages = {53--65},
  doi = {10.1007/978-3-030-30786-8_5},
  note = {Full version: arXiv:1902.01322}
}

@article{ChimaniEtAl2022,
  author = {Markus Chimani and Niklas Troost and Tilo Wiedera},
  title = {Approximating Multistage Matching Problems},
  journal = {Algorithmica},
  year = {2022}, volume = {84}, pages = {2135--2153},
  doi = {10.1007/s00453-022-00951-x}
}

@article{Munkres1957,
  author = {James Munkres},
  title = {Algorithms for the Assignment and Transportation Problems},
  journal = {J. Soc. Indust. Appl. Math.},
  year = {1957}, volume = {5}, number = {1}, pages = {32--38},
  doi = {10.1137/0105003}
}

@misc{LivanosMa2026,
  author = {Vasilis Livanos and Corinna Ma},
  title = {Inapproximability of Distance and Diameter for Perfect Matching Polytopes},
  year = {2026},
  note = {arXiv:2612.22761},
  url = {https://arxiv.org/abs/2612.22761}
}
